\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage{amssymb,mathrsfs}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{spoke}{HTML}{165779}
\definecolor{rim}{HTML}{A2431C}
\hypersetup{colorlinks,	linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black}}

\numberwithin{equation}{section}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\newtheorem*{surfacecor}{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathcal C}
\newcommand{\B}{\mathcal B}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\A}{\mathbb A}
\newcommand{\cF}{\mathcal F}
\newcommand{\qlev}{q_0}
\newcommand{\bd}{\mathbf d}
\newcommand{\bu}{\mathbf u}
\newcommand{\bx}{\mathbf x}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}
\newcommand{\cP}{\mathcal P}
\newcommand{\norm}[1]{\lVert#1\rVert_\infty}
\newcommand{\Del}{\mathbin{\triangle}}
\newcommand{\pos}[1]{[#1]_+}
\hypersetup{pdftitle={Manin's Conjecture and Height Zeta Functions on the Blow-up of Projective n-Space at n+3 Points},pdfauthor={JiaRui Fei},bookmarksdepth=2}

\begin{document}

\title[Height zeta functions on a blow-up of $\PP^n$]{Manin's Conjecture and Height Zeta Functions\\ on the Blow-up of $\PP^n$ at $n+3$ Points}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by National Natural Science Foundation of China (No. 12571038)}

\date{}
\dedicatory{}

\begin{abstract}
Let $X$ be the blow-up of $\PP^n_\Q$ at $n+3$ rational points
in linear general position, with $n\ge2$. We prove Manin's
conjecture with Peyre's constant and adelic equidistribution
for every continuous anticanonical metric. We count on the
complement of the divisors defined by the half-spin generators
of the Cox ring.

For H\"older metrics the count up to height $B$ is $B$ times
a polynomial of degree $n+3$ in $\log B$, with a power-saving
error. We determine all its coefficients. The first five are
given by local integrals. Rational fibres of pencils first
contribute to the sixth, which for a split quartic del Pezzo
surface is the constant term of the polynomial.

Cluster exchanges and an average over expanding horocycles
give Peyre's multiheight formula for individual residue classes
of growing modulus.
Limits along faces of the dual effective cone determine the
polar part of the height zeta function for every big class.
They also give the sharp bound $O(B(\log B)^{n-2})$ for the
anticanonical count on proper closed subsets of the open set.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents


\section*{Introduction}
A \emph{split quartic del Pezzo surface} over $\Q$ is a smooth
del Pezzo surface of degree four whose sixteen lines are defined
over $\Q$. For an anticanonical embedding, each line contains
on the order of $B^2$ rational points of height at most $B$.
Removing all sixteen lines leaves a count of order
$B(\log B)^5$. Removing one more curve, a smooth conic
isomorphic to $\PP^1$ over $\Q$, changes the count by a term
of order $B$. We will compute this change and see how the
ten pencils of conics enter the constant term of the
counting polynomial.

Let $X=X_n^{n+3}$ be the blow-up of $\PP^n_\Q$ at $m=n+3$ rational
points in \emph{linear general position}, so any $n+1$ span $\PP^n$.
For $n\ge2$ we prove Manin's conjecture for $X$. In this family
individual rational fibres of pencils first contribute to
the sixth coefficient, counting from the leading term.

Write $L$ for the pullback of the hyperplane class, $E_i$ for the exceptional divisors and
$A=L-\sum_i E_i$. For each subset $I\subseteq[m]=\{1,\ldots,m\}$ of odd cardinality
there is a unique effective divisor of class
\[ D_I=\frac{|I|-1}{2}A+\sum_{i\in I}E_i . \]
We use $D_I$ for both the divisor and its class. The sections defining
these $2^{m-1}$ divisors generate the \emph{Cox ring} of $X$,
the direct sum of the spaces of sections of line bundles graded
by the Picard group $\Pic X$~\cite[Theorem~1.2]{CT}.
Their classes correspond to the weights of a half-spin representation
of type $D_m$~\cite{SV}. We call the $D_I$ \emph{half-spin divisors}
and count on $U=X\setminus\bigcup_I D_I$.

The Picard rank is $r=m+1$. The anticanonical class
$-K_X=(n+1)L-(n-1)\sum_i E_i$ is \emph{big}, meaning that it
lies in the interior of the cone generated by effective
divisors in $\Pic X\otimes_\Z\R$.
For $n\ge4$ it has negative degree $3-n$ on the strict transform
of a line joining two centres.

An \emph{adelic metric} on $-K_X$ consists of continuous norms
at all places $v$ of $\Q$, induced by an integral model at almost
all $v$. We call it \emph{H\"older} if the norm of each local
algebraic frame is locally H\"older continuous in coordinates.
For $P\in X(\Q)$ and any nonzero rational element $s$ of the fibre
at $P$, let $H(P)=\prod_v\|s\|_v^{-1}$. Manin's conjecture
predicts that $N_H(B)=\#\{P\in U(\Q):H(P)\le B\}$ has order
$B(\log B)^m$~\cite{BM,FMT}. For the formulation with big anticanonical
class see~\cite[Definition~3.1, Formula~3.6 and Remark~3.7(iii)]{P03}.

Write $\Q_\infty=\R$ and $X(\A_\Q)=\prod_v X(\Q_v)$. In local
coordinates $z_1,\ldots,z_n$ on $X$ the \emph{anticanonical measure}
$\tau_{v,H}$ has density $\|(\mathrm dz_1\wedge\cdots\wedge
\mathrm dz_n)^{-1}\|_v$ with respect to additive measure. We use
Lebesgue measure at infinity and give $\Z_p$ mass one at $p$.
In the normalization of~\cite{P95,P03}, the \emph{Tamagawa measure}
and Peyre's constant are
\begin{equation}\label{eq:constant}
 \tau_H=\tau_{\infty,H}\otimes\prod_p(1-p^{-1})^r\tau_{p,H},\qquad
 \alpha(X)=\frac{m-1}{2(m-2)m!},\qquad
 c_H=\alpha(X)\tau_H(X(\A_\Q)).
\end{equation}
The Galois cohomology factor in Peyre's constant is one since
the geometric Picard group has a basis defined over $\Q$. Weak
approximation follows from that on $\PP^n$, as the common open
set is dense at every place. We compute $\alpha(X)$ in
Section~\ref{sec:geometry} and the local masses in Section~\ref{sec:measure}.

We impose a fixed semialgebraic condition $\cA_\infty$ on $X(\R)$
and congruences of varying level $\qlev\ge1$. In the graph of the
projections from the centres (Section~\ref{sec:lifts}) we reduce
primitive coordinates in each projective factor modulo $\qlev$,
up to units. Let $\cA_f\subseteq\prod_p X(\Q_p)$ be the inverse image
of any set of residue classes, with no restriction for $\qlev=1$.
Since the graph map is a closed embedding, varying $\qlev$ and
the residue classes gives every compact open condition at the
finite places. Write $\cA=\cA_\infty\times\cA_f$ and let $N_H(B;\cA)$ count the
points with diagonal image in $\cA$. Implied constants may depend on
the centres, metrics and real condition, but are uniform in the
level and the choice of classes.

\begin{mainthm}\label{thm:anticanonical}
\pdfbookmark[2]{Theorem A. Anticanonical heights}{mainA}
For every continuous adelic metric on $-K_X$ we have
$N_H(B)\sim c_H B(\log B)^m$. The points equidistribute on
$X(\A_\Q)$ for the probability measure $\tau_H/\tau_H(X(\A_\Q))$.

For a H\"older metric there are real coefficients $c_j(\cA)$
such that for every $\eta>0$ we have, uniformly in the level,
\begin{equation}\label{eq:main}
 N_H(B;\cA)=B\sum_{j=0}^m c_j(\cA)(\log B)^j
                         +O_\eta(\qlev^\eta B^{1-\delta}).
\end{equation}
Here $\delta=\delta(\eta)>0$ and $c_m(\cA)=\alpha(X)\tau_H(\cA)$.
\end{mainthm}

For any two defining sections whose indices differ in two
labels we may require their values to be coprime at a chosen
set of primes. The error in \eqref{eq:main} is uniform even
if we do this for all such pairs with a different set of
primes for each (Corollary~\ref{cor:coprime}).

Examples of H\"older metrics include those with locally constant
norms at finite places and continuous semialgebraic norms at
infinity. For the latter apply the \L ojasiewicz
inequality~\cite[Theorem~2.12]{Coste} to pairs of points in a
compact semialgebraic chart. Throughout, $O$ and $\ll$ denote upper bounds up to a
constant factor and $\asymp$ denotes bounds in both directions.

\subsection*{Split quartic del Pezzo surfaces}
De la Bret\`eche and Browning~\cite{dBB} proved
Manin's conjecture for a smooth quartic del Pezzo surface of
Picard rank five. For smooth quartic del Pezzo surfaces over
$\Q$ with a rational point and a conic defined over $\Q$,
Browning and Sofos~\cite[Theorem~1.1]{BS} proved upper and lower
bounds of the predicted order.

In the split case Theorem~\ref{thm:anticanonical} gives all
six terms of the asymptotic expansion, including those of
orders $B\log B$ and $B$.

\begin{surfacecor}
Let $X$ be a split quartic del Pezzo surface over $\Q$ and let
$U$ be the complement of its sixteen lines. Fix any anticanonical
embedding $X\hookrightarrow\PP^4$ over $\Q$. Let $H(P)$ be the
largest absolute value of the coprime integral coordinates of
the image of $P$. Then for some $\delta>0$ we have
\[ N_H(B)=B\sum_{j=0}^5 c_j(\log B)^j+O(B^{1-\delta}),\qquad c_5=\frac{\tau_H(X(\A_\Q))}{180}. \]
\end{surfacecor}
\begin{proof}
Such a surface is the blow-up $X_2^5$ of the plane at five rational
points, no three collinear~\cite[Section~1]{Der}. The divisors
$D_I$ are the five exceptional curves and the strict transforms
of the ten lines joining pairs of centres and of the conic
through all five. In a local frame $e$ of $-K_X$ write the five sections
of the embedding as $t_i e$. The metric
$\|e\|_v=(\max_i |t_i|_v)^{-1}$ induces $H$ by the product
formula. It is locally Lipschitz at infinity and locally constant
at the finite places. Taking $m=5$ in~\eqref{eq:constant} and~\eqref{eq:main}
gives the assertion.
\end{proof}

A single conic already explains why the constant term
requires special care. Let $C$ be the strict transform of a
line over $\Q$ through exactly one centre.
The anticanonical embedding maps $C$ to a smooth plane conic.
Choose coordinates over $\Q$ so that its parametrization is
$[s:t]\mapsto[s^2:st:t^2:0:0]$ and use the corresponding height.
Take $\cA_\infty=C(\R)$ with no finite condition. We count coprime
pairs $(s,t)$ up to sign with $\max(|s|,|t|)\le\sqrt B$, apart
from finitely many points on the sixteen lines. M\"obius inversion
gives $N_H(B;\cA)=12B/\pi^2+O(\sqrt B\log B)$. Hence
$c_5(\cA)=\cdots=c_1(\cA)=0$ and $c_0(\cA)=12/\pi^2$.
A real condition of Tamagawa measure zero can therefore affect
the term of order $B$. At the end of Section~\ref{sec:coeff}
we recover this value from the local measures on the conic.

\subsection*{Multiheights and big classes}
Let $V=\operatorname{Hom}(\Pic X,\R)$, with Lebesgue measure
$\dd h$ giving the dual Picard lattice covolume one.
For $h\in V$ write $t(h)=h(-K_X)$. The \emph{dual effective cone}
$\C$ is defined by $h(D_I)\ge0$ for all odd $I$, since the
$D_I$ generate the effective cone. Write
$\Delta(h)=\min_I h(D_I)$. Inside $\C$ this is comparable
to the distance to the boundary.

Choose continuous adelic metrics on a basis of $\Pic X$ and
extend them by tensor products. Evaluation of the logarithms
of the heights defines the \emph{multiheight} $\ell_*(P)\in V$.
The induced anticanonical height $H_*$ satisfies
$\log H_*(P)=t(\ell_*(P))$.

\begin{mainthm}\label{thm:multiheight}
\pdfbookmark[2]{Theorem B. Multiheights}{mainB}
Let $K\subset V$ be a bounded Borel set with boundary of
Lebesgue measure zero. Fix a Borel set $\mathcal D\subseteq
X(\A_\Q)$ with $\tau_{H_*}(\partial\mathcal D)=0$.
Let $E=X(\R)\times\cA_f$ be a nonempty congruence condition.
There exists $\kappa>0$ such that as $\Delta(h)\to\infty$,
\begin{equation}\label{eq:ray}
 e^{-t(h)}\#\{P\in U(\Q)\cap\mathcal D\cap E:\ell_*(P)-h\in K\}
       =\tau_{H_*}(\mathcal D\cap E)\int_K e^{t(x)}\dd x+o(1)
\end{equation}
uniformly for $\qlev\le e^{\kappa\Delta(h)}$ and all choices
of residue classes. If $\mathcal D$ depends only on the real
place, the error is $o(\tau_{H_*}(E))$.

Suppose the metrics are H\"older, $K$ is semialgebraic and
$\mathcal D$ imposes only the semialgebraic condition
$\cA_\infty$ at infinity. For each $\eta>0$ there is a
$c_\eta>0$ such that at every level the error is
$O_\eta(\min\{1,\qlev^\eta e^{-c_\eta\Delta(h)}\})$.
\end{mainthm}

At level one, with $h=(\log B)v$ for $v$ in the interior of $\C$,
\eqref{eq:ray} gives Peyre's formula on $U$~\cite[Question~4.8]{Beyond}. We do not require the
normal crossings hypothesis of~\cite[Hypotheses~3.27(i)]{Beyond}.
For smooth proper split toric varieties over $\Q$,
Bongiorno~\cite{Bon} proved the formula with a power saving
for the natural toric heights and finite unions of compact
polyhedra. For flag varieties over $\Q$, Huang and de
Saxc\'e~\cite[Theorem~2.1]{HDS} used equidistribution of
translated horospherical measures to count points whose
multiheights lie in translates of a compact domain with
smooth boundary along a fixed interior ray.

In Theorem~\ref{thm:multiheight} the direction $h/\|h\|$
may approach a face provided every $h(D_I)$ tends to infinity.
If $K$ has positive volume and the real condition has positive
measure, the relative error tends to zero even for a single
nonempty residue class. Under the quantitative hypotheses it
is $O_\eta(\qlev^{n+\eta}e^{-\delta_\eta\Delta(h)})$ for some
$\delta_\eta>0$. Along a fixed interior ray this gives a
power saving for levels up to a sufficiently small power of $B$.
Conversely, there is a constant $C_K>0$ such that for every
$\qlev>C_K e^{\Delta(h)}$ some nonempty residue class contains
no point of $U(\Q)$ with multiheight in $h+K$
(Section~\ref{subsec:interior}).

For a big real divisor class $D$ we define $\log H_D$ by
taking the corresponding real linear combination of logarithmic
heights on a Picard basis. In particular every adelic metric on a
big line bundle is allowed, as explained in
Section~\ref{sec:count}. Let $a_D$ be the least $a$ such that
$aD+K_X$ lies in the effective cone. Let $b_D$ be the codimension
of the smallest face of this cone containing $a_D D+K_X$
\cite{BM,BT}. Write $N_D(B;\cA)$ for the count in $U(\Q)\cap\cA$
with $H_D(P)\le B$.

\begin{mainthm}\label{thm:big}
\pdfbookmark[2]{Theorem C. Height zeta functions of big classes}{mainC}
For every big real class $D$ and H\"older height $H_D$, the
\emph{height zeta function}
$Z_D(s;\cA)=\sum_{P\in U(\Q)\cap\cA}H_D(P)^{-s}$ converges
absolutely for $\Re s>a_D$ and extends meromorphically to
$\Re s>a_D-\delta_D$ for some $\delta_D>0$. Its only possible
pole there is at $a_D$, of order at most $b_D$.
There is a polynomial $P_D$ of degree at most $b_D-1$ such
that for every $\eta>0$, with some $\delta>0$ depending
on $D$ and $\eta$,
\begin{equation}\label{eq:bigcount}
 N_D(B;\cA)=B^{a_D}P_D(\log B;\cA)
                      +O_\eta(\qlev^\eta B^{a_D-\delta}).
\end{equation}
If $\cA$ has positive Tamagawa measure, the order and the
degree are exactly $b_D$ and $b_D-1$. For continuous
metrics and fixed conditions of positive mass the count is
asymptotic to a positive constant times $B^{a_D}(\log B)^{b_D-1}$.
\end{mainthm}

For $D=-K_X$ we have $a_D=1$ and $b_D=r$, so
\eqref{eq:bigcount} specializes to \eqref{eq:main}.
Proposition~\ref{prop:polar} describes the polar terms and
\eqref{eq:leading} gives the leading coefficient. We also
obtain a continuation in several variables
(Corollary~\ref{cor:many}).

An anticanonical height bound includes points at bounded
depth, even for large $B$. In \eqref{eq:main} the level
affects both the error and the coefficients.
By Lemma~\ref{lem:mellin}, $c_{m-i}(\cA)\ll(\log(2\qlev))^i$.
Thus for $\log\qlev=o(\log B)$ the lower terms together are
$o(B(\log B)^m)$ uniformly over all sets of residue classes.

\subsection*{Closed subsets and lower-order terms}
The open set $U$ is maximal for Theorem~\ref{thm:anticanonical}. Every nonempty Zariski open
subset of a $D_I$ contributes $\gg B^{n/(n-1)}$ points
of anticanonical height at most $B$ (Proposition~\ref{prop:omitted}).
Inside $U$, the contribution of any proper closed subset
is $O(B(\log B)^{n-2})$. The exponent of $\log B$ thus drops by at least five.

To explain this difference we use several identifications of
$U$ with open subsets of $(\PP^1)^n$. Each factor gives a
pencil. Projecting onto any nonempty proper subset of the
factors gives a family of fibres in $U$. Suppose that a proper closed
subset $Y\subset U$ defined over $\Q$ contains a nonempty
fibre over a rational point. If $h$ is the largest dimension
of such a fibre, the count on $Y$ has order $B(\log B)^{h-1}$.
If there is no such fibre we obtain $O(B^{1-\delta})$. Theorem~\ref{thm:closed} gives the
leading constant and treats every big class.

In particular a fibre of a single pencil has dimension $n-1$.
It contributes to $c_{n-2}=c_{m-5}$, the sixth coefficient in
\eqref{eq:main}. Fix a finite condition of positive mass. The first five
coefficients have integrable densities in the real variable.
Every linear combination involving a later coefficient is
unbounded in both directions as the real condition varies
over semialgebraic sets (Corollary~\ref{cor:densities}).
We give formulas for the first six coefficients in
Proposition~\ref{prop:six} and for all coefficients in
Theorem~\ref{thm:coefficients}.

\subsection*{Method of proof}

Blowing up four points in the plane, no three collinear, gives
a split quintic del Pezzo surface. Bernert, Derenthal and
Wilsch prove adelic equidistribution on this surface over
number fields for arbitrary anticanonical heights
\cite[Theorem~1.7]{BDW}. More generally, for $\PP^n$ with
$n+2$ centres the Cox ring is the Pl\"ucker ring of
$\Gr(2,n+3)$~\cite[Remark~3.9]{CT}. In~\cite{Frame} we used
the type $A_n$ cluster structure on this ring to count rational
points. Once we fix a nonzero minor, we
can recover a matrix up to the action of $\mathrm{SL}_2$, one
column at a time, from the minors through its two labels.

With $n+3$ centres we use exchange relations from the cluster
structure constructed in joint work with Hua~\cite{FH}. After a sequence of Cremona
transformations we choose three labels. This choice, together
with the signs recording the transformations, gives a
\emph{marking}. The three labels specify four divisors and
the remaining labels give $n$ pencils. Each pencil has four
distinguished reducible members, one through each chosen
divisor. The markings divide the dual effective cone into
chambers.

On an integral lift the sections defining the four divisors
take integer values and each pencil gives a vector in a plane
lattice. To count the vectors in a box uniformly in the shape of the lattice,
we adjoin the labels one at a time. Up to a common scalar and
fixed rational factors, the adjacent minors of the plane of
possible extensions are products of previously chosen entries.
This follows from the cluster exchanges (Lemma~\ref{lem:minors} and
Figure~\ref{fig:squares}). We use the resulting bound to control
the contribution of large common divisors in the sieve.

When a pencil is sufficiently large we can replace the sum
over its two coordinates by an integral. Scaling the pair
then makes the integral of a directional derivative vanish.
Along the central ray, where all $D_I$ have equal value,
no pencil is large in this sense. We return to projective
space and use the two-dimensional kernel of the matrix of
centres to average over representatives of a lift. The
resulting product of functions on expanding horocycles
involves pairwise linearly independent forms in two variables.
Translation in the kernel of one form and Cauchy--Schwarz
eliminate one factor at a time. The spectral gap gives a
power saving (Proposition~\ref{prop:horo}).

In Section~\ref{sec:transport} we deduce Theorem~\ref{thm:multiheight}
by writing the centre of a translate as a nonnegative combination
of pencil directions and one further direction. We vary the
largest coefficients together along the path \eqref{eq:cappath}.
Every pencil that moves is then large enough for the integral
approximation. The resulting estimate for translations also
gives a limiting measure along each face, invariant under
translations parallel to that face.
We subtract the limits along larger faces in decreasing order
of dimension. The remaining measures decay exponentially
against smooth tests. Taking Laplace transforms and then
residues proves Theorems~\ref{thm:anticanonical} and~\ref{thm:big} in
Sections~\ref{sec:faces} and~\ref{sec:count}.

The geometry of the faces explains the change at the sixth
coefficient. Up to codimension four, a face of codimension $i$
lies on exactly $i$ facets. The first exceptions occur in codimension
five, where eight facets correspond to the eight factors
of the four reducible members of a pencil. The limiting measure then involves a sum over
rational fibres. We identify these measures in
Sections~\ref{sec:quotient} and~\ref{sec:boundary} and use
them to compute the coefficients in Section~\ref{sec:coeff}.

For the quartic surface these six coefficients give the
entire polynomial (Section~\ref{subsec:pencil}). In higher
dimensions several pencils may contribute together. We
separate their contributions by inclusion--exclusion on
the faces of an orthant. The same identity recovers all the
coefficients from integrals over bounded regions, with an
exponentially small error in a common cutoff parameter.

\section{Markings and exchange relations}\label{sec:geometry}

We use two descriptions of the same sections. A product of
projective lines gives the pencil coordinates for the lattice
estimates. The Gale transform gives equations in projective
space and the two parameters needed near the central ray.

\subsection{Sign changes}
For $h\in V$ write $t=h(-K_X)$ and $y_i=h(A)+2h(E_i)$.
These are linear coordinates on $V$, since
\begin{equation}\label{eq:spin}
 t=\sum_i y_i-2h(A),\qquad
 4h(D_I)=t+\sum_{i\in I}y_i-\sum_{i\notin I}y_i.
\end{equation}
We use $t,y_i$ also for the coordinate functions, writing
$t(h),y_i(h)$ when needed. In particular $t$ denotes $-K_X$
under the identification $V^*=\Pic X\otimes\R$.

Cremona transformations realize all even changes of signs of
the $y_i$. To change two signs, apply the standard transformation
based at the $n+1$ points other than $i,k$. This map inverts
the homogeneous coordinates on the dense torus. After blowing up the coordinate
points it exchanges each exceptional divisor with the opposite
hyperplane. It is an isomorphism near the two remaining points.
The coordinate ratios of the two remaining points stay
distinct, so the new centres are in linear general position.
The resulting birational map of blow-ups is a \emph{small modification},
that is, an isomorphism in codimension one. Identify the Picard
groups by strict transform and use primes for classes on the new
model. Before interchanging $i,k$ we have $E_i'=E_i$, $E_k'=E_k$ and
$E_j'=E_j+A+E_i+E_k$ for $j\ne i,k$. Preservation of the canonical
class gives $A'=A-2(A+E_i+E_k)$. Interchanging $i,k$ now changes
the signs of $y_i,y_k$ and fixes all other coordinates.

Write $S\Del S'$ for symmetric difference. By \eqref{eq:spin}
changing the signs in an even set $R$ sends $D_I$ to
$D_{I\Del R}$. Thus every $D_I$ is the transform
of an exceptional divisor and is therefore prime. It is the
only effective divisor in its class, since the same holds for an
exceptional divisor and sections of a line bundle on a smooth
variety extend across codimension two. In the notation of
\cite[Theorem~1.2]{CT} the remaining generators besides the $E_i$
have $k=(|I|-1)/2$ and multiplicity $k$ at the centres outside $I$. The points lie on a
rational normal curve as recalled in Section~\ref{subsec:gale}.
Monomials in the generators span each graded piece over $\overline\Q$
by that theorem, hence over $\Q$ by descent.
It follows that the $D_I$ generate the effective cone. Their sum
is $2^n(-K_X)$ and their classes span the Picard group over $\R$,
which proves bigness.

\subsection{Markings and pencils}
Choose a triple $T\subseteq[m]$ and write $J=[m]\setminus T$.
Choose projective coordinates $[z_0:(z_j)_{j\in J}]$ in which
the points of $J$ and one point of $T$ are the coordinate points,
the latter on the $z_0$-axis. Scale so that a second point of $T$
has all coordinates one. The last point has coordinates
$[1:(\lambda_j)_{j\in J}]$, with the $\lambda_j$ distinct and
different from $0,1$ by linear general position.
The pencils $[z_j:z_0]$ give the small modification
of~\cite[Remark~1.4]{LM}
\[ X\dashrightarrow Y=\Bl_{o_1,\ldots,o_4}(\PP^1)^n,\qquad o_1=0,\quad o_2=\infty,\quad o_3=1,\quad o_4=(\lambda_j)_{j\in J}. \]
Here $0,\infty,1$ denote constant tuples. We check the assertion
under our hypothesis on the centres. For each $j\in J$ the
exceptional divisor over the $j$th coordinate point maps
birationally to the divisor with $j$th coordinate infinite.
The strict transform of $z_0=0$ maps birationally to the exceptional
divisor over $\infty$ by reciprocal coordinates. The other three
blow-ups agree on the affine chart.
All changes of model above restrict to isomorphisms on the
complements of the corresponding $D_I$. This follows on the
coordinate tori, since their boundaries are among the omitted divisors.

Denote the four exceptional classes on $Y$ by $C_a$ in the order
of the centres. Over $0,1,(\lambda_j)_j$ we have the three
exceptional classes with labels in $T$, and over $\infty$ we have
$D_T=L-\sum_{j\in J}E_j$. Thus the four classes are the $D_I$
for odd $I\subseteq T$.
Denote the pullback from factor $j$ by $F_j$. We have
\begin{equation}\label{eq:pencil}
 F_j=L-\sum_{k\in J\setminus\{j\}}E_k
     =D_I+D_{(T\setminus I)\cup\{j\}}\qquad (I\subseteq T,\ |I|\text{ odd}).
\end{equation}
The four products of defining sections give four distinct
hyperplanes through the $n-1$ indicated points. Any two products
form a basis of $H^0(X,F_j)$. Since the map to $Y$ is an isomorphism in codimension one,
$C_a,F_j$ form an integral basis of $\Pic X$. The formula for the
canonical divisor of a blow-up gives
\begin{equation}\label{eq:canonical} -K_X=2\sum_{j\in J}F_j-(n-1)\sum_{a=1}^4 C_a. \end{equation}

A \emph{marking} consists of the triple $T$ and a sign for each
$y_j$, $j\in J$. Extend the changes to an even set using a label
of $T$ if necessary. Changing two signs in $T$ permutes the $C_a$
and preserves the $F_j$. For each marking we fix one realization
as above. We use $L,E_i$ for classes in the original basis unless we
explicitly work on the new model. The coordinates $y_i$ in a
marking always include its signs.

\subsection{Half-spin coordinates and cluster exchanges}\label{subsec:spin}
Fix $c\in T$. To index the sections by even subsets of
$[m]$ we write
$p_S$ for a nonzero section of class $D_{S\Del\{c\}}$ in this
marking. These are the \emph{half-spin coordinates}
of~\cite[Lemma~2.1]{SV}. We work over $\Q$ and allow fixed nonzero
rational factors in the choice of sections. In subscripts we write a set of distinct labels
by juxtaposing them. In particular $p_{ab}=p_{\{a,b\}}$ and
$S\Del a=S\Del\{a\}$.

For a four-element set $Q$ and even $S$, the four products
\begin{equation}\label{eq:four}
 p_{S\Del R}\,p_{S\Del(Q\setminus R)},\qquad
 R\subseteq Q,\quad |R|\ \text{even},
\end{equation}
where complementary choices are identified, span a pencil,
and any two are independent. This is the \emph{four-label pencil}
of~\cite[Lemma~5.4]{FH}. To deduce it from~\eqref{eq:pencil},
choose $d\in Q$ and change the signs in $S\Del\{c\}\Del\{d\}$.
The eight factors now have as indices the odd subsets of $Q$,
paired by complementation. Apply~\eqref{eq:pencil} with any
three of these four labels.

A \emph{seed} specifies algebraically independent variables
and their exchange rules. A \emph{mutation} replaces a
mutable variable by its exchange partner. Their product is
a sum of two monomials in the other variables, with
coefficients. Frozen variables do not change.

For general centres the following pairs form the
\emph{doubled seed} of~\cite[Sections~5.5--5.6]{FH}. Write $T=\{a,b,c\}$, fix $j\in J$
and order the labels other than $a,b$ as $i_0,\ldots,i_n$,
starting with $j,c$. Thus $a,b,j,c$ correspond to
$r,s,3,N$ in~\cite{FH}. Starting from $S_0=\{a,j\}$ define
\[ S_l=S_{l-1}\Del\{b,i_{l-1}\},\qquad 1\le l\le n+1. \]
At position $l$ take the pair $p_{S_l},p_{S_l\Del ab}$,
up to nonzero scalars. Positions $0,n+1$ are frozen and
$1,\ldots,n$ are mutable. For $1\le l\le n$ the two
exchanges use the pencil on $\{a,b,i_{l-1},i_l\}$.
For example, at position one they are
\begin{align*}
 p_{ab}p_{jc}&=\alpha_1 p_{aj}p_{bc}+\beta_1 p_{bj}p_{ac},\\
 p_\varnothing p_{abcj}&=\alpha_2 p_{aj}p_{bc}+\beta_2 p_{bj}p_{ac}.
\end{align*}
By~\eqref{eq:four} the coefficient pairs are independent and
have no zero entries. The sections at positions one and two
are those of the four $C_a$, independently of $j$.

Mutating both variables at position $l$ interchanges
$i_{l-1}$ and $i_l$ in the ordering, up to interchanging
the two variables there, with $S_0$ unchanged
\cite[Proposition~5.7]{FH}. Thus every line $\Q p_S$ occurs.
Indeed order the labels of $(S\Del S_0)\setminus\{a,b\}$
first. At the end of this initial sequence the two indices
agree with $S$ off $\{a,b\}$, and parity gives the claim.
For $n=2$ the principal part of the exchange matrix is the
signed adjacency matrix of a directed four-cycle. Mutating
at two consecutive vertices gives an orientation of the Dynkin
diagram $D_4$, so the seed has type $D_4$~\cite[Theorem~1.4]{FZ2}.

In Section~\ref{sec:uniform} we use only the first exchange,
in different markings, to compare determinants and control
divisibility. For every configuration in linear general position
this exchange follows directly from \eqref{eq:four}, since
any two of the four products form a basis of the pencil.

To compare sections whose labels differ in more than four places,
we use the odd determinants of Castravet and Tevelev. They will
also describe the restrictions of the sections to exceptional
divisors in Section~\ref{subsec:omitted}.

\subsection{The Gale transform and the determinantal equations}\label{subsec:gale}
Represent the centres by the columns of a rank $n+1$ matrix
with $m$ columns. Its kernel has dimension two. Choose two vectors forming a basis of this kernel as the rows
of a second matrix. Its columns represent distinct
points of $\PP^1$, the \emph{Gale transform} of the centres.
Indeed any two columns are independent since the complementary
$n+1$ centres are linearly independent. Choose an affine coordinate
in which these points have finite coordinates $\theta_i$.
Rescaling the original representatives, we obtain the model
\[ \PP^n=\PP\big(\Q^m/\langle\mathbf 1,\boldsymbol\theta\rangle\big),\qquad \mathbf 1=(1,\ldots,1),\quad \boldsymbol\theta=(\theta_i)_{i=1}^m , \]
with the centres given by the coordinate vectors. In particular
they lie on a rational normal curve. Indeed the matrix with
columns $(1,\theta_i,\ldots,\theta_i^n)^{\mathrm t}$ has kernel
spanned by $(\lambda_i^\circ)_i$ and $(\lambda_i^\circ\theta_i)_i$ for
$\lambda_i^\circ=\prod_{j\ne i}(\theta_i-\theta_j)^{-1}$ by Lagrange
interpolation. Rescaling its columns by $\lambda_i^\circ$ recovers
the same quotient.

For $I$ of size $2d+1$, $d\ge1$, use the determinant
of~\cite[Theorem~1.1]{CT} with the exceptional variables set equal to one,
\begin{equation}\label{eq:odd}
 G_I(z)=\det\big(1,\theta_i,\ldots,\theta_i^d,\ z_i,z_i\theta_i,\ldots,z_i\theta_i^{d-1}\big)_{i\in I}.
\end{equation}
Here $z=(z_i)\in\Q^m$ represents a vector in the quotient, and
we order the rows by increasing index. Adding a linear combination of
$\mathbf 1,\boldsymbol\theta$ to $z$ preserves the determinant.
Its monomials are exactly the squarefree products of $d$ of the
$z_i$, $i\in I$. Indeed each coefficient is, up to sign, a product
of two nonzero Vandermonde determinants. At a coordinate point
the multiplicity is therefore $d-1$ for $i\in I$ and $d$ otherwise.
These orders can be checked before passing to the quotient, since
the quotient map is a linear surjection. Thus the strict transform
of $G_I=0$ has class $D_I$ and equals that divisor.

The next relations have the same monomials as the corresponding
\emph{Wick relations} for spinor coordinates~\cite[Section~6]{SV}.
We give the determinant argument so that the nonvanishing of
all coefficients holds for every configuration considered here.

\begin{lemma}\label{lem:long}
For even $S,S'$ with $Q=S\Del S'$ of size at least four,
and any $j\in Q$, there are nonzero rational constants $\gamma_i$
such that
\begin{equation}\label{eq:long}
 p_Sp_{S'}=\sum_{i\in Q\setminus\{j\}}\gamma_i\,
 p_{S\Del ij}\,p_{S'\Del ij}.
\end{equation}
\end{lemma}
\begin{proof}
Make the even change of signs indexed by $S\Del\{c\}\Del\{j\}$.
In the new odd indexing the product on the left has factors
$E_j,D_{Q\setminus\{j\}}$, and the product indexed by $i$
on the right has factors $E_i,D_{Q\setminus\{i\}}$.
All products have the same class. Under the identification of
its sections with forms on projective space with prescribed
multiplicities, they give the $G_{Q\setminus\{i\}}$ for $i\in Q$,
up to nonzero scalars. These are precisely the maximal minors
of the matrix in~\eqref{eq:odd} with all the rows of $Q$ and
$d=|Q|/2-1$. Repeating its first column gives a determinant
equal to zero. Expanding along that column gives the relation.
\end{proof}

\subsection{Chambers}
Write $\C\subseteq V$ for the dual effective cone. It is defined by
$h(D_I)\ge0$ for every odd $I$. In a marking write
$e_a=h(C_a)$, $b_j=h(F_j)$ and $\delta=\sum_a e_a$.
It follows from~\eqref{eq:spin} that
\begin{equation}\label{eq:mark}
 \delta=t-\sum_{j\in J} y_j,\qquad 2b_j=\delta+y_j,\qquad
 2\max_{a<d}(e_a+e_d)=\delta+\max_{i\in T}|y_i|.
\end{equation}
Indeed the six values of $2(e_a+e_d)-\delta$ are the six numbers
$\pm y_i$ for $i\in T$. The \emph{chamber} of this marking is
\[ e_a\ge0,\qquad b_j\ge\max_{a<d}(e_a+e_d)\qquad (j\in J). \]
These conditions mean that the three least absolute coordinates
belong to $T$, the signed coordinates outside $T$ are nonnegative,
and the four chosen divisor values are nonnegative. They imply all
the inequalities of $\C$. In minimizing~\eqref{eq:spin} we may take
all signs outside $T$ negative. If we have to change a sign
to obtain the required parity, the smallest absolute coordinate
lies in $T$. Thus the $2^n\binom m3$ chambers cover $\C$ with
disjoint interiors.

We normalize $\dd h$ to give the dual Picard lattice covolume one.
On $\C$ the pushforward of $\dd h$ by $t$ is $\alpha(X)t^m\dd t$.
To compute $\alpha(X)$ order the four $e_a$ increasingly,
with indices relabeled accordingly. Let $v_1=e_1$,
$v_i=e_i-e_{i-1}$ for $2\le i\le4$ and $w_j=b_j-e_3-e_4$.
These coordinates are nonnegative, and the change of variables
has absolute determinant one. By~\eqref{eq:canonical},
\begin{equation}\label{eq:simplex}
 t=4v_1+m v_2+2(n+1)v_3+(n+1)v_4+2\sum_{j\in J}w_j .
\end{equation}
Integrating over the simplex cut out by \eqref{eq:simplex} gives
\[ \alpha(X)=\frac{2^n\binom m3\,4!}{m!\,4m\cdot2(n+1)^2\cdot2^n}=\frac{m-1}{2(m-2)m!}. \]

For instance, $\alpha(X_3^6)=1/1152$. In this case the $D_I$ are
the six exceptional divisors, the strict transforms of the twenty
planes through triples of centres and those of the six quadric
cones through the centres with vertex at one of them.

For $n=2$ the $40$ chambers, each divided into $4!$ cones by the
order of the $e_a$, give the subdivision used by Das, Lehmann,
Tanimoto and Tosteson for rational curves on quartic del Pezzo
surfaces~\cite[Section~3.1]{DLTT}. Indeed their four ordered
exceptional curves are the $C_a$ in increasing order, and the
six coefficients in their equation~(3.1) are our four differences
$v_i$ and the two $w_j$, up to interchanging the two pencils.

\subsection{Ordering the exceptional classes}\label{subsec:order}
For an even set $R\subseteq[m]$ write $E_i^R=D_{R\Del\{i\}}$
and use $A^R$ for the transform of $A$ by the same sign changes.
Let $a=h(A^R)$ and $d_i=h(E_i^R)$. In these coordinates we have
\begin{equation}\label{eq:star}
 t=(n+1)a+2\sum_i d_i,\qquad y_i^R=a+2d_i ,
\end{equation}
where $y_i^R=(-1)^{\mathbf1_{\{i\in R\}}}y_i$.
Choose $R$ so that the $y_i^R$ are nonnegative except possibly
one with least absolute value. Reorder the labels so that
$d_1\le\cdots\le d_m$. Equivalently $a+d_1+d_2\ge0$ in this
order, and the absolute values of the $y_i^R$ increase weakly.
The \emph{depth} $\Delta(h)$ equals $d_1$, since adding two
new labels $i,j$ to an odd subset increases the divisor value
by $a+d_i+d_j\ge0$. This description
also holds for $h$ outside $\C$. Write $z_i=|y_i|$.

Use the first three labels for $T$. The four initial classes
in this marking are $E_i^R$ for $i\in T$ and
$C_*=A^R+\sum_{i\in T}E_i^R$, with $h(C_*)$ the largest of the
four. We have $F_j=C_*+E_j^R$ for $j\notin T$. For a general
marking we call
$u_j=b_j-\max(\delta/2,\max_a e_a)$ the \emph{gap} for the
$j$th pencil. In the marking just chosen this gives
\begin{equation}\label{eq:ugap}
 u_j=\min\{z_j/2,d_j\}=\min\{a/2+d_j,d_j\}\qquad(j\ge4).
\end{equation}
The same formula holds for any ordering within a tie among the
$z_i$, with the signs chosen as above. In a chamber all gaps
are nonnegative. They measure how far the scale of a pencil
exceeds the two bounds needed for a lattice basis in
Section~\ref{sec:planes}.

We distinguish the \emph{central ray} through the vector
$h_c$ with $t(h_c)=4$ and $y_i(h_c)=0$ for all $i$.
By \eqref{eq:spin} we have $h_c(D_I)=1$ for all odd $I$.
We also use the following finite set $\mathscr R$ of directions.
For each $i$ and each choice of sign, let $v_i^\pm$ have $t=2$,
$y_i=\pm2$ and all other $y_j=0$. For each even $R$, let $v^R$
be the vector dual to $A^R$ in the basis $A^R,E_i^R$. It has
$t=n+1$ and all $y_i^R=1$. Every vector in this list belongs to
$\C$ by \eqref{eq:spin}. We call the $v_i^\pm$ \emph{pencil
directions}. Indeed in any marking the vector dual to $F_j$
in the basis $C_a,F_l$ is $v_j^+$ or $v_j^-$, with sign chosen
so that its signed coordinate at $j$ equals two.

For $h\in\C$ the gaps have a useful geometric interpretation.
Choose signs $\sigma_i$ with $y_i=\sigma_i z_i$ and write
$v_i=v_i^{\sigma_i}$. If $a\ge0$, take the signs from the
ordered basis even at zero. We have
\begin{equation}\label{eq:decomposition}
 h=\lambda v_0+\sum_{i=1}^m u_i v_i,\qquad
 (\lambda,v_0,u_i)=
 \begin{cases}
 (a,v^R,d_i) & (a\ge0),\\
 ((t-\sum_j z_j)/4,h_c,z_i/2)&(a<0).
 \end{cases}
\end{equation}
Indeed compare the $t,y_i$ coordinates using \eqref{eq:star}.
For $a<0$ the coefficient $\lambda$ equals $-a/2$ if all
$y_i^R\ge0$ and $d_1$ otherwise. Thus all coefficients are
nonnegative. We have $u_1\le\cdots\le u_m$, and for $i\ge4$
the $u_i$ are exactly the gaps in \eqref{eq:ugap}. We use this
decomposition to move within $\C$ in Section~\ref{subsec:path}.

\section{Integral lifts and heights}\label{sec:lifts}

\subsection{A reference metric}
The classes $L$ and $L-E_i$ form an integral basis of $\Pic X$.
For $L$ take the coordinate sections and for $L-E_i$ a basis
of the lattice of integral linear forms that vanish at the
$i$th centre. These linear systems are
base-point-free on $X$. Their product embeds $X$ as the closure
of the graph of the projections from the centres. Indeed each
projection resolves the blow-up at one point and the centres
are disjoint. The maximum norms in the projective factors give
\emph{reference metrics} on the basis at all places, hence
on every class by tensor products and duals. We denote the
induced height of $-K_X$ by $H_0$. Write
\[ H(P)=H_0(P)\prod_v f_v(P),\qquad f_v=\|\cdot\|_{v,0}/\|\cdot\|_v . \]
All $f_v$ are bounded above and below by positive constants, and
almost all are identically one. We have
$\dd\tau_{v,H}=f_v^{-1}\dd\tau_{v,0}$.

A \emph{lift} of a point $P$ consists of an identification with
the ground field of each of the $r$ basis fibres at $P$.
Extending by tensor products and duals gives a scalar value
for every section, compatibly with multiplication.
We use the same symbols for sections and their values when the lift
is understood. Together the lifts form a \emph{universal torsor} under
the split torus $\mathbb G_{\mathrm m}^r$. We use its restriction
to $U$.

Denote the vectors of values of the chosen sections of $L$ and
$L-E_i$ by $Z$ and $W_i$, respectively. At a finite prime $p$ a
lift is \emph{normalized} if
\begin{equation}\label{eq:norm} \|Z\|_p=\|W_i\|_p=1\qquad(1\le i\le m), \end{equation}
where the norms are the largest absolute coordinates.
Equivalently each vector is integral with a unit coordinate.
A rational point has exactly $2^r$ rational lifts normalized at all
finite places, since each nonzero rational vector has two primitive
integral representatives. We call these \emph{integral lifts}.

For a real lift let $\ell\in V$ have values $\log\norm{Z}$ and
$\log\norm{W_i}$ on the basis, using the maximum norm. If $g$
is a section of class $D$, then
\begin{equation}\label{eq:normreal}
 |g|=\exp(\ell(D))\,\|g(P)\|_{\infty,0}.
\end{equation}
On a normalized $p$-adic lift we likewise have
$|g|_p=\|g(P)\|_{p,0}$. In particular for an integral lift
$t(\ell)=\log H_0(P)$. We use this normalization on $X$ in every marking.

\subsection{Coordinates on the two models}
Choose the sections $p_S$ once for the original odd labels and
reindex them in the different markings. For one marking let
$x_a$ be the chosen section of $C_a$. The four $x_a$ are exactly
the $p_S$ for even $S\subseteq T$. Let $U_j$ be the pair of sections
of $F_j$ giving the coordinates of the $j$th factor of $Y$, and
write $\bu=(U_j)_{j\in J}$. We rescale each section $p_S$ and
each pair $U_j$ by fixed rational numbers to make their values
integral on all normalized lifts at every prime. To see this, outside
a fixed finite set of primes the graph model is the blow-up along
disjoint sections and all the chosen sections extend to it.
At the other primes their norms are bounded by compactness.

Take a primitive integral linear form $L_{aj}$ vanishing at the
$j$th coordinate of $o_a$. Formula~\eqref{eq:pencil} gives
\begin{equation}\label{eq:linear}
 L_{aj}(U_j)=c_{aj}x_a p_{S(a,j)},\qquad c_{aj}\in\Q^\times ,
\end{equation}
where $S(a,j)$ is the even index of the complementary factor
in~\eqref{eq:pencil}.
All these values are nonzero over $U$. The numbers $\bx=(x_1,\ldots,x_4)$
and the vectors $\bu$ determine a lift uniquely. Indeed the pencil
values $[U_j]\in\PP^1$ recover the point of $U$ and the
coordinates specify the identifications of the fibres of
$C_a,F_j$. Conversely any nonzero $x_a$ and vectors $U_j$
with $([U_j])_{j\in J}\in U$ in the product model specify a lift.
Thus the $2n+4$ entries of $(\bx,\bu)$ give birational
coordinates on the torsor. By \eqref{eq:linear} the full
array of $p_S$ determines these coordinates.

We record the form of other sections in these coordinates.
If $D=\sum_j k_j F_j+\sum_a l_a C_a$ has a nonzero section $g$,
then
\begin{equation}\label{eq:poly}
 g=\prod_a x_a^{l_a}\,G(\bu)
\end{equation}
for a polynomial $G$ homogeneous of degree $k_j$ in each $U_j$.
Indeed on the product away from the centres the quotient by the
exceptional sections extends across the missing points by normality.
If $l_a<0$, $G$ vanishes to order at least $-l_a$ at $o_a$.
In particular the expressions for $Z,W_i$ are polynomials in
$\bu$ and Laurent polynomials in $\bx$. For $p_S$ we have
\begin{equation}\label{eq:multilinear}
 k_j=\mathbf 1_{\{j\in S\}}\qquad(j\in J).
\end{equation}
Indeed the coefficient of $F_j$ in the class of $p_S$ is
the change in its value when $b_j$ increases by one and all
other basis values are fixed. Use \eqref{eq:spin} and \eqref{eq:mark}. Thus adjoining a label introduces just two new scalar parameters.

On the projective model with exceptional classes $E_i^R$ the
same argument uses the basis formed by the $E_i^R$ and
$L^R=A^R+\sum_i E_i^R$.
Write $x_i^R$ for the value of the chosen section of $E_i^R$
and $Z^R$ for the vector of values of $n+1$ independent
coordinate sections of $L^R$, rescaled to be integral on
normalized lifts. Over $U$ the projective point $[Z^R]$
determines the base point and $x_i^R,Z^R$ determine the lift.
The analogue of \eqref{eq:poly} expresses every section
as a homogeneous polynomial in $Z^R$ times a Laurent monomial
in the $x_i^R$.

\subsection{Bounds on a translate}
For a bounded box $K$ in the reference coordinates $L,L-E_i$
and $h\in V$, we consider $\ell\in\B_h=h+K$. For $h\in\C$ choose any
chamber containing $h$. We use its marking throughout $\B_h$,
even if the translate crosses a chamber wall.
All estimates below hold for $K$ in a fixed bounded set.
Write $[p_S]$ for the class of $p_S$ and $h^+=h+C_0 h_c$.
Since $h_c([p_S])=1$, we can fix $C_0$ large enough that
\eqref{eq:normreal} gives $|p_S|\le B_S:=\exp(h^+([p_S]))$
throughout the translate. We use the scales
\begin{equation}\label{eq:sizes}
 X_a=\exp h^+(C_a),\qquad R_j=\exp h^+(F_j),\qquad
 Q_*=\prod_a X_a,\qquad e^t=e^\delta\prod_{j\in J} e^{y_j}.
\end{equation}
In particular $|x_a|\le X_a$ and $\norm{U_j}\ll R_j$. In
\eqref{eq:sizes} the values $t,\delta,y_j$ are taken at $h$ and $y_j$ includes
the sign of the marking. We have $Q_*\asymp e^\delta$ and
$R_j^2/Q_*=e^{y_j}$. By integrality every reference multiheight
on $U(\Q)$ belongs to a fixed translate of $\C$. We may move
a centre a bounded distance into $\C$ by adding a fixed multiple
of $h_c$ and adjust $K$ accordingly.

Fix a label $j$. The sections $p_S$ with $j\in S$ have no common zero, and
the same is true of the sections with $j\notin S$.
In the original odd labeling the sets consist of indices containing
$j$ and those omitting $j$, possibly interchanged. The first set
contains $E_j$ and $D_{\{j,a,b\}}$ for any two other labels
$a,b$. The latter is the strict transform of a hyperplane missing
the $j$th centre, hence disjoint from $E_j$. The second contains two
disjoint exceptional divisors. Therefore in each set at least one
$|p_S|/B_S$ is bounded below by a fixed positive constant, by
compactness and~\eqref{eq:normreal}. At every prime the same assertion
holds for $|p_S|_p$ on normalized lifts, with lower bound one outside
a fixed finite set by reduction of the disjoint divisors.

\section{A uniform bound from the exchanges}\label{sec:uniform}
We count lifts in a translate $\B_h$ by adjoining one pencil
at a time. At each step an exchange relation controls the
covolume of a plane lattice. The key point is that the losses
in these estimates telescope over the successive pencils.

Let $\cE$ contain the finitely many primes where a lower bound
at the end of Section~\ref{sec:lifts} may be less than one or
a nonzero coefficient in an exchange or in \eqref{eq:long}
is a nonunit. We may enlarge $\cE$ by any fixed finite set.

Let $v_p$ denote the additive valuation with $v_p(p)=1$.
For a tuple $\bx$ of four nonzero integers we single out
the primes in $\cE$ and those dividing at least two entries.
Define
\begin{equation}\label{eq:loss}
 \cP(\bx)=\cE\cup\{p:p\mid x_a,\ p\mid x_d\text{ for some }a\ne d\},
 \qquad q_a=\prod_{p\in\cP(\bx)}p^{v_p(x_a)},\qquad q=\prod_a q_a.
\end{equation}
The ratio $R(\bx)=\prod_a(X_a/|x_a|)$ measures how small the
initial coordinates are at infinity. It is at least one in $\B_h$.

\begin{proposition}\label{prop:uniform}
There exists $\eta>0$ depending only on $n$ such that the integral
lifts over $U$ with $\ell\in\B_h$ satisfy
\begin{equation}\label{eq:moment}
 \sum_{\mathrm{lifts}}\big(qR(\bx)\big)^\eta\ll e^t .
\end{equation}
For fixed $\bx$ with $qR(\bx)\le M$, $M\ge1$, their number is
$O(M^{O(1)}e^{t-\delta})$. The constants are uniform in $h$.
\end{proposition}

\subsection{The plane obtained by adding a label}
Fix an ordering of $J$ and start with the even subsets of $T$.
Suppose the labels used so far form $I\supseteq T$ and $j$ is next.
Fix the values of $p_S$ for even $S\subseteq I$ on a lift.
For each odd $H\subseteq I$ we seek the new entry
$z_H=p_{H\cup\{j\}}$. By \eqref{eq:linear} the fixed entries
determine $U_i$ for $i\in I\setminus T$. Thus
\eqref{eq:multilinear} makes each $z_H$ a linear form in $U_j$.
Two of these forms already determine $U_j$ by \eqref{eq:linear},
so the vectors $z=(z_H)_H$ lie in a rational plane $W$.
The integral lattice of this plane is $\Lambda=W\cap\Z^{2^{|I|-1}}$.

Write $P_C=x_1x_2x_3x_4$.
Two subsets of the same parity are \emph{adjacent} if their
symmetric difference has size two. We write $D\sim D'$ for
half-spin divisors with adjacent indices. This relation is
independent of the marking. For odd $H,K$ as above,
let $\det\nolimits_{U_j}(z_H,z_K)$ be the determinant of the two linear
forms in $U_j$. For an ordered basis of $\Lambda$ let $M_{H,K}$
be the determinant of its projection onto these coordinates.

\begin{lemma}\label{lem:minors}
If $H\Del K=\{a,b\}$, then
\begin{equation}\label{eq:minor}
 \det\nolimits_{U_j}(z_H,z_K)=c_{H,K}\frac{p_{H\Del a}p_{H\Del b}}{P_C},
 \qquad M_{H,K}=\omega\,c_{H,K}\,p_{H\Del a}p_{H\Del b}.
\end{equation}
The constants $c_{H,K}\in\Q^\times$ depend only on the
chosen coordinates and are units outside $\cE$. The fixed entries and the orientation of
$\Lambda$ determine a single scalar $\omega\in\Q^\times$
for all adjacent pairs.
\end{lemma}
\begin{proof}
For even $S\subseteq I$ and distinct $a,b,d\in I$, change signs
in $S\Del\{c\}\Del\{d\}$, where $c\in T$ is the distinguished
label of the marking. Use the first exchange on $a,b,d,j$ in
Section~\ref{subsec:spin}. In the original indices it gives
\begin{equation}\label{eq:triangle}
 \alpha z_{S\Del a}p_{S\Del bd}+\beta z_{S\Del b}p_{S\Del ad}
                  +\gamma z_{S\Del d}p_{S\Del ab}=0
\end{equation}
with all coefficients nonzero. It holds on the whole plane since
we can vary $U_j$ on a dense open with the $p_S$ fixed.
Writing $H=S\Del a$, $K=S\Del b$, $K'=S\Del d$ and taking
determinants with $z_H$ gives
\[ \beta p_{S\Del ad}\det\nolimits_{U_j}(z_H,z_K)=-\gamma p_{S\Del ab}\det\nolimits_{U_j}(z_H,z_{K'}). \]
This gives the required ratio, since the two numerators
in~\eqref{eq:minor} are $p_S p_{S\Del ab}$ and $p_S p_{S\Del ad}$.

In the graph of odd subsets joined by adjacency, the edges
at $H$ correspond to pairs of labels. The relation compares
any two pairs sharing a label, so it connects all the edges
at $H$. The graph itself is connected by changing two labels
at a time.
It remains to compute one adjacent determinant. Take distinct
odd $H,K\subseteq T$. By~\eqref{eq:linear} their linear forms
are fixed multiples of distinct $L_{ij}(U_j)/x_i$. The other
two initial entries are precisely $p_{H\Del a},p_{H\Del b}$, so
the determinant is the stated product divided by $P_C$ up to
a fixed nonzero scalar. This proves the first identity, as an
identity of Laurent polynomials. We enlarge $\cE$ for the finitely
many constants if necessary. The second follows by changing from
the coordinates $U_j$ to a basis of $\Lambda$.
\end{proof}

This also explains how to recover a lift over $U$ from the
doubled seed of Section~\ref{subsec:spin}. Positions one and
two give the initial entries. Position zero gives two forms
in $U_j$. Each successive position $l\ge3$ gives two forms
in $U_{i_{l-1}}$ after we have recovered the preceding pairs.
In each case the two indices differ by $\{a,b\}$, so the
determinant is nonzero by \eqref{eq:minor}. This recovers
all the pairs by linear equations, including at the last
frozen position.

\subsection{The sixteen lines in one marking}
For $n=2$ we illustrate \eqref{eq:minor} by adjoining the
two labels $j,k$ in that order. On the product model the
sixteen lines have classes
\[ C_a,\qquad F_j-C_a,\qquad F_k-C_a,\qquad \Gamma_a=F_j+F_k-\sum_{b\ne a}C_b\qquad(1\le a\le4). \]
The last four are the strict transforms of the curves of
bidegree $(1,1)$ through three of the four centres. Each is
the graph of the unique projectivity matching the corresponding
three pairs of coordinates. It misses the fourth point since
$\lambda_j\ne\lambda_k$. Write $x_a,r_{aj},r_{ak},g_a$ for
the section values in the order above.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small,inner sep=2pt},
    horizontal/.style={spoke,line width=0.95pt},
    vertical/.style={rim,line width=0.95pt}]
  \foreach \a in {1,2,3,4}{
    \begin{scope}[xshift={(\a-1)*3.25cm}]
      \node (A) at (0,0) {$x_{\a}$};
      \node (B) at (1.9,0) {$r_{\a j}$};
      \node (C) at (0,-1.3) {$r_{\a k}$};
      \node (D) at (1.9,-1.3) {$g_{\a}$};
      \draw[horizontal] (A)--(B);
      \draw[horizontal,densely dashed] (C)--(D);
      \draw[vertical] (A)--(C);
      \draw[vertical,densely dashed] (B)--(D);
    \end{scope}
  }
\end{tikzpicture}
\caption{Four pencils on the quartic surface. The products along
the top and bottom edges have classes $F_j$ and $-K_X-F_j$,
respectively. Those on the left and right have classes $F_k$
and $-K_X-F_k$.}
\label{fig:squares}
\end{figure}

Fix $\bx$ and $U_j$. The eight entries along the bottom in
Figure~\ref{fig:squares} are linear forms in $U_k$.
For example, Lemma~\ref{lem:minors} gives
\[ \det\nolimits_{U_k}(g_a,g_b)=c\,\frac{r_{dj}r_{ej}}{P_C}\qquad(\{a,b,d,e\}=\{1,2,3,4\},\ c\in\Q^\times). \]
Indeed if $x_a$ has even index $S_a\subseteq T$, then
$r_{aj}$ has index $(T\setminus S_a)\cup\{j\}$ and
$g_a$ has index $S_a\cup\{j,k\}$. Changing either of the
two labels in $S_a\Del S_b$ in the index $S_a\cup\{j\}$
gives the indices of $r_{dj}$ and $r_{ej}$. In particular at a prime outside $\cE$ where all $x_i$ are units,
the determinant is a unit precisely when $r_{dj}$ and $r_{ej}$
are both units.

\subsection{The two largest local sizes}
For an integral lift define the local size $P_{S,v}$ and
the \emph{local depth} $d_{S,v}$ of $p_S$ by
\[ P_{S,\infty}=|p_S|/B_S,\qquad P_{S,p}=|p_S|_p,\qquad d_{S,v}=-\log P_{S,v}. \]
Thus all depths are nonnegative, and at a prime they are integer
multiples of $\log p$. Among the coordinates already chosen let $a_v\le b_v$
be the two smallest depths, counted with multiplicity.
Write $\kappa_v=a_v+b_v$. We call a prime outside $\cE$ a \emph{good prime}. At such
primes we can take the constants in the following comparisons
to be one.

Divide each fixed entry and each new form at infinity by
its weight $B_S$. At a finite place leave them unchanged.
Use hats for the resulting entries and let
$D_v=|P_C|_v^{-1}$ at finite places and
$D_\infty=e^{-y_j}/|P_C|$.
We claim that, for any partial array,
\begin{equation}\label{eq:maxminor}
 \max_{H,K}|\det\nolimits_{U_j}(\widehat z_H,\widehat z_K)|_v
 \asymp D_v\max_{S\sim S'}P_{S,v}P_{S',v}
 \asymp D_v e^{-\kappa_v} .
\end{equation}
Here $S\sim S'$ means that the fixed indices are adjacent.
The comparisons are equalities at good primes.

For adjacent $H,K$ with $H\Del K=\{a,b\}$ the weights satisfy
\begin{equation}\label{eq:minorweight}
 B_{H\cup\{j\}} B_{K\cup\{j\}}=e^{y_j}B_{H\Del a}B_{H\Del b}.
\end{equation}
Indeed the two pairs of indices have the same total incidences
except at $j$, so this follows from \eqref{eq:spin}.
Every adjacent pair $S,S'$ with $S\Del S'=\{a,b\}$ occurs
in \eqref{eq:minor} by taking $H=S\Del a$, $K=S\Del b$.
Thus \eqref{eq:minor} gives the first comparison for the
maximum over adjacent pairs.

Choose $S$ of largest size. For $|S\Del H|\ge3$,
Lemma~\ref{lem:long} with distinguished label $j$ gives
\[ \widehat z_H=\sum_{i\in S\Del H}\gamma_i \frac{\widehat p_{H\Del i}}{\widehat p_S}\widehat z_{S\Del i} . \]
The coefficients are bounded by maximality of $P_{S,v}$,
and the indices $S\Del i$ are pairwise adjacent.
Bilinearity therefore gives the comparison for all determinants.
If an index $S'$ of second largest size is not adjacent to $S$,
use \eqref{eq:long} for $S,S'$. Each term has one factor adjacent
to $S$ and the other of size at most $P_{S,v}$. This gives
the second comparison in \eqref{eq:maxminor}. The weights cancel
by homogeneity in both uses of \eqref{eq:long}.

\begin{lemma}\label{lem:depth}
Let $\lambda_v=\min_H d_{H\cup\{j\},v}$ at the current step,
and let $\kappa_v^0$ be the sum of the two least depths of the
four initial entries. Then $\lambda_v\le\kappa_v^0+C_v$ for
fixed $C_v\ge0$ vanishing outside $\cE$ and infinity.
\end{lemma}
\begin{proof}
First consider an ordering in which $j$ comes last. The two largest initial
sizes give two forms with $H,K\subseteq T$ and normalized
determinant of absolute value $\gg D_v e^{-\kappa_v^0}$.
By \eqref{eq:maxminor} all normalized determinants are
$O(D_v)$. Thus every new form is a combination of these
two with coefficients $O(e^{\kappa_v^0})$, by Cramer's rule.
Some new entry has size bounded below by
Section~\ref{sec:lifts}. Hence one of the two has size
$\gg e^{-\kappa_v^0}$. Both are present whenever $j$ is
adjoined, in any order. At good primes the comparisons hold
with constant one.
\end{proof}

\subsection{Counting the extensions}
Fix the finite depths $\lambda_p$ and a unit interval
$[l,l+1)$ for $\lambda_\infty$, with $l$ a nonnegative integer.
Then the coordinate gcd of $z$ is
$g=\exp(\sum_p\lambda_p)$ and $z/g$ is primitive in $\Lambda$.
The number of extensions with these data is
\begin{equation}\label{eq:extension}
 \ll 1+\exp\left(y_j+\sum_v(\kappa_v-2\lambda_v)\right)
 \ll \exp\left(y_j+\sum_v\pos{\kappa_v-2\lambda_v}\right),
\end{equation}
where $\pos{x}=\max(x,0)$ and on the right we may use $l$ for
$\lambda_\infty$.

Indeed every $M_{H,K}$ is an integer. At each prime choose an
adjacent pair of fixed entries with product of sizes $\gg e^{-\kappa_p}$.
By~\eqref{eq:minor} this gives $|\omega|_p\ll e^{\kappa_p}$ for the
common scalar in that lemma. By the product formula
$|\omega|\gg\exp(-\sum_p\kappa_p)$. At infinity choose an
adjacent pair of fixed entries with normalized product $\gg e^{-\kappa_\infty}$. The
corresponding projection of $\Lambda$ is a plane lattice of
determinant $|M_{H,K}|$. The image of $z/g$ is primitive in
this lattice, in a centred rectangle of area
$O(B_{H\cup\{j\}}B_{K\cup\{j\}}e^{-2l}/g^2)$.
In a lattice of determinant $D$ a centred rectangle of area $V_0$
contains $O(1+V_0/D)$ primitive lattice vectors. There are at most
two per line through the origin, and consecutive directions in a
half-plane give disjoint triangles of area at least $D/2$.
Using~\eqref{eq:minorweight} proves the first bound. The second
uses $y_j\ge0$.

At one place suppress the subscript $v$ and let $a'\le b'$
denote the two least depths after adjoining the new values.
We have
\begin{equation}\label{eq:drop}
 \pos{a+b-2\lambda}\le (2a+b)-(2a'+b').
\end{equation}
If $\lambda<a$, then $a'=\lambda$ and $b'\le a$.
If $a\le\lambda<b$, then $a'=a$ and $b'\le\lambda$.
For $\lambda\ge b$ the left side is zero. This proves~\eqref{eq:drop}.

One case needs a sharper estimate. Suppose $p\notin\cE$ and
$v_p(x_a)=1$ for all four $a$. Then
\begin{equation}\label{eq:equal}
 \sum_{\text{steps}}\pos{\kappa_p-2\lambda_p}\le 2\log p .
\end{equation}
Until a unit occurs, the two least depths remain $\log p,\log p$.
At the first step giving a unit all fixed entries are divisible
by $p$. In the expansion following \eqref{eq:minorweight} take
$S=\varnothing$. Since $v_p(p_\varnothing)=1$, the coefficients
are $p$-integral, so some $z_{\{i\}}$ is a unit.

Divide \eqref{eq:triangle} with $S=\varnothing$ by $p$.
For $a,b\in T$ the coefficient of $z_{\{d\}}$ is a unit
for every other $d\in I$. Hence the three $z_{\{i\}}$ with
$i\in T$ cannot all vanish modulo $p$. Taking $a,b,d$ to
be the three labels of $T$ gives a relation with three unit
coefficients, so at least two of the three entries are units.
All subsequent losses vanish, proving \eqref{eq:equal}.

\begin{proof}[Proof of Proposition~\ref{prop:uniform}]
Fix $\bx$. Write $\alpha_v\le\beta_v\le\gamma_v\le\delta_v$
for the ordered initial depths. By Lemma~\ref{lem:depth}, the
number of choices of the finite depths and the real unit intervals
for all $n$ steps is at most a constant times
\[ (1+\delta_\infty)^n\prod_{p\in\cP(\bx)}(1+2\delta_p/\log p)^n. \]
At good primes outside $\cP(\bx)$ every $\lambda_p$ is zero.

At each step follow an extension with the most completions.
Multiplying the bounds \eqref{eq:extension} along this chain
bounds the number of complete arrays for the chosen depths.
Rounding $\lambda_\infty$ down costs only a constant factor
at each step. By \eqref{eq:drop} the product telescopes to
\begin{equation}\label{eq:fixed}
 \ll e^{t-\delta}\exp\left(\sum_v (2\alpha_v+\beta_v)\right),
\end{equation}
where $2\alpha_p+\beta_p$ can be replaced by $2\log p$ in
the case of~\eqref{eq:equal}. These estimates already give the
fixed-$\bx$ bound. We record the same argument for partial
arrays. If the pairs with labels in $J'\subseteq J$ are still
to be chosen, the number of partial arrays admitting a completion,
for fixed $\bx$ with $qR(\bx)\le M$, is
\begin{equation}\label{eq:prefix}
 \ll M^{O(1)}\exp\left(t-\delta-\sum_{j\in J'}y_j\right).
\end{equation}
Indeed order those labels last and stop the multiplication before
them. The depth bounds apply because we only consider arrays
which occur in a complete lift.

Fix the $q_a$ and the integer parts $l_a$ of the four real
depths. There are $O(X_a e^{-l_a}/q_a)$ choices for each
$x_a$, hence $O(Q_*/(qR(\bx)))$ initial tuples, with $R(\bx)$
evaluated anywhere in these intervals. Multiplying by~\eqref{eq:fixed} leaves the factor
$e^t$. At primes outside $\cP(\bx)$ the exponent in~\eqref{eq:fixed}
is zero. At infinity and at each prime of $\cP(\bx)$ the saving
in the exponent is at least
\[ \alpha_v+\beta_v+\gamma_v+\delta_v-(2\alpha_v+\beta_v)=\gamma_v+\delta_v-\alpha_v\ge\delta_v . \]
This dominates the polynomial number of choices at infinity and
at the finitely many primes of $\cE$, even after multiplying by
$(qR(\bx))^\eta$ with $\eta=1/16$.

For $p\in\cP(\bx)\setminus\cE$ let $k=\delta_p/\log p\ge1$.
If $k=1$, at least two initial entries are divisible by $p$.
The saving is at least $2\log p$, using~\eqref{eq:equal} when all
four are divisible. For $k\ge2$ the saving is at least $k\log p$.
Thus after including the moment the contribution of all positive
depths at this prime is
\[ \ll_n p^{-7/4}+\sum_{k\ge2}(1+k)^{n+4}p^{-3k/4}\ll_n p^{-3/2}. \]
Here the implied constant only multiplies the terms with positive
depths. The remaining term in the local sum is one. The product
converges, proving~\eqref{eq:moment}.
\end{proof}

We record a variant for use when we have imposed only some of
the local conditions. For $T\subseteq I\subseteq[m]$, the
\emph{array on $I$} consists of the $p_S$ with $S\subseteq I$
even. For a label $i\in I$ its two halves consist of the
entries with $i\in S$ and those with $i\notin S$.

\begin{corollary}\label{cor:arrays}
Let $h\in V$, with no chamber restriction. Count distinct
arrays on $I$ arising from rational lifts over $U$, with all
entries in the array integral and of absolute value at most
their weights $B_S$. Suppose for every $i\in I$ and place $v$
that both halves have an entry of depth at most $d_v^*$, where
$d_v^*\ge0$ are fixed, zero almost everywhere, and $d_p^*/\log p$
is integral. Let $D_*=\exp(\sum_v d_v^*)$. Then
\begin{equation}\label{eq:arraybound}
 \sum_{\text{arrays}}(qR(\bx))^\eta
    \ll D_*^{O(1)}\exp\left(\delta+
            \sum_{j\in I\setminus T}\pos{y_j}\right).
\end{equation}
In the unweighted count one may require divisibility by
$p\notin\cE$ of one specified initial entry or two distinct
specified initial entries, gaining respectively $p^{-1}$ or $p^{-2}$
on the right. By changing the marking inside $I$ we can make
any adjacent pair initial.
\end{corollary}
\begin{proof}
The plane identities involve only the labels used so far.
In Lemma~\ref{lem:depth} place the added label last among $I$.
Some new entry has size at least $e^{-d_v^*}$, so the
allowance $C_v$ increases by at most $d_v^*$.
The number of choices of depths increases by at most
a power of $D_*$ since $1+d_p^*/\log p\le e^{d_p^*}$.
Use $\pos{y_j}$ for $y_j$ in
the last bound of~\eqref{eq:extension}. This proves
\eqref{eq:arraybound} by the same summation.

For the divisibility estimates we omit the moment weight.
At a specified good prime with at least two nonunits among
the initial entries, write $k=\max_a v_p(x_a)$. The saving
in the proof of Proposition~\ref{prop:uniform} is at least
$\max(2,k)\log p$, including the case of four valuations
equal to one by \eqref{eq:equal}. Thus, apart from the power
of $D_*$ already allowed, the local sum is
\[ \ll_n \sum_{k\ge1}(1+k)^{n+4}p^{-\max(2,k)}\ll_n p^{-2}. \]
For a single nonunit there is no loss in \eqref{eq:fixed}
and counting multiples gives $O(p^{-1})$.

Finally choose a triple in $I$ containing the two labels of
the symmetric difference of an adjacent pair. Remove the common
labels outside the triple by changing signs, adjusting parity
inside the triple. This reindexes the same array, preserving
the lower bounds in both halves. The right side of
\eqref{eq:arraybound} is then evaluated in the new marking.
\end{proof}

\section{Local measures and congruences}\label{sec:measure}

\subsection{Measure on the lifts}
We use a single measure on the lifts in both models of
Section~\ref{sec:lifts}. Let $s_1,\ldots,s_n$ be local
parameters on $U$ and $a$ the value on a lift of the
inverse coordinate volume form. Choose local frames for a
Picard basis and write $z_i$ for their values on the lift.
At each place $v$ define
\begin{equation}\label{eq:intrinsic}
 \dd\Omega_v=|a|_v\prod_{j=1}^n\dd s_j\prod_{i=1}^r\frac{\dd z_i}{|z_i|_v}.
\end{equation}
Differentials in measures denote absolute volume elements.
The Jacobian on the base cancels the change in $|a|_v$, and
rescaling a frame preserves multiplicative measure on the
fibre. A change of integral basis acts by monomials with
exponent matrix of determinant $\pm1$. Thus $\Omega_v$ is
independent of these choices.

\begin{lemma}\label{lem:measure}
Let $x_D$ be the exceptional section values in either model
and $V_j$ the vectors of homogeneous coordinates on the
projective factors. Thus we use the four $x_a$ and the
pairs $U_j$, or the $m$ values $x_i^R$ and the single vector
$Z^R$. There is a constant $c\in\Q^\times$ depending on the
coordinates such that at every place $v$,
\begin{equation}\label{eq:measure}
 \prod_D\dd x_D\prod_j\dd V_j
     =|c|_v\left|\prod_D x_D\right|_v^n\dd\Omega_v .
\end{equation}
\end{lemma}
\begin{proof}
On a factor of dimension $n_j$ write
$V_j=\rho_j(1,\mathbf s_j)$ in affine coordinates.
Use the $x_D,\rho_j$ as fibre coordinates.
By the canonical divisor formula for the blow-up,
$a$ is a fixed rational multiple of
$\prod_j\rho_j^{n_j+1}/(\prod_D x_D)^{n-1}$.
Indeed the Jacobian determinant of the blow-down vanishes
to order $n-1$ along each exceptional divisor. The models
agree outside sets of codimension at least two, so any two
identifications of the anticanonical bundle differ by a
rational scalar.
Now $\dd V_j=|\rho_j|_v^{n_j}\dd\rho_j\dd\mathbf s_j$
gives \eqref{eq:measure} by \eqref{eq:intrinsic}.
\end{proof}

Enlarge the fixed set $\cE$ to contain the primes of bad
reduction for the models, sections and coordinate identities,
those with $|c|_p\ne1$ and the primes at which any of our
metrics differ from the reference metrics. Include the primes
where a constant in \eqref{eq:linear} or a determinant of two
forms on the same factor is a nonunit. Make these choices for
every marking.
At each remaining prime smooth reduction gives
\begin{equation}\label{eq:mass}
 \tau_{p,0}(X(\Q_p))=\frac{\#X(\F_p)}{p^n}
 =1+r\sum_{i=1}^{n-1}p^{-i}+p^{-n}.
\end{equation}
Here $X(\F_p)$ denotes the points of the good model. This formula
follows by replacing $m$ points with copies of $\PP^{n-1}$.

At level $\qlev$ let $\cF=\cE\cup\{p:p\mid\qlev\}$. We view
$\cA_f$ as a subset of $\prod_{p\in\cF} X(\Q_p)$.

\subsection{Integration at fixed section values}\label{subsec:fixedsections}
In the sums over lifts we often fix several section values
before integrating over the other coordinates. Let $\mathcal I$
consist of $k$ members of a Picard basis. For $D\in\mathcal I$
use a section $s_D$ nonvanishing on $U$ as the local frame
in \eqref{eq:intrinsic}. Fix its value $x_D\in\Q_v^\times$
on the lift and write $\mathbf x=(x_D)_{D\in\mathcal I}$.
Denote by $\dd\Omega_{v,\mathbf x}$ the density in the
remaining variables after removing $\prod_{D\in\mathcal I}\dd x_D$.
Thus each factor $|x_D|_v^{-1}$ remains in the density.
For a half-spin divisor $D$ we always take $s_D$ to be its
defining section chosen in Section~\ref{sec:lifts}, integral
on normalized lifts and independent of the marking.

At infinity the coordinates
$\ell(D)=\log|x_D|-\log\|s_D(P)\|_{\infty,0}$ are fixed
once $P$ and $\mathbf x$ are given. Write $\ell'$ for
the remaining coordinates of $\ell$ in this basis.
At a fixed base point their differentials are the logarithmic
differentials in \eqref{eq:intrinsic}. Since the real norm of
the inverse coordinate volume form is the density of $\tau_{\infty,0}$,
\eqref{eq:normreal} and summation over the free signs give
\begin{equation}\label{eq:real}
 (\ell',P)_*\dd\Omega_{\infty,\mathbf x}
   =\frac{2^{r-k}e^{t(\ell)}}{\prod_D|x_D|}
       \dd\ell'\,\dd\tau_{\infty,0}.
\end{equation}
At $p$ take $x_D\in\Z_p\setminus\{0\}$ and write $k_D=v_p(x_D)$,
$\mathbf k=(k_D)_D$ and $|\mathbf k|=\sum_D k_D$.
Let $X_p(\mathbf k)$ be the set of $P\in U(\Q_p)$ with
$\|s_D(P)\|_{p,0}=p^{-k_D}$ for all $D\in\mathcal I$.
For every bounded measurable test $\varphi$ we have
\begin{equation}\label{eq:conditional}
 \int_{\mathrm{normalized}}\varphi(P)\dd\Omega_{p,\mathbf x}
   =(1-p^{-1})^{r-k}p^{|\mathbf k|}
     \int_{X_p(\mathbf k)}\varphi(P)\dd\tau_{p,0}(P).
\end{equation}
Indeed $|a|_p$ is the local density of $\tau_{p,0}$ on
normalized lifts. Each free fibre coordinate ranges over
a translate of $\Z_p^\times$ of multiplicative mass $1-p^{-1}$. The fixed
ones give $p^{|\mathbf k|}$. Both formulas hold in local
coordinates at every point of $U$. In particular, if some
base coordinates are fixed, we may take their differentials
out of both sides before integrating in the other variables.

For the four initial classes $C_a$ write
$\xi_a(P)=-\log\|s_{C_a}(P)\|_{\infty,0}$. Then
$\ell(C_a)=\log|x_a|+\xi_a(P)$. By Lemma~\ref{lem:measure}
the remaining additive measure is
$\prod_j\dd U_j=|cP_C^n|_v\dd\Omega_{v,\bx}$.
For $\mathbf k\in\Z_{\ge0}^4$ and $v_p(x_a)=k_a$ define
\begin{equation}\label{eq:rho}
 \rho_p(\mathbf k)=p^{n|\mathbf k|}\int_{\mathrm{normalized}}\prod_j\dd U_j
     =|c|_p(1-p^{-1})^{r-4}p^{|\mathbf k|}
         \tau_{p,0}(X_p(\mathbf k)).
\end{equation}
The pairs are integral on normalized lifts. The second equality
follows from \eqref{eq:conditional} and shows that the unit
parts of the $x_a$ do not affect the integral.

\subsection{Local norms and congruences}
For a prime $p$ let the valuation of a section at $P_p$ mean
the valuation of its value on a normalized lift, with value
$+\infty$ at a zero. We will use the following observation
about reduction on the graph.

\begin{lemma}\label{lem:frames}
Fix a finite collection of sections with integral values on
normalized lifts. There are integers $c_p\ge0$, zero outside
a finite set, such that for every $e\ge1$ the point on the
graph modulo $p^{e+c_p}$ determines the values modulo $p^e$
up to a common unit in each divisor class. In particular it
determines each valuation truncated at $e$.
\end{lemma}
\begin{proof}
Choose as frame for each reference line bundle a coordinate
of maximum norm in the corresponding projective factor.
The frame has norm one. In the resulting frames for the
divisor classes the sections are regular functions. Changing
a normalized lift multiplies all values in a given class by
the same unit. At good reduction these functions are integral
on the corresponding opens, after excluding finitely many
primes. At each remaining prime refine to finitely many compact
open pieces where the functions are quotients of fixed
polynomials with denominators bounded away from zero.
A fixed precision suffices to identify a piece, and an
additive increase in precision independent of $e$ suffices
to compute all quotients modulo $p^e$.
\end{proof}

The following estimate for small values of polynomials is
uniform in the place.

\begin{lemma}\label{lem:sublevel}
Let $d\ge1$. Suppose a polynomial $f$ of degree at most $d$ in $b$
variables has a coefficient of absolute value at least $M>0$
at $v$. On the unit cube of $\Q_v^b$ with additive measure,
the set $|f|_v\le\epsilon$ has measure
$O_{b,d}((\epsilon/M)^\beta)$ for some $\beta>0$ depending
only on $b,d$. For $b=1$ one can take $\beta=1/d$.
\end{lemma}
\begin{proof}
We may assume $0<\epsilon<M$. In one variable, if the set
contains $d+1$ points with mutual distances larger than
$C_d(\epsilon/M)^{1/d}$, Lagrange interpolation gives every
coefficient absolute value less than $M$ for $C_d$ large
enough. Otherwise at most $d$ balls of this radius cover the
set. This proves the bound uniformly in $v$.
In several variables view $f$ as a polynomial in its last
variable. Apply induction to a coefficient polynomial having
a coefficient of absolute value at least $M$, with threshold
$\sqrt{\epsilon M}$. Off this exceptional set apply the
one-variable estimate.
\end{proof}

At infinity we will use this lemma for semialgebraic sets
of \emph{bounded complexity}. Such sets are defined by Boolean
combinations of a bounded number of polynomial sign conditions
of bounded degree in fixed charts. The coefficients may vary.
On a fixed real cube the $\epsilon$-neighborhood of the
boundary of any such set has volume $O(\epsilon^\beta)$
for some uniform $\beta>0$. Indeed normalize each nonzero
defining polynomial to have largest absolute coefficient one.
Its gradient is bounded on a slightly larger cube, so within
distance $\epsilon$ of its zero set it has absolute value
$O(\epsilon)$. Apply Lemma~\ref{lem:sublevel} and sum over
the polynomials and the sides of the cube.

\begin{lemma}\label{lem:localmoment}
For some $\eta>0$ we have, uniformly in the place $v$,
\[ \int_{U(\Q_v)}\prod_D\|s_D(P)\|_{v,0}^{-\eta}\dd\tau_{v,0}(P)\ll1 , \]
where $D$ runs over all half-spin divisors. In particular,
for the four initial divisors of any marking,
\begin{equation}\label{eq:localmoment}
 \int_{U(\R)} e^{\eta\sum_a|\xi_a(P)|}\dd\tau_{\infty,0}(P)\ll1,
 \qquad
 \sum_{\mathbf k}\rho_p(\mathbf k)p^{-(1-\eta)|\mathbf k|}\ll1.
\end{equation}
At $p\notin\cE$, normalize $\tau_{p,0}$ to a probability
measure. Each half-spin section has valuation one with
probability $p^{-1}+O(p^{-2})$. The sum of the valuations
of all half-spin sections is at least two with probability
$O(p^{-2})$. The part of the sum in \eqref{eq:localmoment}
with at least two positive entries is $O(p^{-3/2})$.
\end{lemma}
\begin{proof}
For any defining section $s_D$ we first bound the measure of
$\|s_D(P)\|_{v,0}\le\epsilon$, for $0<\epsilon\le1$, by
$O(\epsilon^\beta)$ for some $\beta>0$ independent of $v$.

Outside a fixed finite set the
model is covered by finitely many charts obtained from affine
space by the usual coordinate blow-ups at the disjoint centres,
with other centres removed in each chart. Each is an open subset
of affine $n$-space. Refine to principal opens trivializing the
line bundles and clear the denominators, which are units on
integral points of these opens. The norm is then the absolute
value of a fixed nonzero polynomial and the measure is additive
measure in the chart. Every integral point belongs to such a
chart by reduction. At the remaining places compactness gives
the same description on finitely many compact pieces up to bounded
factors. On these pieces apply
Lemma~\ref{lem:sublevel}, rescaling the bounded coordinates
if necessary. Each polynomial has a nonzero coefficient of
absolute value one outside finitely many primes.

Summing over dyadic ranges and applying H\"older's inequality
to the finitely many sections gives the first bound.
Now \eqref{eq:localmoment} follows from boundedness of the real
norms and \eqref{eq:rho}.

For each half-spin divisor $D$ choose a dense open subset
$D^\circ$ isomorphic to an open subset of $\mathbb A^{n-1}$
and disjoint from the other half-spin divisors. This is
possible since $D$ is birational to an exceptional divisor.
After enlarging $\cE$ these isomorphisms persist modulo $p$
and the complements in the divisors have dimension at most
$n-2$. Thus $\#D^\circ(\F_p)=p^{n-1}+O(p^{n-2})$, and the
probability of reducing to any of the complements is $O(p^{-2})$
by \eqref{eq:mass}. Above $D^\circ(\F_p)$ a local equation
of $D$ is a smooth parameter. Its conditional valuation
equals $l\ge1$ with probability $(1-p^{-1})p^{1-l}$, while
all the other valuations vanish. This proves both probability
estimates. For the last bound apply H\"older's inequality
with exponents $4$ and $4/3$ to the weight in \eqref{eq:localmoment}
and the indicator of two positive entries, decreasing $\eta$
so that the fourth moment is bounded.
\end{proof}

\subsection{The local tests}
Fix $x_a\in\Z_p\setminus\{0\}$ and consider integral pairs $U_j$.
For normalization we require the vectors $Z,W_1,\ldots,W_m$
to be integral, each with a unit coordinate. When we use polynomial
equations to describe failure of this test, we allow all values of the
coordinates, including those outside the open set of lifts. This
does not affect the integrals. In counting we impose membership
in the open set at infinity.

\begin{lemma}\label{lem:tests}
At $p\notin\cE$ the following descriptions hold.
\begin{enumerate}
\item For unit $x_a$ the test is on $\bu\bmod p$, independent
of $\bx$. Its proportion is $\rho_0(p)=1-O(p^{-2})$.
\item If just $x_a$ is a nonunit and $v_p(x_a)=k$, normalization
requires $p^k\mid L_{aj}(U_j)$ for all $j$. In bases of these
lattices over $\Z_p$, the remaining test is modulo $p$ and has
proportion $\rho_a(p)=1-O(p^{-1})$, independent of $\bx$ and $k$.
\end{enumerate}
In either case fix the two lattice coordinates of one pair
$U_{j_*}$ modulo $p$. If the vector $U_{j_*}$ itself is nonzero
modulo $p$, the locus of failure in the remaining variables is
proper. If also all four $L_{a j_*}(U_{j_*})$ are nonzero modulo $p$,
then all $x_a$ are units and this locus has codimension at least
two. More generally, fix any subset of the pairs in their lattice
coordinates and consider all the half-spin entries supported
on $T$ and the fixed labels. If no two adjacent entries among
them vanish, each additional entry is a nonzero polynomial
in the free lattice coordinates. The locus where some two
adjacent entries vanish is proper and contains the failure
locus. If no fixed entry vanishes, this larger locus has
codimension at least two. We take codimension over an
algebraic closure of $\F_p$. The assertions on properness
and codimension hold in characteristic zero as well, including
the specialization in (2) described below.

At any prime, for prescribed $v_p(x_a)=k_a$ and an integer $d\ge1$,
the test~\eqref{eq:norm} and, on normalized lifts, the reductions of
$Z,W_i$ modulo $p^d$ are determined by $\bx,\bu$ modulo
$p^{C(d+\sum_a k_a)}$ for a fixed integer $C$.
\end{lemma}
\begin{proof}
The assertion on precision follows from~\eqref{eq:poly}. All
denominators divide a fixed integer times a fixed power of $P_C$.
After multiplication by these denominators the equations have
integral coefficients. Knowing the numerators and denominators
to precision $d$ plus twice the valuation of the denominator
suffices to test integrality and compute the reductions.

Suppose $p\notin\cE$. When the $x_a$ are units, the expressions
in~\eqref{eq:poly} are integral. In any one vector of sections
of a fixed degree, the $x_a$ enter through a common monomial,
so their units have no effect. When $x_a$ is the only nonunit,
the divisibilities follow from~\eqref{eq:linear}. Complete $L_{aj}$
to a unimodular pair of forms with $M_{aj}$ and use the coordinates
$V_j=M_{aj}(U_j)$ and $T_j=L_{aj}(U_j)/x_a$.
In~\eqref{eq:poly} the substitution $L_{aj}=x_a T_j$ cancels
all negative powers of $x_a$. Indeed when $l_a<0$ every monomial
in the $L_{aj},M_{aj}$ has total degree at least $-l_a$ in the
$L_{aj}$, by vanishing at $o_a$. Thus the test is given by
setting $x_a=0$ after substitution. Its proportion is independent
of $k$ and the units since these coordinates identify the lattice
with $\Z_p^2$.

We prove the codimension assertions over an algebraic closure of
the residue field. First, failure implies that two adjacent
half-spin coordinates vanish. To see this, use the original
odd labels, for which adjacency is unchanged. For every triple
$R$ multiply the defining section of $D_R$ by the product of
the exceptional sections for all $i\notin R$. This gives a
section of $L$. Omitting one of the exceptional factors gives
a section of the corresponding $L-E_i$. These sections are fixed
linear combinations of the respective coordinates of $Z,W_i$,
integral at good primes. Suppose no adjacent pair vanishes.
At most one exceptional section vanishes. To find a nonzero
product for $Z$, the triple must contain the label of that
section, if any. For $W_i$ we must omit $i$ from the triple and
include the vanishing label only if it differs from $i$.
Since $m\ge5$, in either case we can choose two such triples
sharing two labels. They are adjacent, so at least one gives a
nonzero product.

Call the entries supported on $T$ and the fixed labels the
initial entries. With no pair fixed these are the four $x_a$.
For one fixed pair $U_{j_*}$ they include also the four entries
given by~\eqref{eq:linear}.
For nonzero $U_{j_*}$ at most one of the four forms vanishes.
If $x_a$ is a nonunit, only its complementary factor can vanish
among the four new entries, since the other three forms are
nonzero modulo $p$. This factor and $x_a$ differ in all four
labels. Thus there is no adjacent pair of zeros in the initial
data.

Now allow any set of fixed pairs, assuming no adjacent initial
zeros. Adjoin the remaining labels in any order. In~\eqref{eq:minor}
the factor $1/P_C$ is a unit for unit $x_a$. In the second
case, changing to $V_j,T_j$ multiplies the determinant by $x_a$
times a unit, so the common factor is again a unit.
When adjoining $j$, the indices $H\Del i$ for $i$ among the
preceding labels are pairwise adjacent. At most one corresponding
entry vanishes identically. Choose two that do not, say for
$i=a,b$. Their product gives a nonzero determinant of $z_H$
and $z_{H\Del ab}$ by \eqref{eq:minor}. Thus $z_H$ is a
nonzero polynomial. Induction proves the assertion for all
the free pairs. On the open set where every additional
entry is nonzero there are no adjacent zeros. This proves
properness.

When all initial entries are nonzero, suppose that two
adjacent entries vanish on an irreducible hypersurface of
the free variables. Choose a free
pair $U_j$ on which the equation of the hypersurface depends,
and adjoin $j$ last. Both vanishing entries must involve $j$,
since all old entries are nonzero polynomials independent of $U_j$.
Over the function field of the other pairs their determinant
is nonzero by~\eqref{eq:minor}. Two independent linear forms in
$U_j$ cannot have a common factor. This proves codimension at
least two. The asserted proportions follow from the point
bounds for varieties of bounded degree.

The same argument works in characteristic zero. In particular,
in the coordinates $V_j,T_j$ of (2) we may set $x_a=0$
with the other three $x_b$ nonzero. The factors $x_a$ and
$1/P_C$ have already cancelled in the determinant identity,
and the hyperplane products for $Z,W_i$ are polynomial
identities in these coordinates. Thus even at this specialization
the absence of adjacent zeros among the fixed entries implies
that generic free pairs give nonzero $Z,W_i$.
\end{proof}

\section{Replacing long sums by integrals}\label{sec:planes}

We allow extra coprimality conditions in this section and
through Section~\ref{sec:count}. For each $p\notin\cF$ choose
a set $\mathscr S_p$ of pairs $\{D,D'\}$ with $D\sim D'$.
We require that for each chosen pair the two defining sections
do not both vanish modulo $p$ on a normalized lift. Write
$\mathscr S=(\mathscr S_p)_{p\notin\cF}$. The sets may be
empty and may vary with $p$. We include these restrictions
in $\cA$, leaving $\cA_f$ for the conditions at $\cF$.
All estimates below are uniform in $\mathscr S$.

By the intersection bound in Lemma~\ref{lem:localmoment}
the excluded proportion at each such prime is $O(p^{-2})$.
Enlarge $\cE$ so that it is at most $1/2$. Thus even an
infinite collection of these conditions costs only a bounded
factor in the Tamagawa mass. This uniformity will give
Corollary~\ref{cor:coprime}.

For the resulting condition let
\begin{equation}\label{eq:mu}
 \mu_{\cA}=\sum_{P\in U(\Q)\cap\cA}e^{-t(\ell(P))}\delta_{\ell(P)}
\end{equation}
on $V$, where $\delta_x$ is unit mass at $x$. We write $\mu$
when the condition is understood. Every translate of a fixed
bounded set has mass $O(1)$ by Proposition~\ref{prop:uniform}.
In the estimates for translates the real condition may range
over semialgebraic sets of bounded complexity.
For smooth tests on a vector space we write $\|\psi\|_{C^k}$
for the maximum of the suprema of the absolute values of all
partial derivatives of order at most $k$, including $\psi$
itself, in fixed linear coordinates.

For any measure $\lambda$ and any compactly supported test
$\varphi$ we write $\lambda_h(\varphi)=\int\varphi(x-h)\dd\lambda(x)$.

\subsection{Translation in a pencil direction}
Fix $h\in\C$ and a chamber containing it. Set $z=t(h)\ge1$.
Let $J'\subseteq J$ be nonempty and suppose $u_j\ge\kappa z$
for $j\in J'$, with $\kappa>0$ fixed. We will integrate in the
pairs with labels in $J'$, leaving the other coordinates integral.
Write $v_j$ for the vector dual to $F_j$ in this marking.
Multiplying $U_j$ by $e^s$ translates $\ell$ by $s v_j$.
Under integration the Jacobian $e^{2s}$ cancels the change
of weight since $t(v_j)=2$. The next proposition measures
how accurately the sum shares this translation invariance.

When $J'=J$ we need the following measure $\mathcal V_C$ on
$V$, where $C$ denotes the four chosen divisors. Sum over
$\bx\in(\Z\setminus\{0\})^4$. For fixed $\bx$ integrate in
all the pairs using additive measure at every place, imposing
the local conditions and normalization at all primes. Take the
image by the real logarithmic scales $\ell$, with weight
$2^{-r} e^{-t(\ell)}$. At almost all primes the allowed
proportion for fixed $\bx$ is $1-O(p^{-2})$, even with
the extra conditions, by Lemma~\ref{lem:tests}. Write $\mathcal V_{C,h}(\varphi)$ for
the corresponding integral with test $\varphi(\ell-h)$.

\begin{proposition}\label{prop:dir}
Under these hypotheses, if $\psi$ is smooth with support in
a fixed ball, then for $j\in J'$,
\begin{equation}\label{eq:dir}
 |\mu_h(\partial_{v_j}\psi)|\ll \qlev^C e^{-cz}\|\psi\|_{C^2}.
\end{equation}
If $J'=J$, then for every smooth $\varphi$ supported in the ball,
\begin{equation}\label{eq:allfree}
 \left|\mu_h(\varphi)-\mathcal V_{C,h}(\varphi)\right|
       \ll \qlev^C e^{-cz}\|\varphi\|_{C^1}.
\end{equation}
The constants $c,C>0$ may depend on $\kappa$.
\end{proposition}

Two estimates allow us to pass from the sum to the integral.
The sieve below is uniform in the coefficients of the
polynomials and in the modulus. We then show that outside
a set of small mass the lattices of the pairs have bases
short enough for this sieve to apply.

\subsection{Sieving in rectangles}

We use inclusion--exclusion here and in Section~\ref{sec:central}.
We sieve at primes up to $P$ and stop each term of the
expansion when the product of its primes exceeds $Y$.
Separating these two bounds will be useful in the central region.

\begin{lemma}\label{lem:sieve}
Let $\nu$ be a finite positive measure on $\mathcal X$.
For primes $p$ in a set $\mathscr P$ let $\mathscr E_p$ be measurable
subsets of $\mathcal X$ and let $0\le\beta_p\le1$.
For $P,Y\ge2$ write
$\mathcal X_P=\mathcal X\setminus
\bigcup_{p\in\mathscr P,\,p\le P}\mathscr E_p$.
For squarefree $d$ supported on these primes up to $P$ set
$\mathscr E_d=\bigcap_{p\mid d}\mathscr E_p$ and
$\beta(d)=\prod_{p\mid d}\beta_p$, with $\mathscr E_1=\mathcal X$.
Then for $M\ge0$,
\begin{align*}
 \left|\nu(\mathcal X_P)-M\prod_{\substack{p\in\mathscr P\\p\le P}}(1-\beta_p)\right|
 &\le \sum_{d\le PY}\left|\nu(\mathscr E_d)-M\beta(d)\right|\\
 &\quad +M Y^{-1/2}\prod_{\substack{p\in\mathscr P\\p\le P}}(1+\sqrt p\,\beta_p).
\end{align*}
The sum is over the indicated squarefree integers.
\end{lemma}
\begin{proof}
Expand the products of $1-\mathbf1_{\mathscr E_p}$ and
$1-\beta_p$ in the same increasing order of primes.
In both expansions stop a term as soon as the product $d$
of the selected primes exceeds $Y$. Each such $d$ is at
most $PY$ and occurs once, since its last selected prime
is its largest.

For $d\le Y$ the two terms differ after integration and
scaling by $|\nu(\mathscr E_d)-M\beta(d)|$ in absolute value.
For a stopped term the two signs agree and the remaining
factors lie between zero and one. Hence the difference is at most
\[ \max\{\nu(\mathscr E_d),M\beta(d)\}\le |\nu(\mathscr E_d)-M\beta(d)|+M\beta(d). \]
Sum over $d$, using $1\le\sqrt{d/Y}$ for $d>Y$ to bound
the last terms.
\end{proof}

For primes above $P$ we need to bound both $\sum_{p>P}\beta_p$
and the measure of $\mathcal X_P\cap
\bigcup_{p\in\mathscr P,\,p>P}\mathscr E_p$. In rectangles
we can drop the restriction to $\mathcal X_P$. We use two estimates.
Let $\mathcal R\subset[-H,H]^b$ be an axis-parallel rectangle
of volume $V_0$ and shortest side $N\ge2$, with $H\ge2$.
We take the degrees and the numbers of variables and polynomials
to be bounded. For a polynomial $G$ nonzero modulo $p$,
\begin{equation}\label{eq:singleprime}
 \#\{\zeta\in\mathcal R\cap\Z^b:G(\zeta)\equiv0\bmod p\}
       \ll V_0(p^{-1}+N^{-1}).
\end{equation}
Indeed each residue class occupies at most a fraction
$1/p+O(1/N)$ of a coordinate interval, relative to its length.
Count roots in one variable and apply induction to a nonzero
coefficient on the slices where the polynomial vanishes identically.

Let $G_1,\ldots,G_a\in\Z[X_1,\ldots,X_b]$ have coefficients of
absolute value at most $H$ and common zero set of codimension
at least two over $\Q$. For any set $\mathscr P$ of primes at
which at least one polynomial is nonzero modulo $p$, we have
for $Y\ge2$
\begin{equation}\label{eq:rectlarge}
 \#\left\{\zeta\in\mathcal R\cap\Z^b:
   \begin{array}{l}p\mid G_i(\zeta)\text{ for all }i\\
             \text{at some }p\in\mathscr P,\ p>Y\end{array}\right\}
 \ll V_0\log(2H)\left(\frac1{Y\log Y}+\frac1N\right).
\end{equation}
We use Browning and Heath-Brown's uniform version
\cite[Lemma~2.1]{BHB} of Bhargava's geometric sieve estimate
\cite[Theorem~3.3]{Bha}. First divide out the gcd of all the
coefficients. Its prime divisors are outside $\mathscr P$.
The polynomials now have no common factor in $\Z[X_1,\ldots,X_b]$
by the codimension hypothesis. An integral translation and
enlargement to a centred box change each side length by at most
a constant factor and leave the coefficients bounded by $H^{O(1)}$.
Thus the logarithm in their estimate is $O(\log(2H))$.

\begin{lemma}\label{lem:rect}
For $z\ge1$ suppose the rectangle above has $H=e^{Cz}$
and $N\ge e^{\kappa z}$ for fixed $C,\kappa>0$. For each residue class
$\alpha\bmod W$ in $\Z^b$ take a real Borel weight
$\varphi_\alpha$ supported in $\mathcal R$. Suppose it has
absolute value at most one and total variation at most one on
each line parallel to a coordinate axis.

At each $p\nmid W$ exclude a set of classes modulo $p$ of
proportion $\beta_p$. Assume the following.
\begin{enumerate}
\item Except at $O(1+z)$ primes the excluded classes lie in the
union of the zero sets of a bounded number of systems as in
\eqref{eq:rectlarge}. The systems are the same at all these
primes and have codimension at least two also modulo $p$.
The subset excluded from this union may vary with $p$.
\item At the exceptional primes the excluded classes lie on
a bounded number of proper hypersurfaces of bounded degree.
\end{enumerate}
The systems and exceptional primes may vary with the
rectangle. Summing over the
integer points avoiding all the excluded classes, we have
\[ \sum_{\zeta}^{\prime}\varphi_{\zeta\bmod W}(\zeta) =\prod_{p\nmid W}(1-\beta_p)\,\frac1{W^b}\sum_{\alpha\bmod W}\int_{\mathcal R}\varphi_\alpha +O(V_0 W e^{-cz}) \]
for some $c>0$ independent of $W$, the weights and the systems.
\end{lemma}

\begin{proof}
We can assume the weights nonnegative by taking positive and
negative parts. Use Lemma~\ref{lem:sieve} with weighted counting
measure, the excluded classes as $\mathscr E_p$, and the average of the
real integrals as $M$. Take $P=Y=N^{1/8}$. We may assume $Y\ge2$
and $WY^2\le N$, since otherwise the trivial bound $O(V_0)$
suffices on decreasing $c$.

For $d\le Y^2$ as in that lemma work modulo $Wd$. On one
progression of step $Wd$ the sum differs from the integral
divided by $Wd$ by at most the variation, by comparison on
successive intervals of length $Wd$. Replace sums by integrals
one coordinate at a time. In every other coordinate the number
of terms or the scaled length is bounded by a constant times
the side length divided by $Wd$. Summing the errors over at most
$(Wd)^b$ classes gives $O(V_0Wd/N)$. The Chinese remainder
theorem gives exactly $M\beta(d)$ for the main term since
$(d,W)=1$. Here $\beta_p$ is the actual proportion excluded.
We use the containing zero sets only for upper bounds. The total error for these $d$ is $O(V_0 W Y^4/N)$.

The degree and codimension bounds give $\beta_p\ll p^{-2}$
except at the exceptional primes, where $\beta_p\ll p^{-1}$.
Indeed a component of dimension $s$ and degree $D$ has at
most $Dp^s$ points with coordinates in $\F_p$. For $s>0$
slice by the $p$ values of a nonconstant coordinate and use
induction. B\'ezout's theorem bounds the sum of the degrees
on each slice by $D$ and the sum for the original systems
by a constant. Thus
$\prod_{p\nmid W}(1+\sqrt p\,\beta_p)\ll\exp(O(\sqrt z))$,
since the sum of $p^{-1/2}$ over any $O(1+z)$ primes is
$O(\sqrt z)$. The cost of extending the product to $p>Y$ is
$O(V_0(1+z)/Y)$ by the same bounds on $\beta_p$.
Finally \eqref{eq:rectlarge} and \eqref{eq:singleprime} bound
the mass of the union for $p>Y$ by
$O(V_0(1+z)(Y^{-1}+N^{-1}))$. All errors satisfy the stated bound.
\end{proof}

To check the variation hypothesis we work on a real set
of bounded semialgebraic complexity where $\ell-h$
belongs to a fixed box. The coordinates of $Z,W_i$ in our
applications are polynomials of bounded degree in the summation
variables, with arbitrary real coefficients. On each coordinate
line the set consists of boundedly many intervals and points.
After a bounded number of further subdivisions each maximum
norm is the absolute value of one polynomial and is monotone.
Hence each reference coordinate of $\ell-h$ is monotone and
bounded on each piece. For $z=t(h)$, the weight
$e^{z-t(\ell)}\varphi(\ell-h)$, extended by zero, has supremum
and variation on each such line $O(\|\varphi\|_{C^1})$.
The bound includes jumps at the ends of the pieces. We can
therefore apply Lemma~\ref{lem:rect} after division by this bound.

\subsection{Truncation and lattice bases}
In \eqref{eq:loss} enlarge $\cE$ to $\cF$ and use the resulting
$q_a,q$. Both the count and the measure $\mathcal V_C$ on the
translate of the ball have bounded mass, and the part with
$qR(\bx)>M$ has mass $O_\varepsilon(\qlev^\varepsilon M^{-\eta})$
for some $\eta>0$ and every $\varepsilon>0$. For the count this
follows from \eqref{eq:moment}. At each extra prime we now sum
also over valuations with one positive entry. There is no loss
in \eqref{eq:fixed} and all the $\lambda_p$ are zero for that
case. Thus the extra factor is $1+O(p^{-1+\eta})$ and their
product is $O_\varepsilon(\qlev^\varepsilon)$.

For $\mathcal V_C$ each summand on the translate is bounded by
a constant times
\[ \frac{\prod_p\rho_p((v_p(x_a))_a)}{|P_C|} \int_{U(\R)} \mathbf1_{\{|\log|x_a|+\xi_a(P)-e_a|\le K_{1}\ \forall a\}} \dd\tau_{\infty,0}(P) \]
by \eqref{eq:real} and \eqref{eq:rho}, since the factors
$|cP_C^n|_v$ cancel by the product formula. Here $K_1$ bounds
the offsets in the four initial coordinates.
The factor $R(\bx)$ is $\ll\exp(\sum_a\xi_a(P))$ there.
For fixed $P$ and $q_a$ the sum of $1/|x_a|$ over nonzero
multiples of $q_a$ in each indicated interval is $O(1/q_a)$.
Outside $\cP(\bx)$ the factors $\rho_p$ are at most one.
The moment bound follows by summing
$q^{-1+\eta}\prod_{p\in\cP(\bx)}\rho_p((v_p(q_a))_a)$ over the
$q_a$ and using Lemma~\ref{lem:localmoment}. As before the extra
factors at the primes of the level are $1+O(p^{-1+\eta})$.
Dropping the conditions and taking the level to be one proves
the unrestricted mass bound.

We can now restrict to $0<|x_a|\le X_a$ and $qR(\bx)\le M$.
For fixed $(q_a)_a$ write
$S=\cF\cup\{p:p\mid q\}$, $x_a=q_a d_a$, with the signed integers
$d_a$ pairwise coprime and prime to $S$, and let $D=\prod_a|d_a|$.
Here the $d_a$ denote signed integer moduli. Since
$qR(\bx)=Q_*/D$, we have $Q_*/M\le D\le Q_*$.
Moreover each $q_a\le M$ and $X_a/M\le |d_a|\le X_a$.
Thus there are $M^{O(1)}$ choices of the $q_a$ and of the
dyadic ranges $D_a\le|d_a|<2D_a$. Write $Q=\prod_a D_a$,
so $D\asymp Q$. For $p\in S$, by
Lemma~\ref{lem:tests} and \eqref{eq:poly}, normalization,
the congruences and any tests from $\mathscr S$ at these
primes are determined modulo
\[ W=\prod_{p\in S}p^{K_{2}(1+v_p(q)+v_p(\qlev))}\ll(\qlev M)^{O(1)} \]
for a sufficiently large fixed integer $K_{2}$.

At the other primes the divisibilities place each pair $U_j$ in
the lattice
\[ \Lambda_j(\bd)=\{v\in\Z^2:d_a\mid L_{aj}(v)\text{ for every }a\},\qquad \det\Lambda_j(\bd)=D . \]
The determinant follows from the Chinese remainder theorem.
For a reduced basis in the plane the product of the two
lengths is comparable to $D$. A basis vector can therefore
be too long only if the lattice contains a very short
nonzero vector. We count these short vectors as $\bd$ varies.

\begin{lemma}\label{lem:ratios}
Fix a label $j$ and write $L_a=L_{aj}$. For any $Y>0$ the
number of $(\bd,v)$ with pairwise coprime $d_a$ prime to
$\cE$, in arbitrary ranges $D_a\le|d_a|<2D_a$, and
$v\in\Z^2$ of length at most $Y$ satisfying
$d_a\mid L_a(v)$ and $L_a(v)\ne0$ for every $a$, is $O(Y^2)$.
\end{lemma}
\begin{proof}
Reorder so that $D_1,D_2$ are the two largest and fix $d_3,d_4$.
Let $l=|d_3d_4|$. Write $L_i(v)=d_i s_i$ for $i=1,2$, with
$0<|s_i|\ll Y/D_i$. Expressing $L_3,L_4$ in the basis $L_1,L_2$
gives the congruence
$s_1d_1\equiv b s_2d_2\bmod l$ for some unit $b$.
For fixed $s_1,s_2$ there are at most $\gcd(s_1,s_2,l)$ choices
for $d_1/d_2$ modulo $l$. Each confines $(d_1,d_2)$ to a lattice
of determinant $l$. The pair is primitive in $\Z^2$, so the
triangle argument of Section~\ref{sec:uniform} gives $O(1+D_1D_2/l)$ choices. Moreover
\[ \sum_{s_1,s_2}\gcd(s_1,s_2,l) \le\sum_{g\mid l}g\!\!\sum_{\substack{s_1,s_2\\g\mid s_1,\ g\mid s_2}}\!1 \ll \frac{Y^2}{D_1D_2}\sum_{g\mid l}g^{-1} . \]
The two values $s_i d_i$ determine $v$ uniquely.
The last divisor sum has bounded average over $d_3,d_4$ by
bounding it by the product of the two separate divisor sums and using
$\sum_{g\ge1}g^{-2}<\infty$. Summing gives
$O(Y^2(1+D_3D_4/(D_1D_2)))=O(Y^2)$ tuples, as required.
\end{proof}

\begin{lemma}\label{lem:basis}
For $j\in J'$ set $N_j=e^{u_j/3}$. Except for
$O(Q e^{-4\kappa z/3})$ tuples $\bd$ in the specified ranges,
every $\Lambda_j(\bd)$ for $j\in J'$ has a basis with lengths
at most $R_j/N_j$ and angle of sine at least $\sqrt3/2$.
\end{lemma}
\begin{proof}
Fix $j$ and write $L_a=L_{aj}$. Complete a shortest nonzero
vector to a basis and reduce the parallel component of the
second vector to at most half the length of the first. The
angle bound follows by minimality, and the product of lengths
is at most $2D/\sqrt3$. Thus failure implies a shortest vector
$v$ of length at most $Y=K_{3} Q N_j/R_j$, for fixed $K_{3}$. We have
$Y\ll e^{-2u_j/3}\min(\sqrt Q,Q/\max_a D_a)$
since $R_j\ge e^{u_j}\max(\sqrt{Q_*},\max_a X_a)$.
If $L_a(v)=0$, write $v$ as an integer times a primitive
generator of this line. The integer is divisible by $\prod_{i\ne a}|d_i|$ by the unit determinants
outside $S$. This is impossible for large $z$.
With all four values nonzero, Lemma~\ref{lem:ratios} gives
$O(Y^2)=O(Q e^{-4\kappa z/3})$ exceptional tuples. Sum over
the bounded number of labels.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:dir}}
We apply the sieve with test $\varphi=\partial_{v_j}\psi$
for \eqref{eq:dir} and with an arbitrary smooth $\varphi$
for \eqref{eq:allfree}. By homogeneity suppose
$\|\varphi\|_{C^1}\le1$. Choose the bounds in \eqref{eq:sizes}
for a ball large enough to include translations of the tests
by $s v_j$ for $|s|\le1$. Take $M=e^{\epsilon z}$ with small
$\epsilon>0$. The exceptional tuples in
Lemma~\ref{lem:basis} contribute $O(M^{O(1)}e^{-4\kappa z/3})$
after weighting. For the count use Proposition~\ref{prop:uniform}
and $Q\ll e^\delta$. For $\mathcal V_C$ the same estimate
follows by imposing just the divisibilities at $p\notin S$,
whose product of densities is $D^{-n}$. The unweighted real
volume at fixed $\bx$ is $O(\prod_j R_j^2)$ and
$\prod_j R_j^2/D^n\ll M^n e^{z-\delta}$.

For the remaining tuples write each free pair in the basis of
Lemma~\ref{lem:basis}. If $J'\ne J$, first fix the other pairs.
It suffices to sum over choices admitting a completion to an
integral lift satisfying all the conditions in the enlarged
translate. By \eqref{eq:prefix} the
number of choices for fixed $\bx$ is at most
$M^{O(1)}\exp(z-\delta-\sum_{j\in J'}y_j)$.
When $J'=J$ we consider every $\bx$ left after the exclusions.

For a basis vector of length $l$ the corresponding coefficient
lies in an interval about zero of length $K_{4}R_j/l$,
by the angle bound. We choose $K_{4}$ large enough that
these intervals contain all real pairs in the enlarged translate.
The resulting rectangle has shortest side $\ge e^{\kappa z/4}$ for large $z$ and
volume
\[ V_0\ll\prod_{j\in J'}(R_j^2/D) \ll M^n\exp\left(\sum_{j\in J'}y_j\right). \]
Since there are at most $O(Q_*)=O(e^\delta)$ choices for
$\bx$, \eqref{eq:prefix} gives $\sum V_0\ll M^{O(1)}e^z$
over all the rectangles.

We verify the hypotheses of Lemma~\ref{lem:rect} in this rectangle.
At primes in $S$ the chosen bases are invertible over $\Z_p$
because their determinants are units.
Use the residue conditions modulo $W$ described above. Elsewhere
the bases generate the required local lattices, and the remaining
tests are modulo $p$ by Lemma~\ref{lem:tests}. We include the
simultaneous vanishing of the two entries in each pair
of $\mathscr S_p$ among the failures at $p$.

At $p\notin S$ not dividing any of the fixed half-spin entries,
the locus of adjacent zeros has codimension at least two,
as it does over $\Q$, by Lemma~\ref{lem:tests}. It contains
every failure. We can use the same polynomial systems at
all these primes, even when $\mathscr S_p$ varies. Indeed
in \eqref{eq:poly} we can clear denominators by a fixed integer
times a fixed power of $P_C$, a unit here. The entries,
basis vectors and resulting coefficients have size $e^{O(z)}$,
by the size bounds on the cone.

The fixed entries are nonzero integers, so only $O(1+z)$
other primes remain. At each such prime every failure system
has a nonzero equation in the local lattice coordinates.
For $J'\ne J$ this follows from a completion that passes
all the tests. For $J'=J$ use properness in
Lemma~\ref{lem:tests}, since at most one $x_a$ is a nonunit
outside $S$.

For each class modulo $W$ use the joint indicator of all
conditions at $S$ as a scalar weight. Membership in $U$, the
real condition and a box constraint
on $\ell-h$ have bounded semialgebraic complexity. Inside
the box use the weight $e^{z-t(\ell)}\varphi(\ell-h)$.
Its variation on coordinate lines is bounded as explained
after Lemma~\ref{lem:rect}. Hence the total error after
restoring the factor $2^{-r}e^{-z}$ is
\[ \ll e^{-z}\sum V_0 W e^{-c'z} \ll \qlev^{O(1)}M^{O(1)} e^{-c'z}. \]
Here $c'>0$ is independent of $\epsilon$ because the bounds
for the degrees, coefficient sizes and shortest side are.
Taking $\epsilon$ sufficiently small gives the required saving
for this error and for the exclusions.

In the main term the local factors are independent of the real
variables. The real change back to $U_j$ contributes $D^{-1}$
for each free pair. This is precisely the product of the local
masses of its divisibility lattices, so the full integral for
$J'=J$ is the asserted comparison measure, up to the exclusions
already estimated. For the derivative test we can evaluate the
real integral even with pairs fixed. Multiplying $U_j$ by
$e^s$ changes $\ell$ by $s v_j$ and fixes the base point.
Its Jacobian $e^{2s}$ cancels the change of $e^{-t(\ell)}$.
Consequently
\[ \int e^{-t(\ell)}\psi(\ell-h+s v_j)\prod_{i\in J'}\dd U_i =\int e^{-t(\ell)}\psi(\ell-h)\prod_{i\in J'}\dd U_i\qquad(|s|\le1), \]
with the same base conditions in both integrals. The enlarged rectangle contains the supports for $|s|\le1$.
Differentiating at zero shows that the derivative integral
vanishes for each choice of fixed coordinates. This proves
\eqref{eq:dir}. For \eqref{eq:allfree} we integrated over
all pairs and used every remaining $\bx$.
\qed

\subsection{A direction from projective space}
The projective model gives a second integral approximation.
Let $\mathcal I=\{E_i^R:1\le i\le m\}$ for an even set $R$.
For $\mathcal V_{\mathcal I}$ we sum over the nonzero integer
values $x_i^R$ and integrate in $Z^R$ at all places, with
the same weight, normalization and local conditions as for
$\mathcal V_C$.

\begin{proposition}\label{prop:spin}
There are constants $A_0>1$ and $c,C>0$ with the following
property. If $h\in\C$, $z=t(h)\ge1$ and $a\ge A_0\max_i d_i$
in \eqref{eq:star}, then \eqref{eq:allfree} holds with
$\mathcal V_{\mathcal I}$ in place of $\mathcal V_C$.
In particular \eqref{eq:dir} holds with $v^R$ in place of $v_j$.
\end{proposition}

\begin{proof}
Let $s=\sum_i d_i$. Since $|x_i^R|\ll e^{d_i}$ there are
$O(e^s)$ choices for the exceptional values. As in
Section~\ref{sec:lifts}, every coordinate of $Z,W_i$ is a
homogeneous polynomial in $Z^R$ times a Laurent monomial
in the $x_i^R$.

We count $Z^R$ in a cube of side $K_{5} e^{a+s}$ with $K_5$
large enough to cover the enlarged support of the real test. At
primes in $\cF$ or dividing the exceptional values we clear
denominators in all sections, as in Lemma~\ref{lem:tests}.
This gives a modulus $W\ll\qlev^{O(1)}e^{O(s)}$ for all tests
there, including those from $\mathscr S$. At the other
primes the expressions are integral, with variables $Z^R$
unrestricted before the primitivity tests. Failure of any test forces two adjacent sections to
vanish, by the product argument in that lemma for normalization
and by definition for $\mathscr S$. The singleton sections in the signed labeling are units.
The others have equations in $Z^R$ given by distinct absolutely
irreducible forms up to units. Indeed their strict transforms
are distinct geometrically prime divisors, and none is
exceptional in this model. After enlargement of $\cE$ any two
such forms still have common zero set of codimension at least
two modulo $p$. The same argument over $\Q$ gives the other
codimension condition in Lemma~\ref{lem:rect}.

We may first assume $A_0\ge m$, so $s\le a$ and $a\gg z$.
All the size and degree bounds in the sieve are uniform under
this assumption. The volume of the cube times the number of
exceptional tuples is at most a constant times $e^{z+O(s)}$
by \eqref{eq:star}. Apply Lemma~\ref{lem:rect} with the same
variation bound as before. The normalized error is
$O(\qlev^C e^{O(s)-c'z}\|\varphi\|_{C^1})$ with $c'>0$
independent of $A_0\ge m$. Since $s\le ma/A_0$, we can
choose $A_0$ large enough to absorb the loss. At fixed
exceptional values the main term integrates $\varphi(\ell-h)$
with the prescribed weight in $Z^R$ and the local densities
from the sieve. Summing gives $\mathcal V_{\mathcal I,h}(\varphi)$.
Scaling $Z^R$ by $e^u$ shifts $\ell$ by $u v^R$. Its Jacobian
cancels the change in weight since $t(v^R)=n+1$. Differentiation
as in Proposition~\ref{prop:dir} gives the last assertion.
\end{proof}

\subsection{Harmonic sums for prescribed section values}\label{subsec:harmonic}
The two integral approximations have the same description
in logarithmic coordinates. To include the face measures of
Section~\ref{sec:quotient}, let $\mathcal I$ be any set of $k$
half-spin divisors whose classes extend to an integral basis.

For later use allow the logarithmic height vector to change by
a bounded Borel function $\chi=\sum_v\chi_v$ on the adelic space,
where each $\chi_v$ depends only on $P_v$ and $\chi_p=0$ outside
$\cE$. Write
\[ \ell_*=\ell+\chi,\qquad \dd\tau_*=e^{-t(\chi)}\dd\tau_{H_0}, \qquad \xi_D^*=-\log\|s_D(P_\infty)\|_{\infty,0}+\chi(D). \]
Here $\chi(D)$ denotes evaluation of the vector $\chi$ on $D$.
For the metrics of Theorem~\ref{thm:multiheight}, on each
basis class $D$ we take
$\chi_v(D)=\log(\|\cdot\|_{v,0}/\|\cdot\|_{v,*})$.
Then $t(\chi_v)=\log f_v$ for $H=H_*$, so $\tau_*=\tau_{H_*}$.
For the reference metrics $\chi=0$. We ignore the null sets
where a section vanishes. For a prime $p$ let
$k_{p,D}=-\log\|s_D(P_p)\|_{p,0}/\log p$. These are nonnegative
integers. For $\mathbf k\in\Z_{\ge0}^{\mathcal I}$ let
$|\mathbf k|=\sum_D k_D$ and define
\begin{equation}\label{eq:localweight}
 a_{p,\mathcal I}(\mathbf k)=
 \frac{p^{|\mathbf k|}}{(1-p^{-1})^k}
 \Pr\big((k_{p,D})_{D\in\mathcal I}=\mathbf k\big).
\end{equation}
For $p\in\cF$ use the point mass at $P_p$, so the probability
is an indicator. For $p\notin\cF$ use the probability
proportional to $\tau_{p,0}$ on the set passing the tests
of $\mathscr S_p$. For $\mathbf x\in\N^{\mathcal I}$
write $\pi(\mathbf x)=\prod_D x_D$, with $\N=\{1,2,\ldots\}$.
Let $a_{\mathcal I}(\mathbf x)$ be the product of
\eqref{eq:localweight} at $\mathbf k=(v_p(x_D))_D$.
On $\R^{\mathcal I}$ define
\begin{equation}\label{eq:harmonic}
 \mathcal H_{\mathcal I}=
  \int_{\cA}\sum_{\mathbf x\in\N^{\mathcal I}}
  \frac{a_{\mathcal I}(\mathbf x)}{\pi(\mathbf x)}
    \delta_{\log\mathbf x+\boldsymbol\xi^*}\dd\tau_* .
\end{equation}
Here $\boldsymbol\xi^*=(\xi_D^*)_{D\in\mathcal I}$ and logarithms of tuples are componentwise. In particular
$\mathcal H_{\varnothing}=\tau_*(\cA)$.

For either set of exceptional divisors $\mathcal I$ in
Lemma~\ref{lem:measure} and the reference metrics we have
\begin{equation}\label{eq:VC}
 \dd\mathcal V_{\mathcal I}
      =\dd\mathcal H_{\mathcal I}\,\dd\ell',
\end{equation}
where $\ell'$ consists of the $b_j$ for the product model
and of $\ell(L^R)$ for the projective model.
Indeed fix the absolute values of the $k$ nonzero integers.
By \eqref{eq:measure} we may use $\dd\Omega_{v,\mathbf x}$
in place of additive measure in the free vectors, since
$\prod_v|c\,\pi(\mathbf x)^n|_v=1$. In \eqref{eq:real} the
exponential cancels the weight and the denominator gives
$1/\pi(\mathbf x)$. The signs of the fixed integers and of
the free coordinates cancel $2^{-r}$. At $p$ the ratio in
\eqref{eq:conditional} to the local Tamagawa factor gives
\eqref{eq:localweight}. For $p\notin\cF$ the mass of
the allowed set is already included in $\tau_*(\cA)$, so
we use the conditional probability there.
Translating $\ell$ by $\chi$ preserves Lebesgue measure in
the free coordinates and multiplies the weight by $e^{-t(\chi)}$.

\begin{lemma}\label{lem:harmonic}
The measures \eqref{eq:harmonic} are locally finite. For
$\mathcal J\subseteq\mathcal I$, write $e=(e_D)_{D\in\mathcal I}$
and $M_1=\min_{D\in\mathcal I\setminus\mathcal J} e_D$.
If the complement is nonempty and $M_1\ge1$, then on the
translate by $e$ of a fixed ball, replacing $\mathcal H_{\mathcal I}$
by $\mathcal H_{\mathcal J}$ times Lebesgue measure in the other
coordinates gives an error
$O_\epsilon(\qlev^\epsilon e^{-cM_1}\|\psi\|_{C^1})$ against a smooth
test $\psi$ supported there, for some $c>0$ and every $\epsilon>0$.
\end{lemma}

\begin{proof}
Write $a_{\mathcal I}(\mathbf x)=\sum_{\mathbf h\mid\mathbf x}
g_{\mathcal I}(\mathbf h)$ by M\"obius inversion. The coefficients
of $g_{\mathcal I}$ come from the local series
\begin{equation}\label{eq:inv}
 \prod_{D\in\mathcal I}(1-Z_D)
 \sum_{\mathbf k} a_{p,\mathcal I}(\mathbf k)\prod_D Z_D^{k_D}.
\end{equation}
We multiply the series without dividing by their constant terms,
which may vanish. For some $0<\eta<1/2$ and every $\epsilon>0$
we claim
\begin{equation}\label{eq:absharm}
 \int_{\cA}\sum_{\mathbf h}
   \frac{|g_{\mathcal I}(\mathbf h)|}{\pi(\mathbf h)^{1-\eta}}
      \exp\left(\eta\sum_D |\xi_D^*|\right)\dd\tau_*\ll_\epsilon\qlev^\epsilon .
\end{equation}

Write $\Pr_p,\mathbb E_p$ for probability and expectation
under the normalized measure $\tau_{p,0}$ before imposing any
tests. At a good prime Lemma~\ref{lem:localmoment} gives
$\Pr_p(k_{p,D}=1)=p^{-1}+O(p^{-2})$ and
$\Pr_p(\sum_{D\in\mathcal I}k_{p,D}\ge2)=O(p^{-2})$.
For small $\eta$ the weight below has bounded fourth moment
by the same lemma. H\"older's inequality gives
\begin{equation}\label{eq:twop}
 \mathbb E_p\left[p^{\eta\sum_D k_{p,D}}
    \mathbf1_{\{\sum_D k_{p,D}\ge2\}}\right]\ll p^{-3/2}.
\end{equation}
At $p\notin\cF$ these three bounds still hold after conditioning
on $\mathscr S_p$. Indeed the rejected set has probability
$O(p^{-2})$ and the allowed set has probability at least $1/2$.

Consequently at $p\notin\cF$ the constant coefficient in
\eqref{eq:inv} is $1+O(p^{-2})$ and the linear coefficients
are $O(p^{-1})$. The absolute sum at $Z_D=p^{-1+\eta}$ is
$1+O(p^{-3/2})$ after decreasing $\eta$ if needed. At $p\in\cF$
before multiplication by the linear factors there is just
one term. Its contribution after multiplication and averaging
the absolute sum is at most
\[ \left(\frac{1+p^{-1+\eta}}{1-p^{-1}}\right)^k \mathbb E_p\,p^{\eta\sum_D k_{p,D}} . \]
Here we drop the joint finite condition before integrating
the absolute sum, so the residue classes may be coupled.
The bound is finite at the fixed primes. At the remaining
primes of $\cF$, separating total valuations zero, one and
at least two gives $1+O(p^{-1+\eta})$ by \eqref{eq:twop}.
For each $\epsilon>0$ this is at most $p^\epsilon$ for
all sufficiently large $p$, giving a product
$O_\epsilon(\qlev^\epsilon)$. Boundedness of the shifts and
Lemma~\ref{lem:localmoment} at infinity prove \eqref{eq:absharm}.
These bounds also justify the products defining $a_{\mathcal I}$.
Setting some $Z_D=p^{-1}$ in \eqref{eq:inv} sums out the
corresponding probabilities and gives exactly the series for
the remaining coordinates. In particular summing
$g_{\mathcal I}(\mathbf h)/\pi(\mathbf h)$ over the coordinates
outside $\mathcal J$ gives $g_{\mathcal J}(\mathbf h_{\mathcal J})/
\pi(\mathbf h_{\mathcal J})$.

After inversion, \eqref{eq:harmonic} integrates a sum with weights
$g_{\mathcal I}(\mathbf h)/\pi(\mathbf h)$ of products of the
one-dimensional measures
$\sum_{d\ge1}d^{-1}\delta_{\log d+\xi_D^*+\log h_D}$.
Their masses on intervals of fixed length are uniformly bounded.
On any subinterval of $[u-1,u+1]$ their masses differ from
Lebesgue measure by $O(\exp(\xi_D^*+\log h_D-u))$ if
$u\ge \xi_D^*+\log h_D+1$, by comparison with the integral of $1/x$.
Thus we may replace the indicated factors one at a time by
Lebesgue measure, using integration by parts against the test.
When $\log\pi(\mathbf h)+\sum_D|\xi_D^*|>M_1/2$ use the bounded
masses and \eqref{eq:absharm}. The marginal identity just
proved completes the argument.
\end{proof}

\section{An average over two horocycle parameters}\label{sec:horo}

A basis of the kernel of the matrix of centres gives two
parameters for a product of expanding horocycles. Each
factor depends on one linear form in these parameters.
When there are more than two factors the joint average
need not factor at finite scale. The following proposition
gives a power saving in the limit, uniformly in the
congruence level.

\subsection{An estimate uniform in the level}
Let $\omega_1,\ldots,\omega_d$ be fixed nonzero integral linear
forms in two variables, any two linearly independent. Write
\[ G=\mathrm{SL}_2(\R),\qquad n_+(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},\qquad g_R=\begin{pmatrix}R^{-1}&0\\0&R\end{pmatrix}\quad(R\ge2). \]
Let $\Gamma(N)$ be the kernel of reduction modulo $N$ in
$\mathrm{SL}_2(\Z)$, $N\ge1$, and let $m_N$ be Haar probability
on $Y_N=\Gamma(N)\backslash G$. We write $m_N(f)=\int f\dd m_N$.
Let $S_k(f)$ be the sum of the suprema of all derivatives of
$f$ of order at most $k$, including order zero, along a fixed
basis of the Lie algebra acting by right translation.

\begin{proposition}\label{prop:horo}
For some $\eta>0$ and all smooth $f_i$ on $Y_N$ with finite $S_3$,
\begin{equation}\label{eq:horo}
 \frac1{N^2}\int_{[0,N]^2}\prod_{i=1}^d f_i(n_+(\omega_i(v))g_R)\dd v
   =\prod_{i=1}^d m_N(f_i)
      +O\left(N R^{-\eta}\prod_{i=1}^d S_3(f_i)\right).
\end{equation}
The exponent and implied constant are independent of $N$.
\end{proposition}
\begin{proof}
Let $\mathcal K$ denote differentiation along the rotations
and set $\mathcal S(f)=\sum_{j=0}^3\|\mathcal K^j f\|_{L^2(m_N)}$.
For some $0<\rho<1$, uniformly in $N$ and $g\in G$, we have
\begin{equation}\label{eq:matrix}
 \left|\int f(xg)\overline{h(x)}\dd m_N(x)-m_N(f)\overline{m_N(h)}\right|
 \ll (1+\norm g)^{-\rho}\mathcal S(f)\mathcal S(h),
\end{equation}
where $\norm g$ is the maximum absolute entry.
Indeed apply \cite[Theorem~2]{Matheus} to the orthogonal
complement of the constants. Selberg's uniform spectral gap
for congruence quotients \cite[Section~4.5]{Eins} bounds the
part of the Casimir spectrum in $(-1/4,0)$ away from zero,
in the normalization of \cite[discussion before Corollary~2.1]{Matheus}.
For $\operatorname{diag}(e^u,e^{-u})$, $u\ge1$, the bound is
therefore $O(u e^{-cu})$ times the two norms for a fixed $c>0$.
In the Cartan decomposition of $g$ the two rotations preserve
these norms, and $\norm g\asymp e^u$. For $u\le1$ use
Cauchy--Schwarz. We have $\mathcal S(f)\ll S_3(f)$.

\smallskip
\noindent\emph{One factor.}
The map $v\mapsto\omega_1(v)$ carries Haar probability on
$(\R/N\Z)^2$ to Haar probability on $\R/N\Z$ by surjectivity.
Thicken the closed orbit $\Gamma(N)n_+(x)$ with measure
$\dd x/N$ by right multiplication by a lower triangular
matrix $b$ near the identity. Use a smooth probability density
in $b$ obtained by rescaling a fixed bump to radius $\epsilon$
in two local coordinates.

The map $(x,b)\mapsto\Gamma(N)n_+(x)b$ is injective for $x$
modulo $N$ and $b$ in a fixed small neighborhood. Indeed the
lower left entry of $n_+(x')b'b^{-1}n_+(-x)$ is small. If
the matrix belongs to $\Gamma(N)$, this entry is zero and the
diagonal entries are integers close to one. The matrix is then
a translation by an element of $N\Z$, which gives the claim.

Write $I_N=[\Gamma(1):\Gamma(N)]$. We have $I_N\le N^3$,
since a possible first column modulo $N$ allows $N$ second
columns with determinant one. In these coordinates $m_N$ has
density $I_N^{-1}$ times a smooth positive function of $b$
independent of $N$. The coefficients of the right translation
derivatives are independent of $x$ by left translation.
Thus the thickened orbit has density $h_\epsilon$ relative to
$m_N$ supported on a set of mass $O(N\epsilon^2/I_N)$, with
derivatives of order $j\le3$ bounded by
$O(I_N/(N\epsilon^{2+j}))$. In particular
\[ \mathcal S(h_\epsilon)\ll (I_N/N)^{1/2}\epsilon^{-4}\le N\epsilon^{-4}. \]
Since $g_R^{-1}b g_R$ is within $O(\epsilon)$ of the identity,
the thickening changes the average by $O(\epsilon S_1(f_1))$.
By \eqref{eq:matrix} the total error is
$O((\epsilon+NR^{-\rho}\epsilon^{-4})S_3(f_1))$.
Take $\epsilon$ a sufficiently small fixed multiple of
$R^{-\rho/5}$.

\smallskip
\noindent\emph{Several factors.}
For two factors the forms give a surjection of tori.
The integral factors, so the result follows from the estimate
for one factor. For $d\ge3$ we use induction by averaging
translates, as in Bj\"orklund and Gorodnik \cite[Section~4]{BG}.
Our choice of translation fixes one factor and moves all the
others.

The constant part of $f_d$ is
covered by the result for $d-1$ factors, so we may assume
$m_N(f_d)=0$ and, by rescaling, $S_3(f_i)\le1$ for every $i$.
Use probability measure on $(\R/N\Z)^2$ and denote integration
by $\mathbb E_v$. Set
\[ x_i(v)=\Gamma(N)n_+(\omega_i(v))g_R,\qquad F(v)=\prod_{i=2}^d f_i(x_i(v)). \]
Choose a unit vector $w\in\ker\omega_1$ and set
$c_i=\omega_i(w)\ne0$ for $i\ge2$. Translation by
$s w/R^2$ fixes $x_1(v)$ and replaces $x_i(v)$ by
$x_i(v)n_+(s c_i)$, since
$g_R^{-1}n_+(x)g_R=n_+(R^2 x)$.

Average these translates over $0\le s\le H$ with $H\ge1$.
By Cauchy--Schwarz and translation invariance,
\begin{align*}
 \left|\mathbb E_v f_1(x_1(v))F(v)\right|^2
 &\le\mathbb E_v\left|\frac1H\int_0^H F(v+s w/R^2)\dd s\right|^2\\
 &\le\frac2H\int_0^H
     \left|\mathbb E_v F(v+s w/R^2)\overline{F(v)}\right|\dd s .
\end{align*}
The second inequality follows by expanding the square and
integrating over the difference of the two parameters.
Each correlation involves $d-1$ tests
$x\mapsto f_i(xn_+(s c_i))\overline{f_i(x)}$.
Their $S_3$ norms are $O((1+s)^6)$, since the adjoint action
of $n_+(x)$ has degree two in $x$. In the product of their
means the last factor is $O((1+s)^{-\rho})$ by \eqref{eq:matrix}
and the others have absolute value at most one. If the exponent
for $d-1$ factors is $\eta'$, the squared average is
$O(H^{-\rho}+N R^{-\eta'}H^{6(d-1)})$. Choosing
$H=R^{\eta'/(6(d-1)+\rho)}$ and taking square roots yields
\eqref{eq:horo}, since $N^{1/2}\le N$.
\end{proof}

\subsection{Lattice vectors with prescribed gcd and residue class}
We act on vectors from the right. For a positive integer $g$ and
a class $a\in(\Z/N\Z)^2$, set
\[ \mathcal P(g,a)=\{c\in\Z^2:\gcd(c_1,c_2)=g,\ c\equiv a\bmod N\}. \]
Write $\delta(g,a)$ for its natural density in $\Z^2$. Equivalently,
this is the product of the local proportions for the two conditions,
using the prescribed valuation of the gcd at every prime. This follows
from the Chinese remainder theorem and the convergent tail
$\sum_p p^{-2}$, by counting nonzero pairs divisible by $p$ in
expanding squares.

For a compactly supported smooth function $W$ on $\R^2$ define its
\emph{Siegel transform} with these restrictions by
\[ F(b)=\sum_{c\in\mathcal P(g,a)} W(cb),\qquad b\in Y_N . \]
This is well defined since $\Gamma(N)$ preserves the set of
coefficient vectors. For $\operatorname{supp}W\subset[-L,L]^2$,
$L\ge1$, we have
\begin{equation}\label{eq:siegel}
 S_k(F)\ll_k L^{k+2}\|W\|_{C^k},\qquad
 m_N(F)=\delta(g,a)\int_{\R^2}W(u)\dd u .
\end{equation}
Indeed the triangle argument of Section~\ref{sec:uniform} bounds
the number of contributing vectors by $O(1+(L/g)^2)$, and
differentiating acts on $W$ by vector fields with linear coefficients.
For the mean formula, as in Siegel's theorem \cite{Siegel}, the
average defines a locally finite $G$-invariant measure on
$\R^2\setminus\{0\}$. There is no mass at zero, and by transitivity
and uniqueness of invariant measure it is a multiple of Lebesgue
measure. Replace $W$ by $T^{-2}W(\cdot/T)$ and let $T\to\infty$.
The triangle bound gives a uniform majorant. For each fixed $b$
the Riemann sums converge to the integral times $\delta(g,a)$,
by first imposing the conditions at finitely many primes and then
using the same tail bound in a square of side $O_b(T)$. This
determines the multiple.

\begin{corollary}\label{cor:row}
For each $i$ choose a set $\mathcal P_i=\mathcal P(g_i,a_i)$
as above. Let $\mathcal B\subset[-L,L]^{2d}$ be a semialgebraic
set of bounded complexity, with $L\ge1$. Then
\begin{align*}
 &\frac1{N^2}\int_{[0,N]^2}
 \sum_{c_i\in\mathcal P_i}
 \mathbf1_{\mathcal B}\big((c_i n_+(\omega_i(v))g_R)_{i=1}^d\big)\dd v\\
 &\hspace{18mm}=\vol(\mathcal B)\prod_i\delta(g_i,a_i)
                     +O\big(N L^C R^{-\eta}\big)
\end{align*}
for some $C,\eta>0$, uniformly in the classes and the $g_i$.
\end{corollary}
\begin{proof}
Rescale the ambient cube to a fixed cube. For $0<h<1$
the $h$-neighborhood of the boundary there has volume
$O(h^\beta)$ for some uniform $\beta>0$ by the observation
after Lemma~\ref{lem:sublevel}.

Use a nonnegative smooth product partition of unity on a grid
of mesh $h$. The sums of terms with supports inside the set or
meeting it bound its indicator from below and above. Each sum
has $O(h^{-2d})$ terms and the two integrals differ by
$O(L^{2d}h^\beta)$ in the original coordinates. Apply
Proposition~\ref{prop:horo} and \eqref{eq:siegel} term by term.
The total error besides this difference is
$O(N(L/h)^C R^{-\eta_0})$ for some $\eta_0>0$.
Take $h$ to be a sufficiently small negative power of $R$.
\end{proof}

\section{Counting near the central ray}\label{sec:central}

On the central ray $\R_{\ge0}h_c$ all the gaps in
\eqref{eq:ugap} vanish. Changing the marking leaves this
ray fixed, so here we use the original projective model of $X$.

We keep the coprimality conditions $\mathscr S$ of
Section~\ref{sec:planes} in $\cA$.

\begin{proposition}\label{prop:central}
There are $\epsilon_*,c,C>0$ such that if $z=t(h)\ge1$ and
$\max_i|y_i(h)|\le\epsilon_* z$, then for any box $K$ in the
reference basis contained in a fixed bounded set,
\begin{equation}\label{eq:central}
 e^{-z}\#\{P\in U(\Q)\cap\cA:\ell(P)-h\in K\}
  =\tau_{H_0}(\cA)\int_K e^{t(w)}\dd w+O(\qlev^C e^{-cz}).
\end{equation}
The estimate is uniform in $\mathscr S$, the sides of the
box and real conditions of bounded semialgebraic complexity.
\end{proposition}

\subsection{Two additive parameters}
Let $\mathsf B$ be the integer matrix with primitive columns $b_i$ representing
the centres. Write $\pi_i$ for the matrix of the integral basis of forms
annihilating $b_i$ from Section~\ref{sec:lifts}. Its kernel over
$\Z_p$ is $\Z_p b_i$ and it maps onto $\Z_p^n$, since $b_i$ is
primitive. Take an integral basis of $\ker \mathsf B\cap\Z^m$ and write $\omega_i$
for the $i$th row of the resulting $m$ by two matrix $\Omega$,
viewed as a linear form. Any two are linearly independent by
linear general position.

In the original basis $L,E_1,\ldots,E_m$ of $\Pic X$, let
$x_i$ denote the value of the canonical section of $E_i$,
normalized by $x_iW_i=\pi_i Z$. These $m$ variables replace the
four initial values of a marking in this section. For $x_i\ne0$, set $P_x=\prod_i x_i$.
We choose a fixed positive integer $D_0$ below. Introduce
coordinates $w_i$ by
\begin{equation}\label{eq:add}
 D_0 Z=\sum_{i=1}^m \frac{P_x}{x_i}w_i b_i,\qquad
 D_0 W_i=\sum_{j\ne i}\frac{P_x}{x_ix_j}w_j\pi_i b_j .
\end{equation}
The right sides are polynomials. Over a field of characteristic
zero the first equation is equivalent to
$\mathsf B(w_i/x_i)_i=D_0 Z/P_x$ and implies the others for a
given lift. The solutions form one orbit of the free action
\begin{equation}\label{eq:shear}
 w_i\longmapsto w_i+x_i\omega_i(v),\qquad v\in\mathbb G_{\rm a}^2 .
\end{equation}
This is the additive action in the invariant theory description
of the Cox ring \cite{CT}. The classes of $x_i,w_i$ in the
Picard grading are $E_i,A+E_i$, respectively.

In these variables each half-spin section of class $D_I$ is a fixed
nonzero rational multiple of the determinant in \eqref{eq:odd}
with $z_i=\gamma_i w_i/x_i$ for fixed $\gamma_i\in\Q^\times$,
multiplied by $\prod_{i\in I}x_i$. For singletons we use $x_i$
up to a fixed scalar. Indeed one can
make all first coordinates of the Gale points nonzero by a
rational basis change, then rescale the representative columns
as in Section~\ref{subsec:gale}. The multiplicities at the
centres give the indicated powers of $x_i$. More explicitly,
a homogeneous form of degree $d=(|I|-1)/2$ evaluated on $Z$
has the factor $P_x^d$. Dividing by
$\prod_i x_i^{d-\mathbf1_{\{i\in I\}}}$ for the strict transform
leaves $\prod_{i\in I}x_i$. Since the monomials of
\eqref{eq:odd} are squarefree, all denominators cancel. For a
triple $\{i,j,k\}$ the three monomials are $w_i x_j x_k$ and
its two permutations, all with nonzero coefficients.

\subsection{Integral representatives and their multiplicity}
At $p$ a normalized lift has $Z$ and each $W_i$ primitive. Thus
$x_i\in\Z_p$ and $v_p(x_i)$ equals the least valuation of the
coordinates of $\pi_i Z$. There are integers $s_p\ge0$, zero
outside the fixed bad primes, such that
$\min(v_p(x_i),v_p(x_j))\le s_p$ for $i\ne j$.
In fact the linear map with components $\pi_i,\pi_j$ is injective
over $\Q$, so a fixed rational left inverse gives the bound.
Include in $\cE$ the primes dividing these denominators,
the nonzero minors of $\Omega$ of size two or one fixed nonzero
maximal minor of $\mathsf B$. Also include the primes where
a nonzero section coefficient above is a nonunit.

We can choose $D_0$ supported on $\cE$ so that every normalized
local lift above $U$ admits an integral solution of \eqref{eq:add}.
Choose $i$ of largest valuation $k=v_p(x_i)$. Since $\pi_i$
is split surjective, $Z=\lambda b_i+p^k Z_1$ with $\lambda,Z_1$
integral. Fix a rational right inverse $\mathsf J$ of
$\mathsf B$ integral outside $\cE$. Write
$Z=\lambda b_i+p^k\mathsf B\mathsf J Z_1$. To find $w_j/D_0$ divide
the coefficients in this expression for $Z$ by $P_x/x_j$.
The valuation of $P_x/x_i$ is at most $(m-1)s_p$, and that
of any $P_x/x_j$ is at most $k+(m-1)s_p$. This bounds the
denominators independently of the lift. For an integral lift over $\Q$,
Smith normal form gives a simultaneous solution in $\Z^m$,
since it reduces solvability to divisibilities detected at the
finite primes.

We count the integral solutions modulo \eqref{eq:shear} with
$v\in\Z^2$. Write $A_x=\operatorname{diag}(x_i)\Omega$ and
\[ K_{x,p}=\{v\in\Q_p^2:A_x v\in\Z_p^m\},\qquad I_{x,p}=[K_{x,p}:\Z_p^2]. \]
For an integral lift over $\Q$ the number of orbits is
\begin{equation}\label{eq:shearindex}
 I_x=\gcd_{i<j}|x_i x_j\det(\omega_i,\omega_j)|=\prod_p I_{x,p}.
\end{equation}
Indeed the differences of solutions form the saturation
$A_x\Q^2\cap\Z^m$ of $A_x\Z^2$. By Smith normal form the index of $A_x\Z^2$ in this
saturation is the gcd of the maximal minors. Its $p$-part
is $I_{x,p}$.
At a good prime two $x_i$ are units, so $I_{x,p}=1$. At any
other prime two valuations are at most $s_p$, which bounds
$I_{x,p}$ and the precision needed to determine it.

For an integral solution above a normalized lift we have
$\gcd(x_i,w_i)\mid D_0$, since the gcd divides every coordinate
of $D_0 Z$. We impose these gcd conditions throughout the sieve.

Both corrections can be necessary at the same prime.
For $n=2$ take the three coordinate vectors followed by
$(1,1,1)^{\mathrm t}$ and $(1,3,5)^{\mathrm t}$ as columns of
$\mathsf B$. Only the last two centres coincide modulo a prime,
namely modulo $2$, and they are distinct modulo $4$. Thus
$D_0=2$ suffices, since $\mathsf B$ has an integral right inverse
and after omitting a largest valuation the others sum to at most
one at $2$ and to zero elsewhere. Take $Z=(1,z_2,z_3)^{\mathrm t}$
over $U$ with $(z_2,z_3)\equiv(1,3)\bmod4$. Such integer pairs
are Zariski dense. The valuations of the $x_i$ at $2$ are
$0,0,0,1,1$. Using the last two coordinates as parameters
on $\ker\mathsf B$ in \eqref{eq:shearindex} gives $I_{x,2}=2$.
Dividing the first equation of \eqref{eq:add} by two gives
$w_4+w_5\equiv1\bmod2$. Thus one pair has gcd two.

At the primes in $\cF$ impose normalization and the joint finite
condition $\cA_f$. Define $\mathcal J_\cF(x,w)$ to be zero on
failure and $\prod_{p\in\cF}I_{x,p}^{-1}$ on success. This
function depends only on residues modulo an integer
$N_0\ll\qlev^{O(1)}$ supported on $\cF$ and divisible by each
prime in $\cF$. Indeed \eqref{eq:add} has fixed denominator,
and on success the indices are determined to fixed precision
by \eqref{eq:shearindex}. At each $p\notin\cF$ we still
require $Z,W_1,\ldots,W_m$ to be nonzero modulo $p$ and
impose the tests of $\mathscr S_p$.

\subsection{The real average}
We now apply the horocycle estimate of Section~\ref{sec:horo}.
Write $a=h(A)$, $d_i=h(E_i)$, and set
\[ R=e^{-a/2},\qquad Y_i=e^{y_i(h)/2},\qquad X_i=e^{d_i}=R Y_i,\qquad V_i=e^{a+d_i}=Y_i/R . \]
Since $2a=\sum_i y_i(h)-z$, taking $\epsilon_*$ sufficiently
small gives $\log R\ge z/8$. The identity
\begin{equation}\label{eq:balance}
 R^4\prod_i Y_i^2=e^z
\end{equation}
will account for the normalization. We work with $z$ large.

For a parameter $K_1\ge2$ restrict to $|x_i|\ge X_i/K_1$ for
all $i$. The excluded lifts contribute
\begin{equation}\label{eq:realcut}
 O(e^{C\epsilon_*z}K_1^{-\eta})
\end{equation}
after normalization, for some $\eta>0$. For each $i$ take a
marking in the original basis with $i$ among the three initial
labels. Enlarge the half-spin weights of $h$ by fixed factors
to cover the translate. On both halves for each label the
lower bounds at the end of Section~\ref{sec:lifts} hold, so
Corollary~\ref{cor:arrays} applies to the full array. Its
exponent differs from $z$ by at most $\sum_j|y_j(h)|+O(1)$.
When the restriction fails the real factor in that moment
is $\gg K_1$ for the marking just chosen. Fixed scalar
multiples in the choice of sections only affect the constants.

For $v\in\R^2$ write
\[ \widehat x_i=x_i/X_i,\qquad \widehat w_i=(w_i+x_i\omega_i(v))/V_i . \]
The translation fixes the lift. The scaling fixes the base point
and changes $\ell$ to $\ell-h$, by the degrees of the variables.
Moreover
\begin{equation}\label{eq:scaledrow}
 (Y_i\widehat x_i,Y_i\widehat w_i)=(x_i,w_i)n_+(\omega_i(v))g_R .
\end{equation}
Let $\mathcal B$ be the set of $(\widehat x,\widehat w)$ satisfying
the real conditions on the scaled lift, including membership in
$U$ and $\ell-h\in K$, together with
\[ |\widehat x_i|\ge1/K_1\quad(1\le i\le m),\qquad (\widehat w_1/\widehat x_1,\widehat w_2/\widehat x_2)\in[0,1)^2 . \]
This set is semialgebraic of bounded complexity. It lies in
a cube of side $O(K_1^C)$. Indeed the scaled $Z,W_i$ have norms
bounded above and below, so $|\widehat x_i|\ll1$. The first
two ratios are bounded. Solving with the remaining $n+1$
columns of $\mathsf B$ in \eqref{eq:add} bounds the other ratios
by $O(K_1^m)$ since $|\prod_i\widehat x_i|\ge K_1^{-m}$.

Write $\Delta_{12}=|\det(\omega_1,\omega_2)|$. On triples
$(x,w,v)\in\Z^m\times\Z^m\times[0,1)^2$ satisfying the gcd
conditions, define the measure $\nu$ by
\begin{equation}\label{eq:unfold}
 \dd\nu=\frac{\Delta_{12}}{2^r\prod_iY_i^2}
       \mathcal J_\cF(x,w)\mathbf1_{\mathcal B}(\widehat x,\widehat w)\dd v ,
\end{equation}
using counting measure in $x,w$. For $p\notin\cF$ let $\mathscr E_p$
be the event that some vector $Z,W_1,\ldots,W_m$ vanishes
modulo $p$ or that both entries of a pair in $\mathscr S_p$
vanish modulo $p$. These tests depend only on $(x,w)$ modulo $p$.
The mass avoiding every $\mathscr E_p$ is exactly the
normalized count in \eqref{eq:central} with the real cutoffs.
In fact the sum over one $\Z^2$-orbit unfolds the integral
to $\R^2$. The first two ratios vary by
$R^2(\omega_1(v),\omega_2(v))$, so their restriction gives
volume $R^{-4}/\Delta_{12}$. The index weight cancels the
number of orbits by \eqref{eq:shearindex}, and \eqref{eq:balance}
gives the factor $e^{-z}$. Finally each point has $2^r$ lifts.

After summing over $w$, the integrand is periodic in $v$ modulo
$\Z^2$, even with any specified failures or successes. An
integral shift in \eqref{eq:shear} preserves the gcd conditions,
\eqref{eq:add} and all the tests. Thus we may use a normalized
average over $[0,N]^2$ before splitting into classes modulo $N$.
Within each class we have periodicity modulo $N\Z^2$.

\subsection{The sieve in the additive coordinates}
For $p\notin\cF$ let $\beta_p$ be the proportion of tuples
in $((\F_p^2\setminus\{0\})^m)$ failing the tests at $p$.
We claim that $\beta_p\ll p^{-2}$ uniformly in $\mathscr S$.
Indeed failure of normalization already forces two adjacent
entries to vanish, by the hyperplane products in the proof
of Lemma~\ref{lem:tests}. Those product identities hold as
polynomial identities in \eqref{eq:add}, including when
some $x_i$ vanish modulo $p$.

For fixed unit $x_i$ the vector $Z$ is uniform modulo $p$
by \eqref{eq:add}. Any two nonsingleton sections have
common zero set of codimension at least two in $Z$, by the
proof of Proposition~\ref{prop:spin}.
The probability that at least two of the $x_i$ vanish is $O(p^{-2})$.

It remains to consider the case of just one zero $x_i$,
which has probability $O(p^{-1})$. Fix all the $x_j$ and the
nonzero $w_i$. The remaining $w_j$ are uniform and independent.
Every entry except the singleton $x_i$ is a nonzero
polynomial in them. Indeed, for an index
containing $i$, precisely the monomials involving $w_i$
survive in the expansion following \eqref{eq:shear}, with
distinct monomials in the other variables and nonzero
coefficients. For an index omitting $i$ all monomials survive.
Thus the conditional probability of any further zero is
$O(p^{-1})$, proving the claim.

Define
\[ \mathcal V=2^{-r}\Delta_{12}\vol(\mathcal B) \left(\int_{\prod_{p\in\cF}\Z_p^{2m}}\mathcal J_\cF(x,w)\dd x\dd w\right) \prod_{p\notin\cF}(1-p^{-2})^m . \]
Here we integrate the conditions at $\cF$ together, since
$\cA_f$ may relate different primes. The gcd restrictions there
follow from the primitivity of $Z$. In particular
$\mathcal V\ll K_1^C$.

For squarefree $d$ prime to $N_0$ write
$\mathscr E_d=\bigcap_{p\mid d} \mathscr E_p$ as in Lemma~\ref{lem:sieve}.
We claim that for some $c_1>0$ independent of $\epsilon_*$,
\begin{equation}\label{eq:gsieve}
 \nu(\mathscr E_d)=\mathcal V\prod_{p\mid d}\beta_p+
 O\big((\qlev d K_1)^C e^{C\epsilon_* z-c_1z}\big).
\end{equation}
Take $N=N_0d$. Split each gcd among the divisors of $D_0$
and apply Corollary~\ref{cor:row} to \eqref{eq:scaledrow}
in each of at most $N^{2m}$ residue classes. The real change
of variables from $(\widehat x,\widehat w)$ multiplies volume by
$\prod_i Y_i^2$, cancelling the denominator in \eqref{eq:unfold}.
Summing the densities gives the main term by the Chinese
remainder theorem. At $p\mid d$ the proportion is
$(1-p^{-2})^m\beta_p$ in the full space of pairs. For the
error the transformed region has radius
$O(K_1^C e^{\epsilon_*z/2})$, $\prod_iY_i^{-2}\le e^{m\epsilon_*z}$
and $R\ge e^{z/8}$. This proves \eqref{eq:gsieve}.

For $P\ge2$ let $\mathcal X_P$ be the set passing the tests
at $p\le P$ outside $\cF$. Apply Lemma~\ref{lem:sieve} with
$Y=P^2$. We need \eqref{eq:gsieve} only for $d\le P^3$.
Since $\prod_{p\notin\cF}(1+\sqrt p\,\beta_p)\ll1$ and
$\sum_{p>P,\,p\notin\cF}\beta_p\ll P^{-1}$, we may extend
the product to all primes outside $\cF$. Increasing $C$
to cover the sum over $d$, we obtain
\begin{equation}\label{eq:gsmall}
 \nu(\mathcal X_P)=\mathcal V\prod_{p\notin\cF}(1-\beta_p)
 +O\big(K_1^C P^{-1}+(\qlev P K_1)^C e^{C\epsilon_*z-c_1z}\big).
\end{equation}

\subsection{Primes above the sieve limit}
We prove, uniformly in the level and in $\mathscr S$, that
\[ \nu\Big(\mathcal X_P\cap\bigcup_{\substack{p>P\\p\notin\cF}}\mathscr E_p\Big) \ll K_1^C e^{C\epsilon_*z}P^{-1}. \]
We treat common prime factors of the $x_i$ by averaging
over the two additive parameters. For the remaining tuples
we use the half-spin entries.

\smallskip
\noindent\emph{Two exceptional values.}
Fix $p>P$ outside $\cF$ and distinct indices $i,j$.
For $p\mid x_i,x_j$ we bound $\mathcal J_\cF$ by one
and use only $0<|x_k|\ll X_k$ and
$|w_k+x_k\omega_k(v)|\ll K_1^C V_k$ for all $k$, together
with the gcd conditions for $k\ne i,j$. For each such $k$
the gcd divides $D_0$, so
\eqref{eq:scaledrow} and the triangle bound of
Section~\ref{sec:uniform} give $O(K_1^C(1+Y_k^2))$ choices
uniformly in $v$.

For fixed nonzero $x_i,x_j$ the map
$v\mapsto(x_i\omega_i(v),x_j\omega_j(v))$ is a surjection
of the two-dimensional torus, hence takes Haar probability
to product Haar probability. For any $L>0$ the mean over
$u\in\R/\Z$ of the number of $w\in\Z$ with $|w+u|\le L$
is $2L$. We have $O(X_i/p)$ choices for $x_i$, and similarly
for $x_j$. Thus the mean number of choices for these two
pairs is $O(K_1^C Y_i^2Y_j^2/p^2)$, since $X_iV_i=Y_i^2$.
After division by $\prod_kY_k^2$ in \eqref{eq:unfold} the
bound is
\[ \ll \frac{K_1^C}{p^2}\prod_{k\ne i,j}(1+Y_k^{-2}) \ll \frac{K_1^C e^{m\epsilon_*z}}{p^2}. \]

\smallskip
\noindent\emph{Two adjacent entries.}
Remove these tuples for all $p>P$ outside $\cF$ at once.
Now at each prime outside $\cF$ at most one $x_i$ is a
nonunit. For $p\le P$ this follows from membership in
$\mathcal X_P$, since two nonunits force $Z=0$ modulo $p$
in \eqref{eq:add}.

We verify the hypotheses of Corollary~\ref{cor:arrays} on
the full array before imposing the remaining tests.
At infinity the bounds follow from the translate, and at
primes in $\cF$ from normalization on the support of
$\mathcal J_\cF$. Elsewhere all entries are integral
by the polynomial formulas following \eqref{eq:shear}.
For each label $i$ there is a unit singleton omitting it.
If $x_i$ is a nonunit, $w_i$ is a unit by the gcd condition,
so every triple containing $i$ is a unit. Thus both halves
contain a unit for each label. In particular $D_*\ll1$
independently of $\cF$, since at its good primes the lower
bounds in Section~\ref{sec:lifts} are one.

Each array determines the lift, hence $x,Z$, by
Section~\ref{sec:lifts}. Whenever an integral solution exists,
the solutions form $I_x$ integral translation orbits, since
the index calculation in \eqref{eq:shearindex} uses only
their differences.
At each prime outside $\cF$ two $x_i$ are units, so
$I_{x,p}=1$. Thus $\mathcal J_\cF$ cancels the multiplicity
even if some tests outside $\cF$ fail. Unfolding as in
\eqref{eq:unfold} bounds the mass per array by $2^{-r}e^{-z}$.

A failure at $p>P$ outside $\cF$ forces two adjacent entries
to vanish. Make them initial by a change of marking and
apply the unweighted estimate of Corollary~\ref{cor:arrays}.
By \eqref{eq:mark} the exponent in \eqref{eq:arraybound}
exceeds $z$ by at most $\sum_j|y_j(h)|\le m\epsilon_*z$.
Summing over the finitely many adjacent pairs gives mass
$O(e^{m\epsilon_*z}/p^2)$ for this prime. Summing both
bounds over $p>P$ proves the estimate.

\subsection{Identification of the main term}
It remains to compute the first term in \eqref{eq:gsmall}.
With the full tests the gcd conditions follow from normalization.
We integrate along \eqref{eq:shear}, writing
$(w_i/x_i)_i=D_0\mathsf J Z/P_x+\Omega v$.
For the nonzero rational number
$c_0=D_0^{n+1}\det(\mathsf J,\Omega)$ we have at every place $\lambda$
\begin{equation}\label{eq:addjac}
 \dd x\dd w=|c_0|_\lambda |P_x|_\lambda^{-n}\dd x\dd Z\dd v .
\end{equation}
The diagonal matrix with entries $x_i$ contributes one power of
$|P_x|_\lambda$, and the $n+1$ components of $Z/P_x$ account
for the other powers.

Above any normalized lift $(x,Z)$ at $p$ the parameters giving
integral $w$ form one coset of $K_{x,p}$ by local solvability.
Their volume $I_{x,p}$ cancels the index weight pointwise,
including inside the joint integral at $\cF$. At infinity
apply \eqref{eq:addjac} to the scaled variables. The restriction
on the first two ratios has volume $1/\Delta_{12}$ in the new
parameter, cancelling $\Delta_{12}$ in $\mathcal V$. The product
of the factors $|c_0|_\lambda$ is one.
By Lemma~\ref{lem:measure} in the projective model,
$|P_x|_\lambda^{-n}\dd x\dd Z$ is $\dd\Omega_\lambda$
up to the absolute value of a fixed rational scalar. Use
\eqref{eq:real} and \eqref{eq:conditional} with no fixed
sections. The $2^r$ real signs cancel $2^{-r}$ and the
finite factors give $\tau_{H_0}$ with all the prescribed
conditions.
This gives the main term
in \eqref{eq:central} with the real cutoffs on the
$\widehat x_i$. Removing them changes the integral by $O(K_1^{-1})$.
Indeed the logarithmic scales in $K$ are bounded. The
condition $|\widehat x_i|<1/K_1$ therefore places the base
point in an $O(1/K_1)$ neighborhood of $E_i$, since its
section vanishes simply on this smooth divisor. The real
density in smooth local coordinates is bounded.

Choose $P=e^{\beta z}$ with $\beta>0$ sufficiently small in
\eqref{eq:gsmall}, then $K_1=e^{\gamma z}$ with $\gamma>0$
sufficiently small in terms of $\beta$. Finally choose
$\epsilon_*>0$ sufficiently small in terms of both, including
in \eqref{eq:realcut}. All errors are then
$O(\qlev^C e^{-cz})$ for some $c>0$. This proves
Proposition~\ref{prop:central}.

\section{Translation estimates and the multiheight formula}\label{sec:transport}

We estimate the change in the counting measure when the centre
of a test moves parallel to a face. Only the distances from the
facets transverse to the direction of motion enter this estimate.
We then integrate along translates of the central ray to
prove Theorem~\ref{thm:multiheight}.

All smooth tests in this section have support in a fixed ball.
For a measure $\lambda$ and a piecewise linear path $h(u)$,
on each open segment we have
\begin{equation}\label{eq:path}
 \frac{\dd}{\dd u}\lambda_{h(u)}(\psi)
           =-\lambda_{h(u)}(\partial_{h'(u)}\psi).
\end{equation}

\subsection{Faces and tangent directions}\label{subsec:faces}
By a face we mean a nonempty face of $\C$, including $\{0\}$
and $\C$. Let $L_F$ be the linear span of a face $F$.
Write $d_F=\dim F$ and $k_F=r-d_F$. A divisor $D_I$ is
\emph{active on $F$} if $x(D_I)=0$ for every $x\in F$.
We denote the set of active divisors by $\mathcal I_F$.
It suffices to test vanishing at a single relative interior
point of $F$. The common kernel of these divisors is $L_F$.

Here is the list for a nonzero boundary point $h$.
Use the ordered signed basis of Section~\ref{subsec:order},
so $d_1=0$. Denote by $I$ the labels with $d_i=0$ and
by $k$ their number.
\begin{enumerate}
\item If $a\ne0$ or $k\le2$, the active divisors are precisely
the $E_i^R$ for $i\in I$. They are independent.
\item If $a=0$ and $k\ge3$, the active divisors correspond
to all odd subsets of $I$ in the signed labeling. Their rank
is $k+1$. The face is generated by the $v_j^\pm$ for
$j\notin I$, with signs from the marking.
\end{enumerate}
Indeed if $a<0$ we have $d_i\ge-a$ for all $i>1$, so every
nonsingleton has positive value. For $a\ge0$ use
$h(D_J^R)=(|J|-1)a/2+\sum_{i\in J} d_i$, where
$D_J^R=D_{R\Del J}$. In the second case vanishing forces
$a=0$ and $d_i=0$ on $I$, leaving the other $d_j$ independent
and nonnegative. The independent active classes in the first
case extend to a Picard basis, as do the four in the second
case for $k=3$. In particular every face of codimension at
most four has independent active divisors.

Each $D_I$ occurs alone as an active divisor, by sign changes
and the first case of the list. Hence the active divisors on
$F$ correspond bijectively to the facets containing $F$.
We call $F$ \emph{simple} if $|\mathcal I_F|=k_F$, or equivalently
if the active divisors are independent. For a nonsimple face
the list gives $k_F=k+1\ge5$ and $|\mathcal I_F|=2^{k-1}$,
with $I=[m]$ at the origin. The case $k_F=5$ gives the eight
factors of a four-label pencil.

\subsection{A path in the cone}\label{subsec:path}
To exploit the estimates in Sections~\ref{sec:planes} and
\ref{sec:central} we shorten the coefficients of
\eqref{eq:decomposition} simultaneously. Fix $A_1>1$ and for $s>0$ let
\begin{equation}\label{eq:cappath}
 h_s=\min(\lambda,A_1s)v_0+\sum_{i=1}^m\min(u_i,s)v_i .
\end{equation}
This path lies in $\C$ and ends at $h$. Its derivative on each
open segment is the sum of the $v_i$ with $u_i>s$, together
with $A_1v_0$ if $\lambda>A_1s$. We have $t(h_s)\ll s$,
and $t(h_s)\ge2s$ whenever one of the bounds is attained.

If $u_i\ge s$, we can choose a marking at $h_s$ in which $v_i$
is a pencil direction with gap $s$. Indeed $|y_i(h_s)|$ is
maximal, so we may place $i$ outside the first three labels,
even in a tie. For $v_0=v^R$ the ordered coordinates are
$a_s=\min(\lambda,A_1s)$ and $d_j(h_s)=\min(u_j,s)$.
For $v_0=h_c$ we have $t(h_s)\ge\sum_j|y_j(h_s)|$, so
$a_s\le0$ in an ordered basis and the gap is $|y_i(h_s)|/2$.
Any necessary negative sign in that basis can be assigned to
a different label of least absolute value. In both cases the
claim follows from \eqref{eq:ugap}.

\begin{lemma}\label{lem:path}
For $A_1$ sufficiently large, $h\in\C$ and $s\ge1$,
\[ |\mu_h(\varphi)-\mu_{h_s}(\varphi)|\ll\qlev^C e^{-cs}\|\varphi\|_{C^2}. \]
\end{lemma}
\begin{proof}
By \eqref{eq:path} it suffices to bound the derivative at $s$
by the right side and integrate to infinity. On a nonconstant
segment $t(h_s)\asymp s$. For each moving pencil the estimate
therefore follows from \eqref{eq:dir}.

Suppose $\lambda>A_1s$. For $v_0=v^R$ we have
$a_s=A_1s\ge A_0\max_i d_i(h_s)$ if $A_1\ge A_0$, so
Proposition~\ref{prop:spin} applies. For $v_0=h_c$ we have
$\max_i|y_i(h_s)|\le2s$ and $t(h_s)\ge4A_1s$.
Choose $2A_1\epsilon_*\ge1$ and use Proposition~\ref{prop:central}.

More precisely, for a smooth test $\psi$ at any centre $x$
in the region of that proposition, approximate
$e^{-t(y)}\psi(y)$ by constants on boxes of side
$e^{-\lambda' t(x)}$ in the reference basis. The error in the
integral is $O(e^{-\lambda't(x)}\|\psi\|_{C^1})$ by
Proposition~\ref{prop:uniform}. There are $O(e^{r\lambda't(x)})$
boxes, so for small fixed $\lambda'>0$ we obtain
\[ \mu_x(\psi)=\tau_{H_0}(\cA)\int_V\psi(y)\dd y+O(\qlev^C e^{-ct(x)}\|\psi\|_{C^1}). \]
Apply this with $x=h_s$ and $\psi=\partial_{h_c}\varphi$,
whose integral vanishes. This proves the last derivative
estimate and hence the lemma.
\end{proof}

\subsection{A uniform directional estimate}
We now allow the H\"older shifts $\chi_v$ of
Section~\ref{subsec:harmonic}. Let $\mu_*$ be the measure
\eqref{eq:mu} with $\ell_*$ in place of $\ell$, including
in the weight. For a fixed nonzero direction $v\in V$ the next estimate
involves only the facets transverse to $v$. Write
$d_v(h)=\min_{D_I:\, v(D_I)\ne0}h(D_I)$.

\begin{proposition}\label{prop:tangent}
For $h\in\C$ we have
\begin{equation}\label{eq:tangent}
 |(\mu_*)_h(\partial_v\psi)|\ll
 \min\{1,\qlev^C e^{-c d_v(h)}\}\|\psi\|_{C^2}.
\end{equation}
The constants may depend on $v$.
\end{proposition}
\begin{proof}
First take the reference metrics. Write $d=d_v(h)$ and
choose $s=\theta d$ with $\theta>0$ small enough that
$h_s(D_I)<d$ for every $I$ when $d>0$. This is possible since
$t(h_s)\ll s$ and the slice $t=1$ is compact. For $s<1$
the uniform mass bound suffices. Otherwise apply
Lemma~\ref{lem:path} to $\partial_v\psi$. It remains to bound
$\mu_{h_s}(\partial_v\psi)$ by $O(\qlev^C e^{-cs}\|\psi\|_{C^3})$.

If $v(D)\ne0$ for a half-spin divisor $D$, then
$h(D)\ge d>h_s(D)$. Hence some coefficient shortened in
\eqref{eq:cappath} multiplies a direction positive on $D$.
Its value on $D$ is an integer by \eqref{eq:spin}, and its
coefficient at $h_s$ is at least $s$. Thus $h_s(D)\ge s$
whenever $v(D)\ne0$, and $t(h_s)\asymp s$.

If $u_4\ge s$, all $n$ pencils in the ordered marking have
gap $s$. Apply \eqref{eq:allfree} to $\partial_v\psi$.
Let $\mathcal J=\{C_a:v(C_a)=0\}$. In \eqref{eq:VC} we may
replace $\mathcal H_C$ by $\mathcal H_{\mathcal J}$ times
Lebesgue measure in the other coordinates. Indeed, for each
$C_a\notin\mathcal J$ we have $h_s(C_a)\ge s$, and the free
$b_j$ range over bounded intervals on the support. Thus
Lemma~\ref{lem:harmonic} gives the required error when
$\mathcal J\ne C$. The resulting measure is invariant under
translation by $v$, so its integral of $\partial_v\psi$ is zero.

Suppose $u_4<s$. Let $I=\{i:u_i\le s\}$, so $|I|\ge4$.
If $v_0=h_c$ and $\lambda>A_1s$, use the central estimate
in the proof of Lemma~\ref{lem:path}. Otherwise choose an
even sign change $R$ agreeing with the pencil signs outside
$I$, keeping the original $R$ when $v_0=v^R$.
For $i\in I$ the coefficients shortened in \eqref{eq:cappath}
do not affect $E_i^R$. Hence $h(E_i^R)=h_s(E_i^R)<d$ and
$v(E_i^R)=0$. If $\lambda\le A_1s$, the same argument applies
to $A^R+\sum_{i\in J}E_i^R$ for any triple $J\subset I$,
so $v(A^R)=0$ as well.

In the basis dual to $A^R,E_i^R$ only the directions whose
coefficients were shortened can therefore occur in $v$.
Apply \eqref{eq:dir} to these pencils and
Proposition~\ref{prop:spin} to $v^R$ when it occurs.
The coefficients of $v$ are bounded since there are only
finitely many such bases.

For the H\"older shifts fix $L\ge2$. Partition the real graph
in bounded affine charts into semialgebraic pieces of bounded
complexity and diameter $O(L^{-1})$. At each prime supporting
a shift take graph residue classes of precision
$\lceil\log L/\log p\rceil$. Their diameters in local coordinates
are $O(L^{-1})$, since on the compact graph we can use finitely
many regular chart inverses with denominators bounded away from
zero. This gives $O(L^{O(1)})$ pieces at level $\ll\qlev L^{O(1)}$.
All supporting primes of the shifts belong to $\cE$, so
this refinement leaves the tests outside $\cF$ unchanged.

On each piece replace $\chi$ by a constant vector to accuracy
$O(L^{-\eta})$ for some $0<\eta\le1$. Smooth $\psi$ at scale
$L^{-1}$ with a compactly supported approximate identity.
The $C^1$ error is $O(L^{-1}\|\psi\|_{C^2})$ and the smoothed
test has $C^3$ norm $O(L\|\psi\|_{C^2})$. By the uniform mass
bound these changes in $e^{-t(\chi)}(\partial_v\psi)(\cdot+\chi)$
cost $O(L^{-\eta}\|\psi\|_{C^2})$ in total. Applying the
reference estimate on each piece gives
\[ |(\mu_*)_h(\partial_v\psi)|\ll\left(L^{-\eta}+\qlev^C L^{C'}e^{-cd}\right)\|\psi\|_{C^2}. \]
Take $L=\max(2,e^{\epsilon d})$ for sufficiently small
$\epsilon>0$. The uniform mass bound gives the other entry
of the minimum in \eqref{eq:tangent}.
\end{proof}

\subsection{The interior estimate and Theorem B}\label{subsec:interior}
Along $h+u h_c$ all the values on $D_I$ increase at the same
rate. In particular $d_{h_c}(h+u h_c)=\Delta(h)+u$.
We can therefore integrate the directional estimate up to
the limit on the central ray.

\begin{proposition}\label{prop:interior}
There are $c,C>0$ such that for $h\in\C$,
\begin{equation}\label{eq:interior}
 (\mu_*)_h(\psi)=\tau_*(\cA)\int_V\psi(x)\dd x
  +O\left(\min(1,\qlev^C e^{-c\Delta(h)})\|\psi\|_{C^2}\right).
\end{equation}
\end{proposition}

\begin{proof}
Integrating \eqref{eq:path} with the bound \eqref{eq:tangent} gives
\[ \left|(\mu_*)_h(\psi)-\lim_{u\to\infty}(\mu_*)_{h+u h_c}(\psi)\right| \ll \qlev^C e^{-c\Delta(h)}\|\psi\|_{C^2}. \]
For the reference metrics the limit is
$\tau_{H_0}(\cA)\int_V\psi$ by Proposition~\ref{prop:central},
since the $y_i$ stay fixed. We pass from boxes to smooth tests
as in the proof of Lemma~\ref{lem:path}. For the shifts first use the
partition in the proof of Proposition~\ref{prop:tangent}
at fixed $L$. On each piece translation preserves the integral
of $\psi$ and the weight is multiplied by $e^{-t(\chi)}$
with the constant shift on that piece. Letting $L\to\infty$
gives $\tau_*(\cA)\int_V\psi$ by the uniform mass bound.
The same bound proves the estimate with $1$ in the minimum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multiheight}]
For H\"older metrics and a bounded semialgebraic $K\subset V$,
we apply \eqref{eq:interior} to smooth upper and lower bounds
for $e^{t(x)}\mathbf1_K(x)$.
This weight cancels the factor $e^{-t(\ell_*)}$ in
$\mu_*$ up to $e^{-t(h)}$. Enlarge and contract $K$ by
$2\epsilon$, convolve the two indicators with a nonnegative
smooth kernel of mass one and radius $\epsilon$, then multiply
by $e^{t(x)}$. The tests have $C^2$ norm $O(\epsilon^{-2})$
and their difference is supported within $3\epsilon$ of
$\partial K$. Its integral is $O(\epsilon^\theta)$ for some
$\theta>0$ by the boundary estimate following
Lemma~\ref{lem:sublevel}. Take
$\epsilon=e^{-\lambda\Delta(h)}$ for small fixed $\lambda>0$.
The error after division by $e^{t(h)}$ is
$O(\qlev^C e^{-c\Delta(h)})$ and is also $O(1)$ by the
uniform mass bound. Taking the geometric mean of these
bounds with weight $\min(1,\eta/C)$ on the first gives the
quantitative estimate.

To estimate the error relative to the main term, we first
bound the mass of a nonempty congruence condition $E$ from
below. We may include in $E$ the coprimality conditions of
Section~\ref{sec:planes} outside $\cF$. For every $\epsilon>0$,
\begin{equation}\label{eq:classmass}
 \tau_{H_*}(E)\asymp\tau_{H_0}(E)\gg_\epsilon\qlev^{-n-\epsilon}.
\end{equation}
The first comparison follows from the bounded metric ratios.
For the second, choose one admissible tuple of residue classes.
Let $p^e\parallel\qlev$. At good reduction each graph class
has $\tau_{p,0}$-mass $p^{-ne}$ by smoothness. Its probability
is at least $p^{-ne-\epsilon}$ for all sufficiently large $p$
by \eqref{eq:mass}. At each of the finitely many remaining
primes the probability is $\gg p^{-ne}$. Indeed, cover
$X(\Q_p)$ by finitely many compact coordinate balls on which
the graph coordinates in affine charts are Lipschitz and
the density is bounded below. Each nonempty class contains
a ball of radius $p^{-e-O(1)}$. By Lemma~\ref{lem:localmoment}
the product of the allowed proportions outside $\cF$ is
bounded below uniformly. Multiplication proves \eqref{eq:classmass}.

If $K$ and $\cA_\infty$ have positive measure, the main term
is a fixed positive multiple of $\tau_{H_*}(E)$. Using
$\eta/2$ in both estimates, we obtain a relative error
$O_\eta(\qlev^{n+\eta}e^{-\delta_\eta\Delta(h)})$ for some
$\delta_\eta>0$ in the H\"older case.

We now treat continuous metrics. For every fixed continuous
function $\Phi$ of compact support on $V\times X(\A_\Q)$ we claim
\begin{equation}\label{eq:jointref}
 \sum_{P\in U(\Q)\cap E}e^{-t(\ell(P))}
       \Phi(\ell(P)-h,P)
  =\int_E\int_V\Phi(x,P)\dd x\dd\tau_{H_0}(P)+o(\tau_{H_0}(E))
\end{equation}
uniformly for $\qlev\le e^{\kappa\Delta(h)}$ with $\kappa>0$
independent of $\Phi$.

First take the product of a smooth test in the unit ball of
$V$, the indicator of a box in a real chart of the graph
and the indicator of a fixed congruence condition of level $q'$.
In \eqref{eq:interior} use the reference metrics and level
at most $q'\qlev$. At each new prime dividing $q'$ the
coprimality tests are conditions modulo $p$ by
Lemma~\ref{lem:frames}. At infinity choose a coordinate of
largest absolute value in each projective factor, breaking
ties by index. Subdividing these bounded charts into boxes
gives sets of uniformly bounded semialgebraic complexity.
Thus $c,C$ in \eqref{eq:interior} are independent of the
subdivision. Fix $0<\kappa<c/(C+n+1)$. Taking $\epsilon=1$
in \eqref{eq:classmass} gives
$(q'\qlev)^C e^{-c\Delta(h)}=o(\tau_{H_0}(E))$ for every
fixed $q'$. Translating the unit ball by a fixed vector changes
$\Delta(h)$ by $O(1)$, so the estimate still holds.

The real partitions and graph congruences can be made
arbitrarily fine. With a smooth partition of unity on $V$
we can therefore approximate $\Phi$ uniformly by finite sums
of these products supported in a common compact set.
Apply the product case with a fixed smooth function on $V$
majorizing the indicator of the projected support and no
further local restrictions. Both measures give this support
mass $O(\tau_{H_0}(E))$, so the approximation proves
\eqref{eq:jointref}.

Apply \eqref{eq:jointref} to $e^{t(x)}\Phi(x+\chi(P),P)$.
The shift $\chi$ is bounded and continuous. Each point now
has weight $e^{-t(h)}$, and the substitution $y=x+\chi(P)$
gives the measure $e^{t(y)}\dd y\dd\tau_{H_*}(P)$ on $V\times E$.
Bound the indicator of $K\times\mathcal D$ above and below
by continuous functions of compact support whose integrals
for the unrestricted product measure differ by at most
$\epsilon$. This is possible by the boundary hypotheses.
Restriction to $V\times E$ only decreases the difference,
giving \eqref{eq:ray}. For a real condition we may choose
both bounds independent of the finite places. The difference
then scales by $\tau_{H_*}(E)/\tau_{H_*}(X(\A_\Q))$, which
gives the relative estimate.
\end{proof}

We finish by explaining why the level in a relative
asymptotic must depend on $\Delta(h)$. Choose $D=D_I$ with
$h(D)=\Delta(h)$ and a rational point on $D$, which exists
since $D$ is birational to $\PP^{n-1}$. Take its graph class
modulo $\qlev$. This class has positive measure. For any
$P\in U(\Q)$ in the class, let $x_D$ be the nonzero integer
value of $s_D$ on an integral lift. If $p^e\parallel\qlev$,
Lemma~\ref{lem:frames} gives $v_p(x_D)\ge e-c_p$.
Thus $\qlev\le |x_D|\prod_p p^{c_p}$. On the other hand,
if $\ell_*(P)-h\in K$, then \eqref{eq:normreal} and boundedness
of $\chi$ give $|x_D|\ll_K e^{\Delta(h)}$. The constants
are uniform over the finitely many $D_I$, proving the claim
in the introduction.

\section{Limits along faces and the height zeta function}\label{sec:faces}

We return to H\"older shifts $\chi_v$ and the local conditions
of Section~\ref{sec:planes}. Along a proper face $F$ the heights of the active divisors
need not tend to infinity. Translates converge to the product
of Lebesgue measure along $L_F$ and a measure on $V/L_F$.
To separate the contributions of these limits to the height
zeta function we use orthogonal projections
as in the local Euler--Maclaurin formula of Berline and
Vergne~\cite[Proposition~12]{BV}.

\subsection{Limits of translates}
Write $\Lambda=\operatorname{Hom}(\Pic X,\Z)$. Give $V$ the
inner product with squared norm
$t^2+\sum_i y_i^2$.
In every rational subspace use Lebesgue measure normalized by
its intersection with $\Lambda$, and on a quotient use the image
lattice. We identify $V/L_F$ with $N_F=L_F^\perp$ by orthogonal
projection $\pi_F$. Write $\dd l_F$ for Lebesgue measure on
$L_F$. In these conventions $\dd h$ is the product of
$\dd l_F$ and the quotient measure on $N_F$.
For $F\subseteq G$ write $G/F=\pi_F(G)$. We use $\dd l_{G/F}$
for Lebesgue measure on $L_G\cap N_F$ with the quotient lattice
from $L_G$, and $\lambda_{G/F}$ for its restriction to $G/F$.
For $F\subseteq H\subseteq G$ we have
$\dd l_{G/F}=\dd l_{H/F}\otimes\dd l_{G/H}$ in the orthogonal
splitting. Indeed a lattice basis in $L_F$ extends first to
one in $L_H$ and then to one in $L_G$. We use
unit mass in dimension zero.

The active divisors on $F$ describe every quotient cone above it.
\begin{equation}\label{eq:conequot}
 G/F=\{x\in L_G\cap N_F:x(D)\ge0\ \text{for all } D\in\mathcal I_F\}.
\end{equation}
Indeed, adding a sufficiently large multiple of a relative
interior vector of $F$ enforces all the other inequalities
without leaving $L_G$. Since $\C\cap L_G=G$, this proves
the reverse inclusion. In particular the faces of $\C/F$
are the $G/F$ with $G\supseteq F$. For $F\subsetneq H$ set
\[ d_{F,H}(x)=\min_{D\in\mathcal I_F\setminus\mathcal I_H}x(D)\qquad(x\in N_F). \]
This minimum is positive on the relative interior of $H/F$.

\begin{proposition}\label{prop:limit}
For $w$ in the relative interior of a face $F$, the measures
$(\mu_*)_{u w}$ converge on continuous compactly supported
tests as $u\to+\infty$ to a measure $\mu_F$ independent of $w$.
We have
\[ \mu_F=\dd l_F\otimes\bar\mu_F,\qquad \mu_{\{0\}}=\mu_*,\qquad \bar\mu_{\C}=\tau_*(\cA). \]
The measure $\bar\mu_F$ on $N_F$ is supported in a fixed
translate of $\C/F$ and has bounded mass on unit balls,
uniformly in the level. If $F\subsetneq H$ and $x\in N_F$,
then for smooth $\psi$ supported in a fixed ball in $N_F$,
\begin{equation}\label{eq:largerlimit}
 \left|(\bar\mu_F-\dd l_{H/F}\otimes\bar\mu_H)_x(\psi)\right|
 \ll\min\{1,\qlev^C e^{-c d_{F,H}(x)}\}\|\psi\|_{C^2}.
\end{equation}
\end{proposition}

\begin{proof}
The mass of $\mu_*$ on translates of a fixed ball is bounded
by Proposition~\ref{prop:uniform}, and its support lies in
$\C-C_6 h_c$ for some $C_6>0$. Thus \eqref{eq:tangent} holds
for any centre in $V$. If the test meets the support, increase
the centre by a bounded multiple of $h_c$ to enter $\C$ and
translate its argument by the same multiple of $h_c$.

For nonzero $w\in\C$ and any $x\in V$, integrating
\eqref{eq:tangent} along $x+u w$ gives existence of the
following limit and the estimate
\begin{equation}\label{eq:take}
 \left|(\mu_*)_x(\psi)-\lim_{u\to\infty}(\mu_*)_{x+u w}(\psi)\right|
        \ll \qlev^C e^{-c d_w(x)}\|\psi\|_{C^2}.
\end{equation}
Indeed $d_w(x+u w)\ge d_w(x)+u\min_{w(D_I)>0}w(D_I)$.
Local boundedness extends convergence to continuous compactly
supported tests and gives a positive limit measure. For two
directions $w,w'$ in the relative interior of $F$, compare
$x+u w$ and $x+u w'$ with $x+u w+u w'$. The same divisors
are positive on $w,w'$, so integrating \eqref{eq:tangent}
on both segments gives errors tending to zero. This proves
independence. The assertion at the origin is immediate.

If $v\in L_F$ is nonzero, all divisors nonzero on $v$ are
positive on $w$. Letting $u\to\infty$ in \eqref{eq:tangent}
at $u w$ proves translation invariance of $\mu_F$ along $L_F$.
Uniqueness of Haar measure gives the product decomposition.
The support assertion follows from \eqref{eq:conequot}, since
translation along $F$ leaves the active inequalities unchanged.
The mass bound passes to the limit, and
Proposition~\ref{prop:interior} identifies the limit for $\C$.

Finally fix $w_F,w_H$ in the respective relative interiors
and apply \eqref{eq:take} with direction $w_H$ and centre
$x+u w_F$. Use the product of $\psi$ with a smooth compactly
supported function of integral one on $L_F$. The limit along
$w_H$ is invariant under $L_H$, so its value is independent
of $u$. As $u\to\infty$ we have
$d_{w_H}(x+u w_F)\to d_{F,H}(x)$, since among the divisors positive on $w_H$ only those active
on $F$ keep a fixed value. The product decompositions now give
\eqref{eq:largerlimit}, using the mass bound for the first
entry of the minimum.
\end{proof}

In particular, for fixed local conditions of positive
measure and every proper face $F$,
\begin{equation}\label{eq:massgrowth}
 \bar\mu_F(\{x\in N_F:\|x\|\le R\})\asymp R^{k_F}
                  \qquad(R\to\infty).
\end{equation}
The upper bound follows by covering with unit balls. For the
lower bound dilate by $R$ a ball with closure in the interior
of $\C/F$ and in the unit ball. It contains $\gg R^{k_F}$
disjoint unit balls whose centres satisfy $d_{F,\C}(x)\gg R$.
Each has mass bounded below by \eqref{eq:largerlimit} with
$H=\C$, applied to a fixed nonnegative smooth function of
positive integral supported in the unit ball.

\subsection{Subtracting the larger faces}
For a facet the quotient cone is a half-line. Far along that
half-line the limiting measure approaches Lebesgue measure
times $\tau_*(\cA)$. We subtract this multiple of Lebesgue
measure on the half-line. In higher codimension we must also
subtract the contributions of the intermediate faces. For a
general height the exponential weight below determines which
faces enter the subtraction.

Fix a real form $\beta$ nonnegative on $\C$, and let
$F_\beta=\C\cap\ker\beta$. For $F\subseteq F_\beta$ view
$\beta$ as a form on $N_F$. Starting with $F_\beta$ and
working in decreasing order of dimension, define signed
measures on $N_F$ by
\begin{equation}\label{eq:subtract}
 R_F^\beta=e^{-\beta}\bar\mu_F
   -\sum_{F\subsetneq G\subseteq F_\beta}
     \lambda_{G/F}\otimes R_G^\beta .
\end{equation}
We use $e^{-\beta}$ for the function $x\mapsto e^{-\beta(x)}$.
The product is in the orthogonal splitting
$N_F=(L_G\cap N_F)\oplus N_G$. All the measures $R_F^\beta$
have bounded total variation on translates of a fixed ball.
This follows by induction, since on the support of $\bar\mu_F$
the factor $e^{-\beta}$ is bounded. The next lemma gives exponential decay against smooth tests.

\begin{lemma}\label{lem:subtraction}
For $x\in N_F$ and smooth $\psi$ supported in a fixed ball
in $N_F$ we have
\begin{equation}\label{eq:subtraction}
 |(R_F^\beta)_x(\psi)|\ll
    \min\{1,\qlev^C e^{-c\|x\|}\}\|\psi\|_{C^2}.
\end{equation}
\end{lemma}

\begin{proof}
Use descending induction on $\dim F$. The case $N_F=0$ is
immediate. Fix a unit vector $y\in N_F$. We prove the estimate
for $x/\|x\|$ close to $y$ and $\|x\|$ large. A finite cover
and the local variation bound then suffice.

Consider first a term with $y\notin G/F$ in the sum in
\eqref{eq:subtract}. If $\pi_G y\ne0$, then
$\|\pi_G x\|\gg\|x\|$. For each value of the first variable
in $L_G\cap N_F$ apply induction in $N_G$ at $\pi_G x$.
The first variable ranges over a set of bounded volume, and
the test on each slice has $C^2$ norm at most a constant times
$\|\psi\|_{C^2}$. If $\pi_G y=0$, the projection of the
translated support onto $L_G\cap N_F$ misses the closed cone
$G/F$, so the term vanishes.

If $y\notin\C/F$, the first term in \eqref{eq:subtract} also
vanishes by the support assertion. If $y\in\C/F$ and
$\beta(y)>0$, this term is exponentially small and none of
the cones $G/F$ in the sum contains $y$.

In the remaining case $y$ lies in the relative interior of
$H/F$ for a unique $F\subsetneq H\subseteq F_\beta$. We
have $d_{F,H}(x)\gg\|x\|$. By \eqref{eq:largerlimit}, on the
translated test we may replace $e^{-\beta}\bar\mu_F$ by
$\dd l_{H/F}\otimes e^{-\beta}\bar\mu_H$ with the required
error. Indeed $\beta$ vanishes on $L_H$. If either measure
meets the test, then $\beta(x)$ is bounded below by the
support assertion, so the weight and its first two derivatives
are bounded on the translated support.

It remains to sum over $G\supseteq H$. For a point $x'$ of
the translated support the projections satisfy
\begin{equation}\label{eq:indicator}
 \mathbf1_{G/F}\big((\mathrm{id}-\pi_G)x'\big)
   =\mathbf1_{G/H}\big((\pi_H-\pi_G)x'\big).
\end{equation}
In fact $(\mathrm{id}-\pi_G)y=y$. The inequalities in \eqref{eq:conequot}
from $\mathcal I_F\setminus\mathcal I_H$ are strict at $y$,
hence strict on the entire projected support for large $\|x\|$.
Those from $\mathcal I_H$ vanish on $L_H$, so their values
on the two arguments agree, including equality at zero.

By \eqref{eq:indicator} and the quotient normalizations, the
remaining terms in the sum agree on this support with
\[ \dd l_{H/F}\otimes\left(R_H^\beta+\sum_{H\subsetneq G\subseteq F_\beta}\lambda_{G/H}\otimes R_G^\beta\right)=\dd l_{H/F}\otimes e^{-\beta}\bar\mu_H . \]
The equality is \eqref{eq:subtract} for $H$. This gives the
required cancellation.
\end{proof}

\subsection{Laplace transforms}
We use $\langle\xi,x\rangle=x(\xi)$ for the pairing of a
complexified divisor class with $x\in V$. Write
$\C^\vee\subseteq V^*$ for the dual of $\C$. For a face $F$
and $\Re\xi$ positive on $F\setminus\{0\}$ let
\[ I_F(\xi)=\int_F e^{-\langle\xi,x\rangle}\dd l_F(x). \]
This is a rational function homogeneous of degree $-\dim F$,
as we see by subdividing $F$ into simplicial cones.
We take $I_{\{0\}}=1$ and use the same conventions for
quotient cones. In particular
$I_\C(t)=m!\alpha(X)$ by Section~\ref{sec:geometry}.

For $F\subseteq F_\beta$ define
\begin{equation}\label{eq:RF}
 H_F^\beta(\xi)=\int_{N_F}e^{-\langle\xi,x\rangle}\dd R_F^\beta(x),
\end{equation}
where the integral is defined by a smooth partition of unity
on translates of a fixed ball with bounded overlap and uniformly
bounded derivatives. Index the pieces $\phi_b$ by a lattice
of centres $b\in N_F$. By the local variation bound and
\eqref{eq:subtraction},
\[ \left|\int_{N_F}\phi_b(x)e^{-\langle\xi,x\rangle}\dd R_F^\beta(x)\right| \ll e^{\|\Re\xi\|(\|b\|+O(1))}\min\{1,\qlev^C(1+\|\xi\|)^2 e^{-c\|b\|}\}. \]
Here we use the dual norm on real forms. For any
$\epsilon>0$ bound the minimum by a sufficiently small positive
power of its second entry. This gives normal convergence and
holomorphy in a tube $\|\Re\xi\|<c_\epsilon$, with
\begin{equation}\label{eq:vertical}
 |H_F^\beta(\xi)|\ll_\epsilon
           \big(\qlev(1+\|\xi\|)\big)^\epsilon .
\end{equation}
When $\Re\xi=0$, splitting at a sufficiently large multiple
of $\log(2\qlev(1+\|\xi\|))$ gives the sharper bound
$O((\log(2\qlev(1+\|\xi\|)))^{\dim N_F})$.
Products of two partitions show independence of the partition.
The same estimates hold after multiplication of the integrand
by smooth cutoffs with uniformly bounded derivatives through
order two. In particular we can compute \eqref{eq:RF} by
compactly supported cutoffs equal to one on expanding balls.

Let $D$ be a big real divisor class, that is, in the interior
of $\C^\vee$. Suppose that $\beta=aD-t$ for some $a>0$ and
$F_\beta\ne\{0\}$. The height of $D$ is $H_D=\exp(\ell_*(D))$.
For $\Re s>a$ the series defining $Z_D(s;\cA)$ in Theorem~\ref{thm:big}
converges absolutely, since $\Re(s)D-t\in\operatorname{int}\C^\vee$
and the mass of $\mu_*$ on unit balls is bounded.

\begin{proposition}\label{prop:polar}
There is a $\delta>0$ such that in the strip $|\Re u|<\delta$
we have the meromorphic continuation
\begin{equation}\label{eq:polar}
 Z_D(a+u;\cA)=
 \sum_{F\subseteq F_\beta}
      \frac{I_F(D)}{u^{\dim F}}H_F^\beta(uD).
\end{equation}
In particular the possible pole at $a$ has order at most $\dim F_\beta$.
\end{proposition}
\begin{proof}
For $0<\Re u<\delta$ the series is the Laplace transform
of $e^{-\beta}\mu_*$ at $uD$. Use \eqref{eq:subtract} for
$F=\{0\}$ with the term $R_{\{0\}}^\beta$ moved to the right.
To justify the transforms of the signed measures, insert a
smooth cutoff on $V$ tending to one on expanding balls as
above. In each term, first integrate on $N_F$. For each $x\in F$ the cutoff
restricted to $x+N_F$ has the same uniform derivative bounds.
The inner integral therefore tends to $H_F^\beta(uD)$ and is
bounded independently of $x$ by the estimate giving
\eqref{eq:vertical}. We may pass to the limit on $F$ by
dominated convergence, since $e^{-\Re u\langle D,x\rangle}$
is integrable there. The integral on $F$
gives $u^{-\dim F} I_F(D)$, first for positive $u$ by scaling,
then for $\Re u>0$ by holomorphy. The bounds for \eqref{eq:RF}
prove the continuation.
\end{proof}

\subsection{Several complex variables}
For $\Re\xi\in\operatorname{int}\C^\vee$ let
$\mathcal Z(\xi)=\int_V e^{-\langle\xi,x\rangle}\dd\mu_*(x)$.
The proof of Proposition~\ref{prop:polar} with $uD$ replaced
by $\xi$ gives the local expansion
\[ \mathcal Z(\beta+\xi)=\sum_{F\subseteq F_\beta} I_F(\xi)H_F^\beta(\xi). \]
The width of the tube in this argument may depend on $\beta$.
To obtain a common domain along the whole dual cone we use
the differentiation argument in~\cite[proof of Theorem~7.1]{Frame}.
The vectors in $\mathscr R$ from Section~\ref{subsec:order}
are precisely the generators of the extreme rays, one per ray.
Indeed the one-dimensional faces in the list of
Section~\ref{subsec:faces} have either $k=m$ and $a>0$,
or $k=m-1$ and $a=0$.

\begin{corollary}\label{cor:many}
There exists
$\epsilon>0$ such that $\mathcal Z(\xi)\prod_{v\in\mathscr R}\langle\xi,v\rangle$
extends holomorphically to $\Re\xi+\epsilon t\in
\operatorname{int}\C^\vee$, with polynomial growth in the
imaginary directions over compact subsets of the real domain.
\end{corollary}
\begin{proof}
Choose a smooth compactly supported test $\phi$ of integral one
on $V$. Set $\phi_\xi(x)=e^{-\langle\xi,x\rangle}\phi(x)$ and
$\mathscr D=\prod_{v\in\mathscr R}\partial_v$.
In the initial domain the product in the assertion is
\[ (-1)^{|\mathscr R|}\int_V e^{-\langle\xi,h\rangle} (\mu_*)_h(\mathscr D\phi_\xi)\dd h. \]
Indeed change variables to $x-h$ in the inner integration
in $h$ and integrate by parts. For $h\in\C$ we can write
\eqref{eq:decomposition} using only vectors in $\mathscr R$, since
$h_c=v_1^++v_1^-$. Some coefficient is $\gg t(h)$.
For its vector $v$, every divisor with $v(D_I)\ne0$ has
$h(D_I)\gg t(h)$ by nonnegativity. After taking the other
derivatives, apply \eqref{eq:tangent} in this direction.
As $\mathscr R$ is finite, the inner integral is
$O(\qlev^C(1+\|\xi\|)^M e^{-c t(h)})$ for some $M>0$ and
bounded $\Re\xi$. The same holds on the fixed translate of
$\C$ containing the support in $h$, by a bounded change of
centre. This gives normal convergence for $\epsilon<c$.
\end{proof}

\section{From poles to counting polynomials}\label{sec:count}

\subsection{The counting polynomial}
For a big class $D$ define
\[ a_D=\max_{x\in\C\setminus\{0\}}\frac{t(x)}{x(D)},\qquad \beta_D=a_D D-t,\qquad b_D=\dim F_{\beta_D}. \]
The maximum is attained on the compact slice $t=1$.
Duality of faces gives the definitions of $a_D$ and $b_D$
in the introduction. We can realize any H\"older height
$H_D$ as $\exp(\ell_*(D))$. For the shift $\chi_v$, multiply
the logarithm of the local ratio of $H_D$ to the reference
height by a fixed vector taking value one on $D$.

Write $a=a_D$, $b=b_D$ and $\beta=\beta_D$. We define
\begin{equation}\label{eq:residue}
 P_D(T;\cA)=\operatorname*{Res}_{u=0}
           Z_D(a+u;\cA)\frac{e^{uT}}{a+u}.
\end{equation}
By \eqref{eq:polar} this polynomial has degree at most $b-1$.
Only $F_\beta$ can contribute to the coefficient of $T^{b-1}$,
which by \eqref{eq:subtract} is
\begin{equation}\label{eq:leading}
 \frac{I_{F_\beta}(D)}{a(b-1)!}
             \int_{N_{F_\beta}}e^{-\langle\beta,x\rangle}
                          \dd\bar\mu_{F_\beta}(x).
\end{equation}
The integral is finite by Proposition~\ref{prop:limit}, since
$\beta$ is positive on $(\C/F_\beta)\setminus\{0\}$. For
$D=-K_X$ we have $F_\beta=\C$ and \eqref{eq:leading} equals
$\alpha(X)\tau_H(\cA)$.

If $\tau_*(\cA)>0$, then $\bar\mu_{F_\beta}$ is nonzero by
\eqref{eq:massgrowth} for $F_\beta\ne\C$ and by
Proposition~\ref{prop:limit} otherwise. Since the integrand
is positive, the pole has order $b$.

\subsection{A uniform Tauberian lemma}
For the Tauberian theorem at a fixed level see
\cite[Theorem~A.1]{CLT}. We give the argument with uniform
bounds on both the error and the coefficients. Allowing $a=0$
also covers measures whose cumulative mass grows polynomially.

\begin{lemma}\label{lem:mellin}
Let $\lambda$ range over a family of positive measures on $\R$
with support bounded below, indexed by local conditions of level
$\qlev$. Suppose every $\lambda$ is dominated by the unrestricted
member at level one. Fix $a\ge0$, an integer $d\ge0$ and
$\sigma>0$, independently of the level.
Suppose the Laplace transform $Z(s)=\int e^{-sx}\dd\lambda(x)$
converges for $\Re s>a$ and $Z(s)/s$ extends meromorphically to
$|\Re s-a|\le 2\sigma$. Assume its only
possible pole there is at $a$, of order at most $d+1$, and that
$Z(s)/s\ll\qlev^C(1+|s|)^M$ in the strip outside $|s-a|<\sigma$,
for fixed $C,M\ge1$. Define
\[ P(T)=\operatorname*{Res}_{s=a}\frac{Z(s)}s e^{(s-a)T}. \]
Then for any $\eta>0$ there exists $\delta_\eta>0$ such that
for $T\ge1$,
\begin{equation}\label{eq:sharp}
 \lambda((-\infty,T])=e^{aT}\big(P(T)+O_\eta(\qlev^\eta e^{-\delta_\eta T})\big).
\end{equation}
Moreover, with brackets denoting extraction of a coefficient,
\begin{equation}\label{eq:interpolate}
 [T^{d-i}]P(T)\ll(\log(2\qlev))^i\qquad(0\le i\le d).
\end{equation}
\end{lemma}
\begin{proof}
Let $\rho$ be a nonnegative smooth function of integral one
supported in $[-1,1]$. Write $A(T)=\lambda((-\infty,T])$.
For $0<\epsilon<1$ the average of $A(T+\epsilon v)$ against
$\rho(v)\dd v$ is
\[ \frac1{2\pi i}\int_{\Re s=a+\sigma} \frac{Z(s)e^{sT}}s\left(\int_\R e^{\epsilon vs}\rho(v)\dd v\right)\dd s. \]
Indeed $\Re s>a\ge0$ gives absolute convergence in
$\int_\R e^{-sT}A(T)\dd T=Z(s)/s$ by integration first in $T$.
The average is continuous. Its transform has the extra factor
in parentheses, which is $O_j((1+\epsilon|\Im s|)^{-j})$
throughout the strip by integration by parts. With $j>M+1$
Fourier inversion applies and the horizontal integrals vanish
as their heights tend to infinity. Shifting to $\Re s=a-\sigma$
gives the same average of $e^{aT}P(T)$ from the residue, with
error $O(\qlev^C e^{(a-\sigma)T}\epsilon^{-M-1})$.

The averages at $T-\epsilon$ and $T+\epsilon$ bound $A(T)$
from below and above, even when $\lambda$ has an atom at $T$.
Cauchy's formula on $|s-a|=\sigma$ bounds each coefficient
of $P$ by $O(\qlev^C)$. Thus each averaged
main term differs from $e^{aT}P(T)$ by
$O(\qlev^C e^{aT}\epsilon(1+T)^d)$.
Taking $\epsilon=e^{-\sigma T/(M+3)}$ absorbs the polynomial
factor and gives
\begin{equation}\label{eq:firstpower}
 e^{-aT} A(T)=P(T)+O(\qlev^C e^{-\delta_0T})
\end{equation}
for some $\delta_0>0$.

By domination the unrestricted case gives
$e^{-aT}A(T)\ll(1+T)^d$ for the whole family. Let $L=\log(2\qlev)$. Apply
\eqref{eq:firstpower} at $T=j A_1 L$ for $1\le j\le d+1$,
with $A_1$ fixed so large that $T\ge1$ and the error is $O(1)$.
Interpolation at the fixed arguments $j A_1$ bounds every
coefficient of $P(LT)$ by $O(L^d)$, proving \eqref{eq:interpolate}.
Hence $e^{-aT}A(T)-P(T)$ is also $O((1+T+L)^d)$.
Taking the geometric mean of the two bounds with weight
$0<\theta<\min(1,\eta/C)$ on \eqref{eq:firstpower} gives
\eqref{eq:sharp} with $\delta_\eta=\theta\delta_0/2$,
since $\qlev^{\eta-C\theta}e^{\theta\delta_0T/2}$ absorbs
the polynomial.
\end{proof}

\subsection{Proof of Theorems~\ref{thm:anticanonical} and~\ref{thm:big}}
We apply Lemma~\ref{lem:mellin} to the counting measure of the
logarithms of the heights $H_D(P)$ with $a=a_D$ and $d=b_D-1$.
It is dominated by the count without local restrictions,
and its support is bounded below since $\ell_*$ lies in a
translate of $\C$ and $D$ is big. Proposition~\ref{prop:polar} and
\eqref{eq:vertical} give the hypotheses with $2\sigma<a_D$.
Taking $T=\log B$ gives \eqref{eq:bigcount} and \eqref{eq:main}
for H\"older metrics. The coefficient bound in the introduction
is \eqref{eq:interpolate} with $d=m$.

For continuous metrics approximate the logarithms of the
local ratios to the reference metrics uniformly by smooth
functions at infinity and locally constant functions at the
finitely many relevant primes. If the total logarithmic error
is at most $\epsilon$, the counts for the approximating
height at $Be^{\pm\epsilon}$ bound the desired count. For positive
local mass divide by $B^{a_D}(\log B)^{b_D-1}$. The bounds
give a positive lower limit and a finite upper limit. The
upper limit is at most $e^{2a_D\epsilon}$ times the lower
one for every $\epsilon>0$, so the two agree.

For $D=-K_X$ the local density formula gives convergence
of the Tamagawa masses under approximation. The limit of
$N_H(B;\cA)/(B(\log B)^m)$ is therefore $\alpha(X)\tau_H(\cA)$
even for a set of mass zero. The same finite partitions as
in Theorem~\ref{thm:multiheight} give adelic equidistribution. \qed

The same proof allows coprimality conditions at infinitely
many primes. For a geometric sieve with a fixed closed
subset of codimension at least two on a smooth proper split
toric variety over $\Q$ with globally generated anticanonical
bundle, see Huang~\cite[Theorem~1.5]{Hua}. Here we can vary
the pairs of divisors independently at each prime.

\begin{corollary}\label{cor:coprime}
At each prime choose any collection of pairs of adjacent
half-spin divisors $D\sim D'$. Impose the further condition that the
two sections in each chosen pair do not vanish together
modulo that prime on a normalized lift. All conclusions of
Theorem~\ref{thm:multiheight} hold with these restrictions
included in $E$, uniformly in the choices. For H\"older metrics
the same is true of \eqref{eq:main}, \eqref{eq:bigcount} and
the continuation and pole orders in Theorem~\ref{thm:big}.
\end{corollary}
\begin{proof}
At the primes in $\cF$ we can include these tests in $\cA_f$
by Lemma~\ref{lem:frames}, increasing the level by at most
a fixed factor supported on $\cE$. Here we include in
$\cE$ the primes requiring extra precision for these sections. Outside $\cF$ these are
precisely the tests $\mathscr S$ included throughout
Sections~\ref{sec:planes}--\ref{sec:count}. The unrestricted
member used for domination in Lemma~\ref{lem:mellin} has
all $\mathscr S_p$ empty.
\end{proof}

From now on $\cA$ again denotes the conditions of the
introduction, unless we specify additional restrictions.

\section{Simple faces and rational fibres}\label{sec:quotient}

We now identify the measures $\bar\mu_F$ for $F\ne\{0\}$.
For a simple face we obtain the harmonic sums of
Section~\ref{subsec:harmonic}. For a nonsimple face we
obtain a sum over the rational fibres of a projection.
The distinction will determine which faces can contribute
when we count on a proper closed subset of $U$.

\subsection{Simple faces}
\begin{proposition}\label{prop:simple}
If $F$ is simple with active divisors $\mathcal I$, then under
the isomorphism $N_F\to\R^{\mathcal I}$ given by evaluation on
$\mathcal I$ we have $\bar\mu_F=\mathcal H_{\mathcal I}$.
\end{proposition}
\begin{proof}
For $F=\C$ this is Proposition~\ref{prop:limit}. First take
the reference metrics and suppose $\mathcal I$ consists of
all exceptional divisors in one of the two models of
Lemma~\ref{lem:measure}. In each case we translate by $u w$
for a relative interior vector $w$ of $F$.
\begin{enumerate}
\item For the four $C_a$ of a marking take $w=\sum_{j\in J}v_j$
with the signs of that marking. All gaps equal $u$ at $u w$
and the four $e_a$ vanish. Apply \eqref{eq:allfree}.
\item For the $E_i^R$ take $w=v^R$. At $u w$ we have $a=u$
and all $d_i=0$, so Proposition~\ref{prop:spin} applies.
\end{enumerate}
By \eqref{eq:VC} the limit in both cases is
$\mathcal H_{\mathcal I}$ times Lebesgue measure in the
free coordinates. These coordinates identify $L_F\cap\Lambda$
with the standard lattice since we used a Picard basis.

Both calculations extend to the shifts $\chi_v$. Approximate
them uniformly by constants on the pieces used in the proof
of Proposition~\ref{prop:tangent}. Only primes in $\cE$
need refinement, so the set $\cF$ in \eqref{eq:localweight}
does not change. On each piece translate the offsets by
$\chi$ and multiply the weight by $e^{-t(\chi)}$ for the
constant shift there. Translation preserves the free Lebesgue
measure. The error tends to zero by the uniform mass bound on
the counting side and local finiteness in Lemma~\ref{lem:harmonic}
on the integral side.

By Section~\ref{subsec:faces} the active set $\mathcal I$ of
any remaining simple face $F$ is contained in
$\{E_i^R:1\le i\le m\}$ for some $R$. Thus $F$ contains the ray
$F'=\R_{\ge0}v^R$. Translate $\bar\mu_{F'}$ by $u\pi_{F'}w$
with $w$ in the relative interior of $F$. The exceptional
coordinates outside $\mathcal I$ grow linearly and those in
$\mathcal I$ stay zero. By Lemma~\ref{lem:harmonic} the
limit is $\mathcal H_{\mathcal I}$ times Lebesgue measure in
the growing coordinates. By \eqref{eq:largerlimit} it is
$\dd l_{F/F'}\otimes\bar\mu_F$. These free measures agree
since the exceptional classes extend to an integral basis.
Changing the section of the quotient merely translates the
free variables at fixed active coordinates. Comparing the
limits proves the assertion.
\end{proof}

\subsection{Projections and their fibres}\label{subsec:fibre}
In a marking write $J=J_0\sqcup J_1$ with both sets nonempty.
Project $(\PP^1)^n$ onto the factors indexed by $J_0$.
By a \emph{rational fibre} we mean the nonempty part in $U$
of a fibre over a rational point, in any marking. It is closed
in $U$ and open in the product of the free factors, indexed
by $J_1$.

The free directions $v_j^\pm$ for $j\in J_1$, with the signs
of the marking, generate a nonzero nonsimple face $F$.
Indeed $I=T\cup J_0$ has at least four labels. Conversely
every nonzero nonsimple face occurs this way by
Section~\ref{subsec:faces}. Choose $T\subset I$ of size three
and take the prescribed signs outside $I$. Write $f_F$ for
the resulting projection on $U$. On $L_F$ the $b_j$ for
$j\in J_1$ are coordinates and $F$ is their nonnegative
orthant. The quotient has coordinates $e_a$ for $1\le a\le4$
and $b_j$ for $j\in J_0$.

We claim that the fibres depend only on $F$, and that
containment of a fibre for $F$ in one for $G$ forces
$F\subseteq G$. Let $Q$ be one
of the pencil classes specifying the projection for $G$.
By \eqref{eq:four} it has four distinguished reducible members,
any two of which span the pencil.
For a free label $j$ of $F$ its degree $v_j^\pm(Q)$ in $U_j$
is $0,1$ or $2$, by \eqref{eq:multilinear}. If all these
degrees are zero, the ratio defining this pencil is constant
on each fibre for $F$ by \eqref{eq:poly}. Indeed we can vary the free pairs while keeping the $x_a$
and the remaining pairs fixed.

If one degree is positive, vary $U_j$ with every other
variable fixed at a lift above $U$. For any two distinct
complementary pairs in \eqref{eq:four} each factor of the
first is adjacent to each factor of the second. All factors
involving $j$ are linear forms in $U_j$, with nonzero
determinant between any such forms from the two different
pairs by Lemma~\ref{lem:minors}, taking $j$ last. Thus the
two product polynomials are relatively prime of the same
positive degree, and their ratio is nonconstant along the
fibre. Consequently containment forces $Q$ to vanish on
$F$ for every defining pencil of $G$. Their common zero
face is $G$, since each pencil is a sum involving each of
the four initial classes in its marking. This proves the containment assertion. For two
projections with the same face all the degrees vanish in
both directions, so the fibres through each point coincide.
In particular each rational fibre determines its face.

\subsection{The measure for a product of pencils}
For $f_F$ as above, fix nonzero integer values of $x_1,\ldots,x_4$ and nonzero
integer pairs $U_j$ for $j\in J_0$. We require all $p_S$
with $S\subseteq I$ to be nonzero integers. These entries
depend only on the fixed data by \eqref{eq:multilinear}.
We use the same data at all places. Let $\dd\eta_f$
be product additive measure on the remaining integral pairs
$(U_j)_{j\in J_1}$ at the finite places, restricted to
normalized lifts with $\cA_f$ imposed. At infinity take
$U_j=\boldsymbol\theta_j$ on the Euclidean unit circle with arc length
$\dd\boldsymbol\theta_j$ for $j\in J_1$. Use only lifts over
$U(\R)\cap\cA_\infty$ and denote their scales by $\ell^0$.
Write $P$ for the resulting adelic point.

\begin{proposition}\label{prop:fibre}
The measure $\bar\mu_F$ is the sum over the fixed data above
of the images of
\begin{equation}\label{eq:fibre}
 2^{-r}\exp\big(-t(\ell^0+\chi(P))\big)
     \dd\eta_f\prod_{j\in J_1}\dd\boldsymbol\theta_j
 \quad\text{under}\quad
        (\boldsymbol\theta,(U_{j,p}))\longmapsto \pi_F(\ell^0+\chi(P)).
\end{equation}
In particular the sum is independent of the choice of marking.
\end{proposition}
\begin{proof}
Take the translating vector $u w$ with
$w=\sum_{j\in J_1}v_j^\pm$ in the indicated signs.
This vector $w$ lies in the relative interior of $F$.
On a compact set in the quotient, the reference scales on
$C_a$ and on $F_j$ for $j\in J_0$ are bounded because the
shifts are bounded.
By \eqref{eq:normreal} only finitely many choices of the fixed
integer data occur, both in \eqref{eq:fibre} and on the corresponding
translates for all $u\ge0$. For offsets in a fixed ball the
remaining pairs have size $O(e^u)$. A cube of side comparable
to $e^u$ therefore suffices. Its volume is
$O(e^{2|J_1|u})=O(e^{u t(w)})$.
Outside $\cF$ and the prime divisors of the nonzero fixed
entries, all failure systems have codimension at least two by
Lemma~\ref{lem:tests}. This holds also over $\Q$. The remaining
primes require only a fixed modulus for these data and fixed
level. We integrate their conditions jointly and take the
product of the other local densities, which converges by
the codimension bound. Lemma~\ref{lem:rect} with the variation
bound of Section~\ref{sec:planes} replaces the sums by integrals
against any smooth test of the offsets, with error tending to
zero after the weight $e^{-t(\ell)}=O(e^{-u t(w)})$ is included.
For the shifts we first use a finite approximation as in
Proposition~\ref{prop:simple}.

At infinity write $U_j=r_j\boldsymbol\theta_j$ with $r_j>0$ for $j\in J_1$.
Scaling $\boldsymbol\theta_j$ by $r_j$ adds $\log r_j$ to $\ell^0(F_j)$
and leaves the quotient coordinates and the base point
unchanged. By \eqref{eq:canonical},
\[ \prod_{j\in J_1}\dd U_j =e^{t(\ell)-t(\ell^0)} \prod_{j\in J_1}(\dd\log r_j\dd\boldsymbol\theta_j). \]
The $F_j$, $j\in J_1$, belong to the integral basis of
the marking. Their dual vectors form a basis of $L_F\cap\Lambda$,
so the logarithms of the radii give exactly $\dd l_F$.
Translation by $u w$ leaves this measure unchanged. The
weight $2^{-r}e^{-t(\ell+\chi)}$ now gives \eqref{eq:fibre}.

To pass to the limit in the shifts, observe that on a compact
set in the quotient the finitely many summands have bounded
densities. Indeed \eqref{eq:normreal} bounds $\ell^0(F_j)$
from below for $j\in J_1$, since $\boldsymbol\theta_j$ has norm one.
Thus \eqref{eq:canonical} bounds $t(\ell^0)$ from below.
Dominated convergence applies, and independence of the
marking follows from Proposition~\ref{prop:limit}.
\end{proof}

For a rational fibre $Z$ of $f_F$ write $\bar\mu_{F,Z}$ for
the part of \eqref{eq:fibre} with $([U_j])_{j\in J_0}$ equal
to the base point of $Z$. If $Y\subsetneq U$ is closed over $\Q$, imposing
the further condition $P_\infty\in Y(\R)$ has a particularly
simple effect. Denote the resulting measure on $N_F$ by
$\bar\mu_F^Y$. For every simple face it vanishes by
Proposition~\ref{prop:simple}, since $Y(\R)$ has ambient
measure zero. For a nonzero nonsimple face we obtain
\begin{equation}\label{eq:closedmass}
 \bar\mu_F^Y
   =\sum_{Z\subseteq Y}\bar\mu_{F,Z},
\end{equation}
where the sum runs over rational fibres of $f_F$.
Indeed if a fibre is not contained in $Y$, its intersection
with $Y$ lies in a proper algebraic subset of the product of
the free factors and has real measure zero there.

Without local restrictions every $\bar\mu_{F,Z}$ is nonzero.
Choose a rational point of $Z$, which is open in a product
of projective lines, and take its fixed entries on an integral
lift. An open set of the free real parameters gives points
of $Z$, and the local tests admit open sets at every prime. Outside finitely
many primes the allowed proportions are $1-O(p^{-2})$ by
Lemma~\ref{lem:tests}.

\section{Rational points on closed subsets}\label{sec:boundary}

Inside $U$, the leading term on a proper closed subset is
determined by the rational fibres it contains. We first give
the formula and identify the measures that occur in it.
We then show that each of the omitted divisors has a larger
order of growth than $U$ itself.

\subsection{The contribution of the largest fibres}
For an anticanonical metric of height $H$, let $Z$ be a
rational fibre of $f_F$ of dimension $h$ over $u$.
Choose rational local coordinates $s$ at $u$ on the base of
$f_F$. In coordinates $(s,z)$ on $U$ write
$\dd\tau_{v,H}=G_v(s,z)\dd s\dd z$. The \emph{measure on the
fibre} is $\dd\tau_{Z,v,H}=G_v(u,z)\dd z$ on $Z(\Q_v)$,
extended by zero to $X(\Q_v)$. We use the product
\begin{equation}\label{eq:relative}
 \tau_{Z,H}=\tau_{Z,\infty,H}\otimes
          \prod_p(1-p^{-1})^h\tau_{Z,p,H}.
\end{equation}
We view this as a measure on $X(\A_\Q)$ carried by
$\prod_v Z(\Q_v)$.
Changing the coordinates on the base multiplies the densities
by absolute values of a fixed rational determinant, with
product one. We prove convergence and independence of the
projection in Section~\ref{subsec:relative}.

For a big class $D$ write $\beta_D=a_D D-t$ as in
Section~\ref{sec:count}. We consider the rational fibres
whose faces are contained in $F_{\beta_D}$. In other words,
on each of their free directions $v_j^\pm$ the ratio
$t(v_j^\pm)/v_j^\pm(D)$ is maximal. For the anticanonical
class this includes all rational fibres.

\begin{theorem}\label{thm:closed}
Let $Y\subsetneq U$ be Zariski closed over $\Q$. For a big
class $D$ let $h$ be the largest dimension of a rational
fibre contained in $Y$ whose face lies in $F_{\beta_D}$,
with $h=0$ if there is none. For a continuous adelic height
$H_D$ let $N_{D,Y}(B)$ count the points of $Y(\Q)$ of
height at most $B$.
\begin{enumerate}
\item If $h=0$, we have $N_{D,Y}(B)\ll B^{a_D-\delta}$
for some $\delta>0$.
\item If $h\ge1$, the count is asymptotic to a positive
constant times $B^{a_D}(\log B)^{h-1}$. For H\"older metrics
it is $B^{a_D}$ times a polynomial of degree $h-1$ in $\log B$,
up to $O(B^{a_D-\delta})$ for some $\delta>0$.
\end{enumerate}
For $D=-K_X$ and $h\ge1$ the asymptotic is
\begin{equation}\label{eq:closed}
 N_{-K_X,Y}(B)\sim
 \frac{B(\log B)^{h-1}}{2^h(h-1)!}
 \sum_{\substack{Z\subseteq Y\ \mathrm{rational\ fibre}\\ \dim Z=h}}
                   \tau_{Z,H}(X(\A_\Q)),
\end{equation}
where $H=H_{-K_X}$. The series converges.
\end{theorem}

For example, if $Y$ itself is a rational fibre for $F$,
then $h$ in Theorem~\ref{thm:closed} is the number of
its free directions in $F_{\beta_D}$. Indeed they generate
$F\cap F_{\beta_D}$. If this face is nonzero, the fibre
through any rational point of $Y$ obtained by fixing also
the other factors lies in $Y$ and has this face.

\subsection{The measure on a rational fibre}\label{subsec:relative}

For a H\"older metric of height $H$ we use H\"older shifts
satisfying $t(\chi_v)=\log f_v$ at every place, for instance
$\chi_v=\tfrac14(\log f_v)h_c$. Thus the shifted multiheight
induces $H$ on the anticanonical class.

\begin{proposition}\label{prop:condition}
For a rational fibre $Z$ of dimension $h$ the product of the
local masses in \eqref{eq:relative} converges absolutely.
The resulting measure has finite positive mass and is
independent of the projection defining $Z$. For H\"older metrics
the contribution of $Z$ to \eqref{eq:fibre} satisfies
$\bar\mu_{F,Z}(N_F)=\tau_{Z,H}(\cA)$.
For every continuous anticanonical metric and fixed local conditions,
\[ \lim_{B\to\infty}\frac{\#\{P\in Z(\Q)\cap\cA:H(P)\le B\}}{B(\log B)^{h-1}}=\frac{\tau_{Z,H}(\cA)}{2^h(h-1)!}. \]
\end{proposition}
\begin{proof}
For H\"older metrics impose $P_\infty\in Z(\R)$ in addition
to $\cA$. Among the faces of dimension at least $h$, only $F$
has a fibre contained in $Z$, by Section~\ref{subsec:fibre}.
By \eqref{eq:closedmass} and descending induction in
\eqref{eq:subtract}, $R_G^0=0$ for all other faces $G$
of dimension at least $h$, and $R_F^0=\bar\mu_{F,Z}$.
This measure is finite by Lemma~\ref{lem:subtraction} and positivity.
Its mass is positive without local restrictions.
The face $F$ is an orthant of dimension $h$ on which $t$
is twice the coordinate sum, hence $I_F(t)=2^{-h}$. Applying
Lemma~\ref{lem:mellin} with the residue given by
\eqref{eq:polar} and \eqref{eq:residue}, we find that the
count on $Z$ divided by $B(\log B)^{h-1}$ tends to
$\bar\mu_{F,Z}(N_F)/(2^h(h-1)!)$. It remains to identify
this mass with the product in \eqref{eq:relative}.

Use affine coordinates $s=(s_j)_{j\in J_0}$ on the base, so
$U_j=x_{F_j}(s_j,1)$ for $j\in J_0$. Each $s_j$ is finite
on $U$ because $\infty$ is one of the four excluded values.
The fibre $Z$ has $s=u$.
Apply Section~\ref{subsec:fixedsections} with
$\mathcal I=\{C_1,\ldots,C_4\}\cup\{F_j:j\in J_0\}$.
The $r-h$ fixed section values are
$\mathbf x=((x_a)_a,(x_{F_j})_{j\in J_0})$, where we take the
second coordinate of $U_j$ for $F_j$.
Since $\dd U_j=|x_{F_j}|_v\dd x_{F_j}\dd s_j$, we have
at $s=u$
\[ \prod_{l\in J_1}\dd U_l =\left|\frac{cP_C^n}{\prod_{j\in J_0}x_{F_j}}\right|_v \frac{\dd\Omega_{v,\mathbf x}}{\dd s}. \]
The quotient on the right means the density in the remaining
variables with $s$ fixed. For each tuple of nonzero integers
the absolute values in front have product one.

At infinity the free scales in \eqref{eq:real} have
differentials $\dd\log r_l$ in the polar coordinates
$U_l=r_l\boldsymbol\theta_l$ of Proposition~\ref{prop:fibre}. Taking
these differentials out and cancelling $e^{t(\ell)}$ against
the weight leaves $2^h/\prod_D|x_D|$. The $2^{r-h}$ sign
choices of the fixed integers together with $2^h$ cancel
$2^{-r}$. At $p$ formula \eqref{eq:conditional} restricts
$Z(\Q_p)$ to $X_p(\mathbf k)$ and gives the multiplier
$(1-p^{-1})^h p^{|\mathbf k|}$, with $\mathbf k$ the
valuations of $\mathbf x$ at $p$. Since
$\prod_p p^{|\mathbf k|}=\prod_D|x_D|$, only the factors
$(1-p^{-1})^h$ remain. Finally $e^{-t(\chi)}=\prod_v f_v^{-1}$
changes the reference densities on $Z$ to $\tau_{Z,v,H}$.

\smallskip
\noindent\emph{Convergence of the product.}
First drop the local conditions.
Let $a_p$ be the mass of $(1-p^{-1})^h\tau_{Z,p,H}$,
possibly infinite for now. Let $a_p^\circ$ be its mass
on $Z(\Q_p)\cap X_p(\mathbf 0)$, where all the fixed
sections have norm one.
Outside a finite set $S_0$ we have
$a_p^\circ=1+O(p^{-2})>0$. Indeed take $x_a=x_{F_j}=1$
to compute the local integral. All the fixed half-spin
values are nonzero rational numbers since the fibre meets $U$.
Away from their prime factors and denominators, and from
the fixed bad primes, the calculation just given identifies
$a_p^\circ$ with the normalized proportion in the free pairs.
Apply Lemma~\ref{lem:tests}.

For a finite set $S\supseteq S_0$ prescribe these unit
conditions at every prime outside $S$. The valuations at the
primes of $S$ determine the absolute values of the integers
$x_a,x_{F_j}$ uniquely. Indeed the valuations are nonnegative integers
by integrality of the sections on normalized lifts. Conversely
take any such list realized locally. For each choice of signs,
unit rescalings of the basis fibres realize these integers
at every prime, with the same fixed pencil values $u_j$.
The resulting fixed pairs and half-spin entries are rational
and integral at every prime, hence integral. They are nonzero
as required in Section~\ref{subsec:fibre}. Summing
\eqref{eq:fibre} over these tuples gives
$\tau_{Z,\infty,H}(Z(\R))\prod_{p\in S}a_p\prod_{p\notin S}a_p^\circ$.
All factors are positive since $Z$ has a rational point.
Every choice of fixed integers occurs for all sufficiently
large $S$, so these sums increase to the finite positive
mass proved above. Thus every factor is finite and
$\prod_{p\notin S_0}a_p/a_p^\circ$ converges, with each ratio
at least one. Consequently
$\sum_{p\notin S_0}|a_p-1|<\infty$, since
$a_p^\circ=1+O(p^{-2})$. Under the product of the normalized
local measures the probability of the unit conditions outside
$S$ is $\prod_{p\notin S}a_p^\circ/a_p$, which tends to one.

Now include the primes of the level in $S$. The same
partition applies with the joint indicator of $\cA$ inside
the integral. Passing to the limit gives $\tau_{Z,H}(\cA)$,
even when $\cA_f$ couples several primes. The count on the
left of the proposition depends only on $Z$. Since the local
conditions determine finite measures, the resulting measure
is independent of the projection.

For continuous metrics the measures and counts are bounded
above and below by those for H\"older approximations, with
multiplicative errors tending uniformly to one in the measures
and in the height bounds. This proves the proposition.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:closed}}
Assume first that the metrics are H\"older. Take
$\cA_\infty=Y(\R)$ and no finite restriction.
By \eqref{eq:closedmass}, $\bar\mu_F^Y$ for $F\ne\{0\}$
is nonzero precisely when $F$ is nonsimple and $Y$ contains
a rational fibre of $f_F$. In particular among the faces in
$F_{\beta_D}$ none of dimension greater than $h$ contributes.
For $\beta=\beta_D$, descending induction in \eqref{eq:subtract}
therefore gives $R_G^\beta=0$ for $\dim G>h$ and
$R_F^\beta=e^{-\beta}\bar\mu_F^Y$ for $\dim F=h$. The latter
measures have finite mass by positivity and
Lemma~\ref{lem:subtraction}, using a nonnegative partition
of unity.

If $h=0$, Proposition~\ref{prop:polar} gives no pole at
$a_D$. The residue in \eqref{eq:residue} vanishes, so
\eqref{eq:sharp} gives the power saving.
If $h>0$, the contributing faces of dimension $h$ are
orthants with $t$ twice the sum of the coordinates. On
such a face $a_D D=t$, so $I_F(D)=(a_D/2)^h$.
By \eqref{eq:polar} and \eqref{eq:residue} the coefficient of
$B^{a_D}(\log B)^{h-1}$ is
\[ \frac{a_D^{h-1}}{2^h(h-1)!} \sum_{\substack{F\subseteq F_{\beta_D}\\d_F=h}} \int_{N_F} e^{-\beta(x)}\dd\bar\mu_F^Y(x)>0 . \]
For $D=-K_X$ the exponential is one. Each fibre determines
a unique face. Summing the identity of
Proposition~\ref{prop:condition} in \eqref{eq:closedmass}
therefore gives \eqref{eq:closed}, including convergence.

The passage to continuous metrics is the same as in
Section~\ref{sec:count}. In \eqref{eq:closed} the comparisons
are uniform in $Z$, since the ratios of the fibre densities
are the restrictions of the ratios of the ambient densities.
For $h=0$ comparison with a single reference height suffices. \qed

\subsection{The omitted divisors}\label{subsec:omitted}
We return to the original blow-up. The following bound shows
that enlarging $U$ by any nonempty open part of a boundary
divisor changes the order of the anticanonical count.

\begin{proposition}\label{prop:omitted}
Every nonempty Zariski open subset of any $D_I$ contributes
$\gg B^{n/(n-1)}$ points of height at most $B$ for every
continuous adelic anticanonical metric.
\end{proposition}
\begin{proof}
It suffices to use $H_0$ since the ratio of the heights is
bounded above and below.
Fix a divisor $D_I$. Choose a change of marking identifying it
birationally with an exceptional divisor $E'_c\simeq\PP^{n-1}$
on another blow-up $X'$. The two models are isomorphic on dense
open parts of these divisors. We will parametrize points on $D_I$
by primitive integral vectors in $\Z^n$. The issue is to control
the common factors of the coordinates of the map to the original
projective space. Indeed with $a_0=n+1-m(n-1)<0$ we have
\[ -K_X=a_0 L+(n-1)\sum_i(L-E_i). \]
Thus we need a lower bound for the projective height of $L$,
whereas upper bounds suffice for the other heights.

\smallskip
\noindent\emph{Restriction to the exceptional divisor.}
We first check that the restrictions to $E'_c$ of the defining
sections of all the other divisors are either nonzero constants
or pairwise nonproportional absolutely irreducible forms.
Work in the odd indexing of $X'$. The exceptional sections other
than that of $E'_c$ have constant restrictions. For an index $J'$
of size $2d+1\ge3$ use~\eqref{eq:odd}. On the exceptional divisor
we take the initial form at the $c$th coordinate point. Before
passing to the quotient this is
\[ G_{J'}(y)\quad(c\notin J'),\qquad \frac{\partial G_{J'}}{\partial z_c}(y)\quad(c\in J'). \]
Indeed these are the first nonzero coefficients on substituting
$z=\mathbf e_c+\epsilon y$, with $\mathbf e_c$ the $c$th coordinate
vector. They descend to the quotient by
$\langle\mathbf1,\boldsymbol\theta,\mathbf e_c\rangle$.
Every nonconstant form involves exactly the variables indexed by
$J'\setminus\{c\}$ and has all squarefree monomials of its degree
in those variables. Their supports distinguish the indices, since
the parity of the support determines whether $c\in J'$.
A factorization of a multiaffine homogeneous polynomial must
split the variables between homogeneous factors. In such a split
each monomial would have the same degree in the first set of
variables. This is impossible for the full set of squarefree
monomials of positive degree less than the size of the support.
This proves the assertion before taking the quotient, hence also
afterwards.

For a triple $R$ of original labels the pullback of the hyperplane
through the remaining $n$ centres has divisor
$D_R+\sum_{j\notin R}E_j$. We can
choose $R$ so as to avoid both $D_I$ and any one further
prescribed $D_{I'}$ among these factors. Indeed an exceptional
divisor requires its label to belong to $R$, and a triple excludes
just that choice of $R$. There are at least five labels.
By the restriction argument at most one of the other sections
can vanish on any given prime divisor of $E'_c$. Thus the original
coordinate sections of $L$, transformed to $X'$ and restricted to
$E'_c$, have no common divisorial zero. In fact at the
generic point of each prime divisor on $E'_c$ we can choose
one of the hyperplane products just described with no vanishing
factor. It is a linear combination of the coordinate sections.

\smallskip
\noindent\emph{Counting parameters.}
Let $d_0$ and $d_i$ be the degrees on $E'_c$ of the transforms
of $L$ and $L-E_i$, respectively. All are nonnegative because
these systems have no fixed divisor on $X'$. Clear fixed
denominators in their restrictions. For a primitive vector
$y\in\Z^n$ in a suitable box of side comparable to $R_0$, with
$\norm y\asymp R_0$, the original $L$ coordinates have maximum
absolute value $\asymp R_0^{d_0}$. We dilate a fixed real box on which one such coordinate is
bounded away from zero. We take its projective image inside
the open set where the change of marking is an isomorphism,
the coordinate maps are defined and the image on $D_I$ lies
in the prescribed open subset.

For $\gg R_0^n$ vectors in this box, $y$ is primitive and the
gcd of the $L$ coordinates is bounded. Indeed the union of
their common zero locus in $\mathbb A^n_\Q$ with the origin
has codimension at least two. Outside a fixed finite set of
primes this also holds after reduction, and the proportion
of excluded classes is $O(p^{-2})$, say at most $1/2$.
At each exceptional prime choose a primitive vector on which
one coordinate form is nonzero. A congruence to this vector
modulo a fixed prime power ensures primitivity and bounds
the valuation of the gcd. Apply Lemma~\ref{lem:rect} with
$z=\log R_0$, this fixed modulus and the indicator of the box
divided by two. The product of the local proportions is positive,
which proves the claim.

On these points the original projective height for $L$ is
$\gg R_0^{d_0}$, while the heights for the projections from
the centres are $\ll R_0^{d_i}$. Since the anticanonical bundle
of $X'$ restricts to $\mathcal O(n-1)$ on $E'_c$, we obtain
\[ H_0\ll R_0^{\,a_0 d_0+(n-1)\sum_i d_i}=R_0^{n-1}. \]
A point has at most two primitive representatives in the chosen
open part. Taking $R_0$ a sufficiently small multiple of
$B^{1/(n-1)}$ completes the proof.
\end{proof}

\section{The anticanonical coefficients}\label{sec:coeff}

We take $D=-K_X$ with a H\"older metric and
$\chi_v=\tfrac14(\log f_v)h_c$, so $\tau_*=\tau_H$.
The coefficient of $B(\log B)^{m-i}$ involves faces of codimension at most $i$,
by the polar expansion in Section~\ref{sec:faces} and
\eqref{eq:residue}. We express it in terms of the positive
measures of Section~\ref{sec:quotient}. For a simple face we
need only local integrals. A nonzero nonsimple face $F$
contributes a sum over rational tuples of $k_F-4$ pencil
values. The first six coefficients require at most one pencil
at a time (Proposition~\ref{prop:six}). For the whole polynomial
we combine a binomial identity (Theorem~\ref{thm:coefficients})
with a single cutoff on each quotient (Proposition~\ref{prop:finite}
and \eqref{eq:oneheight}).

\subsection{Transforms on the quotients}
For each face $F$ we choose a linear form $t_F$ on $V/L_F$.
We view it as a form on $V$ vanishing on $L_F$.
\begin{enumerate}
\item For $F$ simple take $t_F=\sum_{D\in\mathcal I_F}D$.
In particular $t_\C=0$. The active classes extend to an
integral basis, so their values identify $\C/F$ with the
nonnegative orthant in its coordinate lattice.
\item For $F$ nonsimple use the signed coordinates of
Section~\ref{subsec:faces}, with active labels the odd subsets
of $I$, where $|I|=k_F-1$. Take
$t_F=t-\sum_{j\notin I}y_j^R$. For the origin we have
$I=[m]$ and $t_{\{0\}}=t$. By \eqref{eq:spin}, $t_F$ is four
times the average of the active classes. The inequalities
for $\C/F$ are those of \eqref{eq:spin} on $I$, with $t_F$
in place of $t$. Its lattice has coordinates $a,d_i$ for
$i\in I$, since we have divided out the other coordinate
directions in \eqref{eq:star}.
\end{enumerate}
Since only zero belongs to all the active hyperplanes
in the quotient, $t_F$ is positive on $(\C/F)\setminus\{0\}$.
We have $t_F(h_c)=k_F$ in the first case and $t_F(h_c)=4$
in the second.

We incorporate the denominator of \eqref{eq:residue} by setting
\begin{equation}\label{eq:quotientseries}
 \mathcal L_F(u)=\frac{1}{1+u t_F(h_c)/4}
       \int_{N_F} e^{-u t_F(x)}\dd\bar\mu_F(x)
                  \qquad(\Re u>0).
\end{equation}
The support and mass bounds of Proposition~\ref{prop:limit}
give absolute convergence. At the two extreme faces we have
\[ \mathcal L_\C(u)=\tau_H(\cA),\qquad \mathcal L_{\{0\}}(u)=\frac{Z_{-K_X}(1+u;\cA)}{1+u}. \]
In particular, with brackets denoting Laurent coefficients
at zero,
\begin{equation}\label{eq:allcoeff}
 (m-i)!\,c_{m-i}(\cA)=[u^{i-r}]\mathcal L_{\{0\}}(u)
                            \qquad(0\le i\le m).
\end{equation}

For $0<\Re u$ sufficiently small, taking transforms on $N_F$
in \eqref{eq:subtract} with $\beta=0$ gives
\begin{equation}\label{eq:quotstrip}
 u^{k_F}\mathcal L_F(u)
 =\sum_{G\supseteq F} I_{G/F}(t_F)\,u^{k_G}
         \frac{H_G^0(u t_F)}{1+u t_F(h_c)/4}.
\end{equation}
Indeed the smooth cutoffs in the proof of
Proposition~\ref{prop:polar} apply on $N_F$ since $t_F$ is
positive on every nonzero direction of $G/F$.
Thus for each $0<\eta<1$ there is a $\sigma>0$, independent
of the level, such that the left side is holomorphic on
$|\Re u|\le 2\sigma$ for all $F$. We take $\sigma$ small
enough to exclude the zeros of the denominators. By
\eqref{eq:vertical}, for $F\ne\C$ we have
\begin{equation}\label{eq:quotdecay}
 |\mathcal L_F(u)|\ll_\eta
       \qlev^\eta(1+|u|)^{-1+\eta}
       \qquad (|\Re u|\le 2\sigma,\ |u|\ge\sigma).
\end{equation}

\subsection{Choosing projections}
The functions $H_G^0$ in \eqref{eq:quotstrip} come from
orthogonal projections. For fixed $G$ the argument $u t_F$
varies with $F$. Near zero we can rewrite the sum so that
all arguments for $G$ lie on a single line. This reduces the calculation to one-variable Laurent series.
For the role of complements in the local Euler--Maclaurin
formula see \cite[Proposition~12]{BV} and \cite[Section~2.4]{GP}.

Let $A_G\subset V^*$ be the annihilator of $L_G$. We use linear projections $V^*\to A_G$ fixing $A_G$ pointwise.
We extend linear maps to the complexifications without changing
notation. We need no compatibility between the projections
for nested faces.

\begin{lemma}\label{lem:projection}
Choose linear projections $p_G:V^*\to A_G$ and functions
$B_G$ holomorphic near zero on $V^*\otimes_\R\mathbb C$.
There are functions $\widetilde J_G$ holomorphic near zero on
$A_G\otimes_\R\mathbb C$ such that for every face $F$,
\[ \sum_{G\supseteq F}I_{G/F}(\xi)B_G(\xi)=\sum_{G\supseteq F} I_{G/F}(\xi)\widetilde J_G(p_G\xi) \]
whenever $\xi\in A_F$ is sufficiently small and positive
on $(\C/F)\setminus\{0\}$. The construction preserves
holomorphic dependence on auxiliary parameters.
\end{lemma}
\begin{proof}
Write $H\prec G$ if $H$ is a facet of $G$. Let
$\alpha_{G,H}$ be the primitive inward normal on the lattice
$L_G\cap\Lambda$, so it vanishes on $H$ and is nonnegative
on $G$. For $F\subseteq G$ and $v\in L_G$, integration by
parts gives
\begin{equation}\label{eq:boundary}
 \xi(v)I_{G/F}(\xi)
   =\sum_{F\subseteq H\prec G}\alpha_{G,H}(v)I_{H/F}(\xi).
\end{equation}
Indeed integrate the derivative of $e^{-\xi}$ in the direction
of $v$ modulo $L_F$ over $G/F$. The boundary at infinity
contributes zero by exponential decay. The normal at $H/F$
is still primitive on the quotient lattice. A lattice vector
on which it takes value one extends a lattice basis along
$H/F$, giving precisely the factor in \eqref{eq:boundary}.
For $F=G$ both sides vanish.

In decreasing order of dimension replace the current $B_G$
by $B_G\circ p_G$. For a basis $(v_j)$ of $L_G$ write
\[ B_G(\xi)-B_G(p_G\xi)=\sum_j\langle\xi,v_j\rangle b_j(\xi) \]
with $b_j$ holomorphic near zero, by expanding in coordinates
transverse to $A_G$. For each $H\prec G$ add
$\sum_j\alpha_{G,H}(v_j)b_j$ to $B_H$. By \eqref{eq:boundary}
these changes cancel for every $F\subseteq G$. All other
sums are unchanged. Take $\widetilde J_G$ to be the restriction
to $A_G$ at the step for $G$. The expansions also work
with holomorphic parameters.
\end{proof}

Apply the lemma with $B_G(\xi)=H_G^0(\xi)/(1+\langle\xi,h_c\rangle/4)$
and $\xi=u t_F$ for small positive $u$. By homogeneity
of the cone integrals in \eqref{eq:quotstrip} we obtain,
for complex $u$ near zero,
\begin{equation}\label{eq:projected}
 u^{k_F}\mathcal L_F(u)=
     \sum_{G\supseteq F} I_{G/F}(t_F)\,u^{k_G}\widetilde J_G(u p_G t_F).
\end{equation}

We now choose the projections in Lemma~\ref{lem:projection}.
For simple $G$, write $4D=t+\sum_j\varepsilon_j(D)y_j$
as in \eqref{eq:spin}. Define $w_D\in V$ by
$t(w_D)=1-n$ and $y_j(w_D)=\varepsilon_j(D)$. By Section~\ref{subsec:faces}
the active labels of $G$ are pairwise adjacent. Thus for
$D,D'\in\mathcal I_G$ we have $w_D(D')=\mathbf1_{D=D'}$,
since the signs differ in exactly two places when $D\ne D'$.
We may therefore take
\[ p_G\xi=\sum_{D\in\mathcal I_G}\langle\xi,w_D\rangle D. \]
For nonsimple $G$, project onto $A_G$ along the span of
the $y_j^R$ with $j\notin I$, using the signs and the set $I$
of $G$. These forms restrict to twice the coordinate forms
on the generating axes of $G$.

For $F\subseteq G$ these choices give
\begin{equation}\label{eq:directions}
 p_G t_F=
 \begin{cases}
   (5-k_F)t_G & \text{if $F$ is nonsimple and $G$ is simple},\\
   t_G & \text{otherwise}.
 \end{cases}
\end{equation}
If $F$ is simple, so is $G$, and $\mathcal I_G\subseteq\mathcal I_F$.
If $G$ is nonsimple, all its faces are nonsimple coordinate
orthants and the signed axes of $F$ form a subset of those
of $G$. Thus $t_F-t_G$ lies in the kernel of $p_G$. In the
remaining case every $D\in\mathcal I_G$ is active on $F$.
Each of the $d_F$ signed coordinates subtracted from $t$ in
$t_F$ takes value $-1$ at $w_D$. Hence
$t_F(w_D)=1-n+d_F=5-k_F$, proving \eqref{eq:directions}.
We write $J_G(u)=\widetilde J_G(u t_G)$.
Thus even when $5-k_F<0$, the term $J_G((5-k_F)u)$ is
defined near zero by holomorphy.

\subsection{The contribution of the simple faces}
Let $F$ be simple with active divisors $\mathcal I$. We give each
$D\in\mathcal I$ its own variable $v_D$. This makes it possible
to read off the contribution of $F$ from the terms involving
every variable. Write $\mathbf v=(v_D)_{D\in\mathcal I}$,
$\xi=\sum_{D\in\mathcal I}v_D D$, and let $\mathbb E_p^\circ$
denote expectation for the probability in \eqref{eq:localweight},
including the point mass convention at $p\in\cF$. Define
\begin{align}
 M_{\mathcal I}(\mathbf v)&=\int_{\cA}e^{-\sum_D v_D\xi_D^*}
  \prod_p\left\{
   \prod_D\frac{1-p^{-1-v_D}}{1-p^{-1}}\,
   \mathbb E_p^\circ\left[p^{-\sum_D v_D k_{p,D}}\right]\right\}\dd\tau_H ,
                  \label{eq:MF}\\
 \Phi_{\mathcal I}(\mathbf v)&=
  \frac{\prod_D\big(v_D\zeta(1+v_D)\big)}{1+\sum_D v_D/4}
                              M_{\mathcal I}(\mathbf v),
                  \label{eq:phiI}
\end{align}
where $\zeta$ is the Riemann zeta function and $D$ ranges over
$\mathcal I$. For the empty set both functions equal $\tau_H(\cA)$.

By Proposition~\ref{prop:simple}, for positive $v_D$ the function
in \eqref{eq:phiI} satisfies
\[ \Phi_{\mathcal I}(\mathbf v)=\frac{\prod_D v_D}{1+\xi(h_c)/4}\int_{N_F} e^{-\xi(x)}\dd\bar\mu_F(x). \]
Indeed $\xi(h_c)=\sum_D v_D$. In summing \eqref{eq:harmonic},
the series \eqref{eq:inv} at $Z_D=p^{-1-v_D}$ gives precisely
the factor at $p$ in \eqref{eq:MF}. The remaining Euler factors
give $\prod_D\zeta(1+v_D)$. By \eqref{eq:absharm} the series
after inversion has an integrable absolute majorant on a
polydisc about zero. Thus both functions are holomorphic there
and take the value $\tau_H(\cA)$ at zero. Setting a variable
$v_D$ equal to zero simply removes $D$ from $\mathcal I$.

Apply Lemma~\ref{lem:projection} to the transform above, as in
\eqref{eq:projected}. The faces $G/F$ are the coordinate faces
of the orthant. Thus $I_{G/F}(\xi)=\prod_{D\in\mathcal I\setminus
\mathcal I_G}v_D^{-1}$, and $p_G\xi=\sum_{D\in\mathcal I_G}v_D D$.
We obtain
\begin{equation}\label{eq:simpleterms}
 \Phi_{\mathcal I}(\mathbf v)=\sum_{G\supseteq F}
     \left(\prod_{D\in\mathcal I_G}v_D\right)\widetilde J_G(p_G\xi).
\end{equation}
The term for $F$ in \eqref{eq:simpleterms} consists exactly of the monomials divisible
by $\prod_{D\in\mathcal I}v_D$. We can select them by
inclusion--exclusion and then set all variables equal to $u$.
Writing $\mathbf1$ for the tuple of ones gives
\begin{equation}\label{eq:mobiusface}
 \Psi_F(u):=\sum_{\mathcal J\subseteq\mathcal I_F}
      (-1)^{k_F-|\mathcal J|}\Phi_{\mathcal J}(u\mathbf1)
       =u^{k_F}J_F(u).
\end{equation}

We now separate the simple faces in \eqref{eq:projected}
from the others. For $F$ nonsimple and $0\le i\le m$ define
\begin{equation}\label{eq:localsum}
 S_{F,i}=\sum_{\substack{G\supseteq F,\ k_G\le i\\ G\ \mathrm{simple}}}
       I_{G/F}(t_F)(5-k_F)^{i-k_G}[u^i]\Psi_G(u).
\end{equation}
We use $0^0=1$. For $F=\{0\}$ we have
$5-k_F=1-n$. For $k_F=5$ and $i\ge5$ the sum vanishes,
since every larger face has codimension at most four.

Take the coefficient of $u^i$ in
\eqref{eq:projected}. By \eqref{eq:directions} and
\eqref{eq:mobiusface} the simple faces give $S_{F,i}$.
For nonsimple $G\supseteq F$ the cone $G/F$ is a coordinate orthant on
which $t_F$ is twice the sum of its $d_G-d_F$ coordinates.
Thus
\begin{equation}\label{eq:extract}
 [u^{i-k_F}]\mathcal L_F(u)-S_{F,i}
  =\sum_{\substack{G\supseteq F,\ k_G\le i\\G\ \mathrm{nonsimple}}}
        2^{d_F-d_G}[u^{i-k_G}]J_G(u).
\end{equation}

For $F=\{0\}$ the first term on the left is
$(m-i)!\,c_{m-i}(\cA)$ by \eqref{eq:allcoeff}. Hence the
simple faces alone give the first five coefficients. For
$i=5$ the right side involves only the nonsimple faces of
codimension five, one for each pencil.

\subsection{The first six coefficients}\label{subsec:pencil}
Let $F$ be a nonsimple face of codimension five. The set
$I$ of Section~\ref{subsec:fibre} has four labels and $J_0$
consists of one label $*$. Write $Q=F_*$ for the pencil class.
The eight active divisors are $C_a,Q-C_a$ for $1\le a\le4$.
In the quotient coordinates $e_a=x(C_a)$, $b=x(Q)=t_F(x)/2$,
\[ \C/F=\{(e_1,\ldots,e_4,b):0\le e_a\le b\ (1\le a\le4)\}. \]
The quotient lattice is the coordinate lattice. Each larger
face $G$ imposes $k_G$ of the equations $e_a=0$ or $e_a=b$,
at most one for each $a$. Integrating first in the free $e_a$
gives
\begin{equation}\label{eq:quotintegral}
 I_{G/F}(t_F)=\int_0^\infty e^{-2b} b^{4-k_G}\dd b
                        =2^{k_G-5}(4-k_G)!.
\end{equation}

For $u>0$ use $D_u=-K_X+uQ$ with height
$H\exp(u\ell_*(Q))$. We have $x(Q)\ge0$ on $\C$, with
equality exactly on $F$ since each complementary pair adds
to $Q$. Thus $D_u$ is big, $a_{D_u}=1$, $\beta_{D_u}=uQ$
and $b_{D_u}=n-1$. Denote by $c_Q(u)$ the coefficient of
$B(\log B)^{n-2}$ in Theorem~\ref{thm:big} for $D_u$ and the given local
conditions. By \eqref{eq:leading},
\begin{equation}\label{eq:tilt}
 c_Q(u)=L_n\int e^{-u b}\dd\bar\mu_F,\qquad
 L_n=\frac{1}{2^{n-1}(n-2)!}.
\end{equation}
Indeed $F$ is the nonnegative orthant in the $n-1$ free
coordinates, with $t$ twice their sum, so $I_F(D_u)=I_F(t)=2^{1-n}$.
By Proposition~\ref{prop:fibre} the integral in \eqref{eq:tilt}
sums over the rational fibres of $Q$. By \eqref{eq:quotientseries} we have
$\mathcal L_F(u)=c_Q(2u)/(L_n(1+u))$.
In particular $c_Q$ continues meromorphically across zero.
Write $\operatorname{FP}_{u=0}$ for the \emph{finite part},
or constant Laurent coefficient, there. Let $\mathcal Q$ be
the set of four-label pencil classes, one per nonsimple face
of codimension five. Since $2Q=t-\sum_{j\notin I}y_j^R$, the
choice of $I$ and the signs outside $I$ gives
$\binom m4 2^{m-4}$ distinct classes. For the quartic surface
these are the ten conic pencils.

\begin{proposition}\label{prop:six}
For $0\le i\le5$ we have
\begin{equation}\label{eq:six}
 \begin{split}
 c_{m-i}(\cA)
  ={}&\frac{1}{(m-i)!}
       \sum_{\substack{F\ \mathrm{simple}\\ k_F\le i}}
       I_F(t)(1-n)^{i-k_F}[u^i]\Psi_F(u)\\
     &+\mathbf1_{\{i=5\}}\sum_{Q\in\mathcal Q}
              \operatorname{FP}_{u=0}\frac{c_Q(u)}{1+u/2}.
 \end{split}
\end{equation}
\end{proposition}

\begin{proof}
Use \eqref{eq:extract} at the origin. The simple contribution
is \eqref{eq:localsum} with $5-k_{\{0\}}=1-n$. For $i=5$
apply \eqref{eq:extract} once more at each nonsimple face
$F$ of codimension five. Since $S_{F,5}=0$ and no larger
face is nonsimple, $J_F(0)=[u^0]\mathcal L_F(u)$.
Its multiplier in $c_{m-5}$ is $2^{-d_F}/(m-5)!=L_n$.
Replacing $2u$ by $u$ preserves
the constant Laurent coefficient. Thus the contribution
is the finite part of the whole quotient,
\[ \operatorname{FP}_{u=0}\frac{c_Q(u)}{1+u/2} =\sum_{h=0}^5(-1/2)^h[u^{-h}]c_Q(u). \]
\end{proof}

On a split quartic del Pezzo surface $m=5$, so the last two
coefficients are
\[ c_1(\cA)=S_{\{0\},4},\qquad c_0(\cA)=S_{\{0\},5}+\sum_{Q\in\mathcal Q} \operatorname{FP}_{u=0}\frac{c_Q(u)}{1+u/2}. \]
They are the coefficients of $u^{-2}$ and $u^{-1}$ in
$Z_{-K_X}(1+u;\cA)/(1+u)$, respectively. The simple faces of
codimension five occur in $S_{\{0\},5}$. The ten pencils
account for the other rays, each with $L_2=1/2$.
Corollary~\ref{cor:onecut} evaluates each finite part using
a single cutoff.

We can now characterize the linear combinations of coefficients
that define finite signed measures at the real place.

\begin{corollary}\label{cor:densities}
Fix a H\"older anticanonical metric and a finite condition
$\cA_f$ of positive measure. As functions of the semialgebraic
set $\cA_\infty$, the first five coefficients $c_m,\ldots,c_{m-4}$
are integrals of $L^1$ densities with respect to $\tau_{\infty,H}$.
A real linear combination of the coefficients is bounded
if and only if it involves only these five. Every other
combination is unbounded above and below even on semialgebraic
subsets of any given nonempty open set in $X(\R)$, so it
cannot be represented by a finite signed measure.
\end{corollary}
\begin{proof}
The first assertion follows from \eqref{eq:six} and absolute
convergence in \eqref{eq:MF}, by differentiation under the
integral. For a combination involving later coefficients,
let $i\ge5$ be the largest index for which $c_{m-i}$ has
nonzero weight. Choose a nonsimple face $F$ of codimension $i$
and a nonempty semialgebraic open set $W\subset U(\R)$
inside the given open set.

For the condition $W\times\cA_f$, the measure $\bar\mu_F$
has infinite mass by \eqref{eq:massgrowth}. By
Propositions~\ref{prop:fibre} and~\ref{prop:condition} this
mass is the sum of $\tau_{Z,H}(W\times\cA_f)$ over the disjoint
rational fibres of $f_F$. Intersect $W$ with the real loci
of finitely many of these fibres and take their union as
$\cA_\infty$. Since $d_F-1=m-i$, the count in
Proposition~\ref{prop:condition} and uniqueness of the
polynomial in \eqref{eq:main} give
\[ c_{m-j}(\cA)=0\quad(j<i),\qquad c_{m-i}(\cA)=\frac{\sum_Z\tau_{Z,H}(W\times\cA_f)}{2^{d_F}(d_F-1)!}, \]
where the sum is over the chosen fibres. These partial sums
are unbounded although $\cA_\infty$ has measure zero.
The coefficients are finitely additive by the same uniqueness.
Passing to $W\setminus\cA_\infty$ therefore gives unbounded
values of the opposite sign.
\end{proof}

\subsection{Cone integrals and the second coefficient}
To evaluate \eqref{eq:six} we need the integrals $I_F(t)$
for simple faces. Recall that $I_\C(t)=m!\alpha(X)$.
Every facet has
$I_F(t)=2^{-n}I_\C(t)$. Indeed even sign changes act
transitively on the facets and preserve $t$ and the lattice. Apply \eqref{eq:boundary}
with $F=\{0\}$, $G=\C$ and $v=h_c$. Since every $D_I$
is primitive and $h_c(D_I)=1$, the sum of the $2^{n+2}$
facet integrals is $4I_\C(t)$.

If the active classes are $k\ge3$ exceptional divisors in a
signed basis, then $a\ge0$ by the inequality for a triple of
them. The other $m-k$ exceptional coordinates are arbitrary
nonnegative numbers. Thus $I_F(t)=1/((n+1)2^{m-k})$
by \eqref{eq:star}.
For $k=2$ this expression must be doubled. In fact for
$a<0$ the other $d_j$ are at least $-a$ by the triple
inequalities. Changing the two signs of the active labels
interchanges the regions $a>0$ and $a<0$, taking $a$ to
$-a$ and the other $d_j$ to $d_j+a$. Finally for the four
active divisors of a marking we have $I_F(t)=2^{-n}$ by
\eqref{eq:canonical}.

These formulas also give $I_{G/F}(t_F)$ in \eqref{eq:localsum}
for $k_F\ge6$, with $n$ replaced by $k_F-4$ by the description
of $\C/F$ above. For $k_F=5$ use \eqref{eq:quotintegral}.

The sum of the omitted divisors has class $-2^n K_X$.
Let $\sigma$ be a section defined over $\Q$ with this divisor
and set $A_v(P)=2^{-n}\log\|\sigma(P)\|_{v,H}$ in the tensor
power metric. When $\tau_H(\cA)>0$ use $\mathbb E_v$ below
for expectation under the marginal at $v$ of
$\tau_H|_{\cA}/\tau_H(\cA)$. This allows congruences at
different primes to be coupled.

\begin{corollary}\label{cor:second}
For positive mass the second coefficient is given by
\begin{equation}\label{eq:second}
 \frac{c_{m-1}(\cA)}{m c_m(\cA)}
 =4\gamma_{\mathrm E}-1+\mathbb E_\infty[A_\infty]
     +\sum_p\left(\frac{4\log p}{p-1}+\mathbb E_p[A_p]\right),
\end{equation}
where $\gamma_{\mathrm E}$ is Euler's constant. The series
converges absolutely and the expression is independent of
the choice of $\sigma$.
\end{corollary}
\begin{proof}
Only the facets contribute in \eqref{eq:six} for $i=1$.
Since $u\zeta(1+u)=1+\gamma_{\mathrm E}u+O(u^2)$, for the
facet of $D$ we have
$\Psi_F'(0)=(\gamma_{\mathrm E}-1/4)\tau_H(\cA)+M_{\{D\}}'(0)$.
Differentiating the factor of a prime in \eqref{eq:MF} gives
$(\log p)/(p-1)-\mathbb E_p^\circ[k_{p,D}]\log p$ at zero.
Outside $\cF$, $\mathbb E_p^\circ[k_{p,D}]=p^{-1}+O(p^{-3/2})$
by the valuation-one estimate and \eqref{eq:twop}. Thus
the series of these derivatives converges absolutely.
Sum with weight $I_F(t)/I_\C(t)=2^{-n}$ over the facets.
The terms $-\xi_D^*$ give the real logarithm of the product of
sections and the change of metric at every place, since
$h_c(D)=1$. Thus the logarithms of the section norms give the
$A_v$, up to $2^{-n}\log|c|_v$ for one $c\in\Q^\times$.
These constants sum to zero by the product formula.
\end{proof}

Proposition~\ref{prop:good} in Appendix~\ref{app:second}
evaluates the summands of \eqref{eq:second} at good primes.

\subsection{The general coefficient formula}
For $i>5$ the same $J_G$ can occur for several choices
of $F$ in \eqref{eq:extract}. We invert this
relation using the fact that every nonsimple face is an
orthant.

For a nonsimple face $F\ne\{0\}$, Proposition~\ref{prop:fibre}
expresses $\mathcal L_F$ as a sum over rational fibres.
Equivalently, for real $u>0$ it is $2^{d_F}(d_F-1)!/(1+u)$
times the coefficient of $B(\log B)^{d_F-1}$ in Theorem~\ref{thm:big} for
the class $t+u t_F$ with logarithmic height $\ell_*(t+u t_F)$.
Indeed the maximum defining $a_D$ is one and is attained
precisely on $F\setminus\{0\}$. In the coordinates of
Section~\ref{subsec:fibre} this face is an orthant with
$t$ twice the sum of the free coordinates. Thus
$I_F(t+u t_F)=2^{-d_F}$ in \eqref{eq:leading}.

\begin{theorem}\label{thm:coefficients}
For $0\le i\le m$ the coefficients in \eqref{eq:main} satisfy
\begin{equation}\label{eq:generalcoeff}
 \begin{split}
 (m-i)!\,c_{m-i}(\cA)={}&S_{\{0\},i}\\
  &+\sum_{\substack{F\ \mathrm{nonsimple}\\ k_F\le i}}
    \frac{(-1)^{i-k_F}}{2^{d_F}}\binom{m-k_F}{i-k_F}
     \left([u^{i-k_F}]\mathcal L_F(u)-S_{F,i}\right).
 \end{split}
\end{equation}
\end{theorem}

\begin{proof}
Write $\ell=m-i$. At the origin the left side of
\eqref{eq:extract} is $\ell!\,c_\ell(\cA)-S_{\{0\},i}$
by \eqref{eq:allcoeff}. To recover the right side from the
nonzero faces, substitute \eqref{eq:extract} into the sum
in \eqref{eq:generalcoeff}. Each nonsimple $G$ occurring
there has dimension $d\ge\ell+1$. Among its faces precisely
$\binom df$ have dimension $f$, and all are nonsimple. Since
$i-k_F=f-1-\ell$, the multiplier of $[u^{i-k_G}]J_G$ is
\[ 2^{-d}\sum_{f=\ell+1}^d(-1)^{f-1-\ell}\binom df\binom{f-1}\ell=2^{-d}. \]
Indeed the sum is the coefficient of $z^\ell$ in
$\sum_{f=1}^d(-1)^{f-1}\binom df(1-z)^{f-1}=(1-z^d)/(1-z)$.
This is the required multiplier at the origin.
\end{proof}

In particular a nonzero nonsimple face $F$ contributes to
$c_1$ only if $d_F\ge2$. For $c_1$ and $c_0$ we need,
respectively, the coefficients of $u^{d_F-2}$ and $u^{d_F-1}$
in $\mathcal L_F$. In \eqref{eq:generalcoeff} their multipliers
are $2^{-d_F}(-1)^{d_F-2}(d_F-1)$ and $2^{-d_F}(-1)^{d_F-1}$.

\subsection{A single cutoff for all coefficients}
Theorem~\ref{thm:coefficients} requires several Laurent coefficients
of each $\mathcal L_F$. We can obtain them in combination by
integrating against different weights on the same region
$t_F(x)\le R$. After summing over faces we will need only
to translate the part of the polynomial that comes from
nonsimple faces.

For an integer $d\ge1$ define $\mathcal K_d(v)=0$ for $v<0$ and
\[ \mathcal K_d(v)=\int_0^v e^{s-v}\frac{s^{d-1}}{(d-1)!}\dd s\qquad(v\ge0). \]
For instance $\mathcal K_1(v)=1-e^{-v}$ for $v\ge0$. For a nonzero
nonsimple face $F$ and $d=d_F$, the measure $2^{-d}s^{d-1}\dd s/(d-1)!$ is the image of
Lebesgue measure on $F$ by $t$, since $F$ is an orthant
and $t$ is twice the coordinate sum. Thus $2^{-d}\mathcal K_d(v)$
is the integral of $e^{t(y)-v}$ over $y\in F$ with $t(y)\le v$.

\begin{proposition}\label{prop:finite}
Let $F$ be a nonzero nonsimple face and write
$a_{F,j}=[u^j]\mathcal L_F(u)$. For every $\eta>0$ there
is a $\delta>0$ such that for $R\ge1$ and $1\le d\le d_F$,
\begin{equation}\label{eq:finite}
 \int_{N_F} \mathcal K_d(R-t_F(x))\dd\bar\mu_F(x)
  =\sum_{l=0}^{k_F+d-1} a_{F,d-1-l}\frac{R^l}{l!}
        +O_\eta(\qlev^\eta e^{-\delta R}).
\end{equation}
Only finitely many tuples of integers in \eqref{eq:fibre}
occur in the integral.
\end{proposition}
\begin{proof}
Since $t_F$ is positive on $(\C/F)\setminus\{0\}$, the
part of the support with $t_F(x)\le R$ is compact.
Proposition~\ref{prop:fibre} gives the finiteness assertion.
The integral is continuous in $R$ since $\mathcal K_d$ is continuous
even at zero.

The Laplace transform of $\mathcal K_d$ is $u^{-d}/(1+u)$ for
$\Re u>0$, by integration first in $v$ from $s$ to infinity.
Hence the bilateral Laplace transform of the left side of
\eqref{eq:finite} in $R$ is $u^{-d}\mathcal L_F(u)$, by
\eqref{eq:quotientseries}. Absolute convergence follows
from the same computation at $\Re u$.

It suffices to consider $0<\eta<1$. Take $\sigma$ as in \eqref{eq:quotdecay}.
For $|\Re u|\le\sigma$ and $|u|\ge\sigma$ the transform is
$O_\eta(\qlev^\eta(1+|u|)^{-d-1+\eta})$.
Since $d+1-\eta>1$, Fourier inversion on $\Re u=\sigma$
converges absolutely and the horizontal integrals tend to zero
as we shift to $\Re u=-\sigma$. The new integral is
$O_\eta(\qlev^\eta e^{-\sigma R})$ and the only residue
is that of $e^{uR}u^{-d}\mathcal L_F(u)$ at zero.
Expanding the exponential gives \eqref{eq:finite}.
\end{proof}

Let $P_{\mathrm{ns}}$ be the contribution of the nonsimple
faces to the counting polynomial in \eqref{eq:main}. Thus
\[ P_{\mathrm{ns}}(T)=\sum_{i=5}^m b_i\frac{T^{m-i}}{(m-i)!},\qquad b_i=(m-i)!\,c_{m-i}(\cA)-S_{\{0\},i}. \]
In the sum over nonsimple faces in \eqref{eq:generalcoeff},
replace the expression in parentheses by
\[ \int_{N_F}\mathcal K_{i-k_F+1}(R-t_F(x))\dd\bar\mu_F(x) -\sum_{j=0}^i S_{F,j}\frac{R^{i-j}}{(i-j)!}. \]
Denote the resulting sum by $b_i(R)$. Then for every $\eta>0$
there is a $\delta>0$ such that for $R\ge1$,
\begin{equation}\label{eq:oneheight}
 b_i=\sum_{j=5}^i b_j(R)\frac{(-R)^{i-j}}{(i-j)!}
           +O_\eta(\qlev^\eta e^{-\delta R}).
\end{equation}

Indeed $1\le i-k_F+1\le d_F$. By \eqref{eq:finite} the
replacement equals, up to an exponentially small error,
\[ [u^i]\,e^{Ru}\left(u^{k_F}\mathcal L_F(u)-\sum_{j=0}^m S_{F,j}u^j\right). \]
By \eqref{eq:extract} this amounts to replacing each $J_G(u)$
by $e^{Ru}J_G(u)$. The binomial identity in the proof of
Theorem~\ref{thm:coefficients} therefore gives
\begin{align*}
 b_i(R)&=[u^i]\,e^{Ru}\sum_{j=5}^m b_j u^j
                    +O_\eta(\qlev^\eta e^{-\delta R})\\
       &=P_{\mathrm{ns}}^{(m-i)}(R)+O_\eta(\qlev^\eta e^{-\delta R}).
\end{align*}
Since $b_i=P_{\mathrm{ns}}^{(m-i)}(0)$, Taylor's formula
about $R$ gives \eqref{eq:oneheight}. We decrease $\delta$
to absorb powers of $R$ in the error.
For example, when $n=3$ the nonsimple contributions to $c_1$
and $c_0$ are $b_5(R)$ and $b_6(R)-Rb_5(R)$, respectively,
up to this error.

\smallskip
\noindent\emph{A single pencil.}
Given $Q\in\mathcal Q$ with face $F$, write $b(x)=x(Q)$ and set
\[ A_{Q,i}=\sum_{\substack{G\supsetneq F\\ k_G=i}}[u^i]\Psi_G(u)\qquad(0\le i\le4). \]
The faces strictly containing $F$ are all simple, so they
determine the principal part. In particular $A_{Q,0}=\tau_H(\cA)$.

\begin{corollary}\label{cor:onecut}
For each $\eta>0$ there is a $\delta>0$ such that for $R\ge1$,
\begin{align*}
 \operatorname{FP}_{u=0}\frac{c_Q(u)}{1+u/2}
  ={}&L_n\left(\int_{b(x)\le R}\big(1-e^{2b(x)-2R}\big)\dd\bar\mu_F(x)
           -\sum_{i=0}^4 A_{Q,i}\frac{R^{5-i}}{5-i}\right)\\
     &+O_\eta(\qlev^\eta e^{-\delta R}).
\end{align*}
\end{corollary}
\begin{proof}
For $i<5$ we have $[u^{i-5}]\mathcal L_F=S_{F,i}$
by \eqref{eq:extract}. Since $5-k_F=0$, only the faces
of codimension $i$ contribute in \eqref{eq:localsum}.
Thus \eqref{eq:quotintegral} gives
\[ [u^{i-5}]\mathcal L_F(u)=2^{i-5}(4-i)!\,A_{Q,i}. \]
Apply \eqref{eq:finite} with $d=1$ and cutoff $2R$.
Since $t_F=2b$, the weight is $\mathcal K_1(2R-2b)$. The term
of degree $5-i$ is $A_{Q,i}R^{5-i}/(5-i)$. Finally
$c_Q(2u)/(1+u)=L_n\mathcal L_F(u)$.
\end{proof}

\smallskip
\noindent\emph{The conic in the introduction.}
Take $n=2$, $\cA_\infty=C(\R)$ and no finite condition.
All the simple contributions vanish by Proposition~\ref{prop:simple}.
The only rational fibre contained in $Z=C\cap U$ is $Z$ itself,
and it determines its face by Section~\ref{subsec:fibre}.
Thus only its pencil $Q$ contributes in \eqref{eq:six}, by
\eqref{eq:closedmass}. In \eqref{eq:tilt} the measure is finite
by Proposition~\ref{prop:condition} and $b$ is bounded below
on its support. Letting $u$ decrease to zero gives
$c_0(\cA)=\tfrac12\tau_{Z,H}(X(\A_\Q))$.

A rational local parameter on the base trivializes the normal
bundle of the smooth fibre $C$. By adjunction we can identify
$-K_X|_C$ with $-K_C$. In the coordinate $x=s/t$ the parametrization
$[s^2:st:t^2:0:0]$ therefore gives the density
$\dd x/\max(1,|x|_v)^2$, up to the absolute value of a rational
scalar independent of $v$. These factors have product one.
Deleting the finitely many points of $C\setminus Z$ does not
change the local integrals, which are $4$ at infinity and
$1+p^{-1}$ at $p$. Thus \eqref{eq:relative} gives
\[ c_0(\cA)=\tfrac12\cdot4\prod_p(1-p^{-2})=\frac{12}{\pi^2}, \]
in agreement with the direct count.

\appendix

\section{The second coefficient at good primes}\label{app:second}

\subsection{The local contribution}
We evaluate the local term in Corollary~\ref{cor:second} at a prime $p$ of good reduction for the
models and metrics, with no local restriction. We exclude finitely many primes so that the
Gale parameters $\theta_i$ are integral and distinct modulo $p$
and the rational scalars below are units. For $q=p^{-1}$ write
\[ S=1+q+\cdots+q^n,\qquad R=q+\cdots+q^{n-1},\qquad T=S+mR . \]
The local masses of $\PP^n$ and $X$ are $S$ and $T$.
For $|I|=2d+1$ let $V(I)$ be the integral of
$-\log\|s_{D_I}\|_{p,0}/\log p$ against $\tau_{p,0}$.
Write $a_d=\sum_{i=1}^d(p^{2i-1}-1)^{-1}$.

\begin{proposition}\label{prop:good}
The integral $V(I)$ depends only on $d$. Its value $V_d$
is $(R+q^n)/(1-q)$ for $d=0$. For $d\ge1$ we have
\begin{equation}\label{eq:good}
 V_d=T a_d-\frac{(2d+1)R}{p^{2d-1}-1}
            +\frac{q^n}{1-q}\big(1-(n+1+q)d\big).
\end{equation}
In particular
\[ \mathbb E_p[A_p]=-\frac{\log p}{2^n T} \sum_{d=0}^{\lfloor(m-1)/2\rfloor}\binom m{2d+1}V_d . \]
\end{proposition}

For any $D_I$ smooth modulo $p$, the points reducing to $D_I$
have mass $q^n\#D_I(\F_p)$. On this set a local equation is a
smooth parameter, so its valuation has mean $1/(1-q)$. This
proves the formula for $V_0$, since each exceptional divisor
is a $\PP^{n-1}$. For $n=2$ all sixteen lines are smooth with
$p+1$ points each. Using $T=1+6q+q^2$, we obtain
\[ \frac{4\log p}{p-1}+\mathbb E_p[A_p]=\frac{4\log p}{p-1}\left(1-\frac{p(p+1)}{p^2+6p+1}\right)=\frac{4(5p+1)\log p}{(p-1)(p^2+6p+1)} . \]

\subsection{Valuations of Hankel determinants}
In higher dimensions $D_I$ can be singular. We use its
determinantal equation. Let $H_d(x)=(x_{i+j})_{0\le i,j<d}$
be the \emph{Hankel matrix} of independent uniform moments
$x_0,\ldots,x_{2d-2}$ in $\Z_p$. Write $Z_d(w)$ for the
probability generating function of $v_p(\det H_d)$, with $Z_0=1$.

For the rank distribution modulo $p$ see~\cite{Elkies}.
Over $\mathbb C$, Brogan~\cite[Lemma~3.1]{Brogan} reduces
a Hankel determinant to a smaller one according to the first
nonzero moment. We need a change of variables preserving
Haar measure on residue classes over $\Z_p$.

\begin{lemma}\label{lem:hankel}
The mean of $v_p(\det H_d)$ is $a_d$. More precisely, for $0<w\le1$,
\[ Z_d(w)=\prod_{i=1}^d\frac{1-q^{2i-1}w^{i-1}}{1-q^{2i-1}w^i}. \]
\end{lemma}
\begin{proof}
First suppose the leading principal minor of size $k<d$ is a
unit. On polynomials of degree less than $d$ consider the pairing
$\langle t^i,t^j\rangle=x_{i+j}$. Let $P$ be orthogonal projection
along the polynomials of degree less than $k$ onto their orthogonal
complement. The polynomials $f_0=P(t^k)$ and $f_{i+1}=P(tf_i)$
for $0\le i<d-k-1$ form a basis of this complement, since $f_i$
is monic of degree $k+i$. The pairing on this basis is again
Hankel, by
$\langle P(tf_i),f_j\rangle=\langle f_i,P(tf_j)\rangle$
whenever both sides are defined. Its entries have the form
\[ y_{i+j}=\langle f_i,f_j\rangle=x_{2k+i+j}+ F_{i+j}(x_0,\ldots,x_{2k+i+j-1}). \]
Indeed the coefficients of $f_i$ use only the moments through
$x_{2k+i-1}$ and division by the unit minor.
Thus after fixing the first $2k$ moments the remaining change
is triangular and preserves Haar measure, also on residue classes.
The determinant is a unit times $\det H_{d-k}(y)$.

Condition on the first unit among the $x_i$. If it occurs at
$i=k-1<d$, the leading minor of size $k$ is a unit by reduction
modulo $p$, and the conditional generating function is $Z_{d-k}$.
This includes $k=d$ when the determinant is a unit.
If the first unit occurs at $i=2d-1-k\ge d$, reverse the
moments. Modulo $p$ the reversed matrix has rank $k$, with
invertible leading minor of that size and all later moments
zero from index $k$ on. The remaining Hankel matrix is therefore
zero modulo $p$. Conditional on these residues its moments
$y_j$ are independent uniform elements of $p\Z_p$ by triangularity.
The conditional generating function is $w^{d-k}Z_{d-k}$. If all moments
are divisible by $p$, it is $w^dZ_d$. Thus
\[ (1-q^{2d-1}w^d)Z_d=(1-q)\left(\sum_{j=0}^{d-1} q^{d-1-j}Z_j+\sum_{j=1}^{d-1}q^{d-1+j}w^jZ_j\right). \]
Subtracting $q$ times the identity for $d-1$ gives
\[ (1-q^{2d-1}w^d)Z_d=(1-q^{2d-1}w^{d-1})Z_{d-1} . \]
This holds directly for $d=1$. Iteration gives the product
and differentiation at $w=1$ gives the mean.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:good}}
It remains to compute $V(I)$ for $d\ge1$.
For $i\in I$ set $\omega_{I,i}=\prod_{j\in I\setminus\{i\}}
(\theta_i-\theta_j)^{-1}$ and define
\[ x_b=\sum_{i\in I}\omega_{I,i}\theta_i^b z_i,\qquad 0\le b\le2d-2 . \]
They descend to the quotient used in~\eqref{eq:odd} and are
independent integral coordinates there, extendible to a basis.
Indeed $\sum_i\omega_{I,i}\theta_i^b=0$ for $b<2d$ by Lagrange
interpolation, and the relevant Vandermonde minors are units.
Applying the $d$ functionals $(\omega_{I,i}\theta_i^j)_{i\in I}$,
$0\le j<d$, to the columns of~\eqref{eq:odd} annihilates its first
$d+1$ columns and gives $H_d$ on the others. They form a basis
of the annihilator, so $G_I$ is a unit times $\det H_d$.

For a uniformly distributed vector in $\Z_p^b$ the minimum valuation of its
coordinates has mean $1/(p^b-1)$ and is independent of the primitive
vector left after removing the common power of $p$. Hence the
integral on $\PP^n$ of the valuation of $G_I$ on primitive
representatives is
\[ S\left(a_d-\frac d{p^{n+1}-1}\right)=S a_d-\frac{dq^{n+1}}{1-q} . \]
We now replace each centre's residue class by the points
reducing to its exceptional divisor. Let $b$ be the multiplicity
at the centre. Up to a unit the equation is a Hankel determinant
of size $b$ in local coordinates centred there. Outside $I$ we
have $b=d$ and the moments themselves vanish at the centre.
In $I$ the matrix has rank one there and $x_0$ is a unit.
In the chart $x_0=1$ apply the triangular change of
Lemma~\ref{lem:hankel} with $k=1$. The smaller moments vanish
at the centre and $b=d-1$, with determinant one for $b=0$.
We translate any unused coordinates to vanish there.
These changes preserve additive measure and every ball about
the centre.

The old class has mass $q^n$ and mean valuation $b+a_b$.
On the blow-up the new set has mass $R+q^n$.
Write the original affine displacement
as $p^k y$ with $y$ primitive. For fixed $k\ge1$, $y$ is uniform among
primitive vectors of $\Z_p^n$, since the Jacobian of the
blow-down has constant absolute value on this shell.
The strict transform removes the factor $p^{kb}$, leaving
mean valuation $a_b-b/(p^n-1)$.
The change of integral is
\[ (R+q^n)\left(a_b-\frac b{p^n-1}\right)-q^n(b+a_b) =R a_b-\frac{bq^n}{1-q}. \]
There are $2d+1$ centres with $b=d-1$ and $m-2d-1$ with $b=d$.
Summing the corrections and using $a_d-a_{d-1}=(p^{2d-1}-1)^{-1}$
gives \eqref{eq:good}. Multiplication of the defining sections
gives the expectation.
\qed

\section*{Declaration of generative AI and AI-assisted technologies}
ChatGPT Astra 6.2 and 6.3 were used to develop and check the arguments, draft the manuscript and revise the exposition.
That author takes full responsibility for the mathematical content.

\bibliographystyle{amsplain}

\end{document}